\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{enumitem,graphicx}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdflang={en},
 pdftitle={Periods and transfer matrices for fourteen sporadic Apery-like sequences},pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\definecolor{mar}{HTML}{125C60}
\definecolor{tinta}{HTML}{132E3C}
\definecolor{ocre}{HTML}{894722}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}

\newcommand{\tr}{\mathsf t}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\shift}{\mathsf E}

\newcommand{\Mat}{\operatorname{Mat}}

\setlist{nosep,leftmargin=6mm}
\definecolor{dpine}{RGB}{0,104,100}
\definecolor{dsea}{RGB}{35,84,154}
\definecolor{dink}{RGB}{20,49,69}
\definecolor{doak}{RGB}{162,85,19}
\makeatletter
\g@addto@macro\@setauthors{%
  \par\nobreak\vskip .45em
  \noindent\hbox to\textwidth{\hfil\normalfont\small\itshape Research Manuscript\hfil}\par\nobreak}
\makeatother
\begin{document}
\title[Periods of fourteen Ap\'ery-like transfers]{Periods and transfer matrices for fourteen sporadic Ap\'ery-like sequences}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{26 December 2026}
\begin{abstract}
Which periods govern the effect of appending digits to an Apéry-like
index, and which can be recovered from the original terms? We answer
these questions for the fourteen sporadic rows complementary to the
triangular case, using the analytic transfers and moment identities
specified below. For $p\ge5$, excluding $(\eta)$ at five and using the
balanced coordinates in the Cooper rows, each transfer coefficient
of degree $m$ at every positive height has a finite expression in
cyclotomic Coleman words of weight $m$ and depth at most $m$.
In four rows the full auxiliary equations have a monodromy
obstruction. Different presentations of the adjacent recurrence
pair yield the required period formulas on iterated punctured lines
or on a conic. For the moving punctures we compare the
coordinate Frobenius with a lift preserving unit tangents
and compute the specialization at pairwise collisions.
We recover a common double value of weight eight,
extend the Cooper determinant formula to arbitrary heights and
primitive twists of conductor prime to $p$, and bound the weights
needed for a finite jet. For a known row, including the triangular
case, $2(m+1)$ input and output pairs at a prescribed height
difference suffice to recover the transfer through degree $m$
to any prescribed finite precision.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and statement of results}
Start with a recurrence term and its predecessor. Append a block of
zero digits to the index and record the two new terms. A scalar
supercongruence measures agreement between the old and new first
terms. The shifted recurrence also records the correction in the
logarithmic solution. We ask which arithmetic constants control
these changes when the initial index, the length of the block
and the Taylor degree are allowed to vary.

Constant-term representations \cite{Gor} and the arithmetic of sporadic digits \cite{MS,Straub} give complementary descriptions of the input. To pass from a recurrence to periods one also needs a presentation on which the integration can be carried out. We use Coleman integration and its iterated form \cite{Coleman,Fur,BF,FJ}. The comparison with hypergeometric Frobenius calculations \cite{Kedlaya,AH} concerns the origin of the special values. A difficulty specific to the present problem is that a full auxiliary system can have more monodromy than the two entries that are actually observed.

The triangular row $(\zeta)$ gives a useful test of what an answer
should contain. In that example two local solutions of an Appell
system suffice, but their scalar factors affect the two quintic
coefficients. Inversion and the determinant fix those factors
\cite{VIII}. For the other fourteen rows the recurrence still has
two coordinates, although a summation that represents it can
require a much larger differential system. If that system already
has nontrivial monodromy at zero deformation, why should the
two coordinates we observe have formulas in ordinary cyclotomic
periods?

The distinction between the full system and the observed pair
is decisive. In four cases we change the order in which variables
are eliminated or use a different integral for the same pair. This
changes the geometry in which the comparison is made. We also
ask the converse question. Given only observations of the
original terms, which coefficients of the transfer can we
reconstruct, and which individual periods can we then isolate?
A finite expression for a coefficient answers the forward
question. The converse requires a way to separate the two
coordinates and the different Taylor degrees.

The row labels refer throughout to Table~\ref{rows}. For a prime
$p\ge5$ the analytic matrix $T(X)$ acts at the positive integer
$X=n$ on the adjacent recurrence pair, with the explicit change
of second coordinate in Section~\ref{pre:sec} for the three
Cooper rows. Write $T^{(h)}(X)=T(p^{h-1}X)\cdots T(X)$.
We exclude $(\eta)$ at five for the reason in that section.
A cyclotomic word of level $N$ is an iterated integral on the
line punctured at zero, infinity and the $N$th roots of unity.
Its length counts all letters and its depth counts the nonzero
letters. The precise tangents are specified below. A relative
integration will mean a normalized primitive for a fixed
matrix differential equation, as defined in
Section~\ref{rel:sec}. The number of such integrations is
measured relative to that fixed system. The depth of a cyclotomic
word counts individual nonzero letters.

Throughout, height counts iterations of the digit operation and
order means Taylor degree at the origin. For example, at height two
a term of degree $m$ comes from multiplying terms of degrees $i$
and $m-i$ in the two factors. Rescaling the first argument by $p$
introduces the rational multiplier $p^i$. The total weight is still
$m$ if the one-step formula has weight equal to degree. This simple
observation explains why the main geometric task is to identify the
one-step matrix with its exact normalization.

\begin{introtheorem}[Comparison at every order]\label{intro:answer}
Assume the analytic and moment results of \cite{I} with
Remark~\ref{pre:err}. Let $m\ge0$ and $h\ge1$.
Every entry of $[X^m]T^{(h)}(X)$ in the following fourteen rows
has a finite expression in cyclotomic words, of weight $m$ and
depth at most $m$. The levels below suffice.
\[
\begin{array}{c|l|l}
 N&\text{rows}&\text{construction}\\ \hline
 1 &\mathrm D,(\gamma),s_{10}&\text{Theorem~\ref{rs:main}}\\
 2 &\mathrm A,(\alpha),s_7&
      \text{Theorems~\ref{rs:main}, \ref{rp:two}, \ref{rc:pure}}\\
 4 &\mathrm E,(\varepsilon)&\text{Theorems~\ref{rp:two}, \ref{eps:pure}}\\
 5 &(\eta)&\text{Theorem~\ref{rc:pure}}\\
 6 &\mathrm B,\mathrm C,(\delta),s_{18}&\text{Theorems~\ref{rs:main}, \ref{rc:pure}, \ref{ga:result}}\\
 12 &\mathrm F&\text{Theorem~\ref{fr:pure}}
\end{array}
\]
Four of the rows also have finite expressions in relative
periods, with the following bounds on successive integrations
for the height-$h$ pullback. Logarithmic subquotients are included
in each fixed coefficient system.
\[
\begin{array}{c|l|c|l}
 \text{row}&\text{rank-two part}&\text{bound}&\text{construction}\\\hline
 \mathrm B&\text{Gauss, denominator three}&m+2&\text{Theorem~\ref{rg:result}}\\
 (\delta)&\text{Gauss, denominator three}&m+5&\text{Theorem~\ref{rg:result}}\\
 (\varepsilon)&\text{Gauss, denominator two}&m+5&\text{Theorem~\ref{rg:result}}\\
 \mathrm F&\text{Franel}&m+2&\text{Theorem~\ref{rf:main}}
\end{array}
\]
In all fourteen rows the comparison data are explicit. No
coefficient of an unknown transfer is an input to the final
period formulas. The bounds have no restriction $m<p$.
\end{introtheorem}

The indicated theorems prove the one-step statements.
Theorem~\ref{height:main} passes to all heights. In particular
the same assertion covers $(\mathrm D,5),(s_{10},5)$ and
$(s_7,7)$, even though the characteristic roots of the recurrence
coalesce modulo the prime. Together with the triangular calculation
of level three in \cite{VIII}, this gives all fifteen rows on their admissible loci.
Theorem~\ref{obs:thm} excludes a gauge reduction of the four full
systems above. Theorems~\ref{ga:result}, \ref{eps:pure}
and~\ref{fr:pure} change the presentation before projection.
The common level $60$ suffices for the entire list when $p\ge7$.
At five the remaining fourteen rows all fit in level $12$.
These statements concern upper bounds. They imply neither
minimality of the levels nor exact depth.

For $j>1$ the single value $\operatorname{Li}_j(1)$ is the
Coleman limiting value at one of the polylogarithm with
Taylor coefficients $1/n^j$ at positive indices.

\begin{introtheorem}[A common double value]\label{intro:recovery}
For each of $\mathrm D,(\gamma),s_{10}$, the two adjacent
subsequences with seeds $1,2$ determine, at any fixed positive
height, the ordinary Coleman single values of orders $3,5,7,9$
and the same double value of index $(3,5)$ in the convention
of Section~\ref{rs:ext}. The Domb row $(\alpha)$ recovers
the single values of orders three and five from the diagonal.
\end{introtheorem}
Indeed Theorem~\ref{height:read} gives the transfer coefficients
directly from adjacent scalar data. Theorems~\ref{rs:coeff},
\ref{rs:ninth} and \ref{rd:coeff} then give the stated recovery,
with a nonzero rational multiplier for each extraction. The
argument only determines the specified values. It does not
assume they are nonzero.

\begin{introtheorem}[A determinant inverse]\label{intro:inverse}
In $s_7,s_{10},s_{18}$ take $A_j=3^j-3,4^j-2^j-2,4^j-2^j-2$,
respectively. At any prime $p\ge5$ and height $h\ge1$, for
odd $j\ge3$ one has
\[
 [X^j]\log\frac{\det T^{(h)}(X)}{\det T^{(h)}(0)}
   =-\frac{A_j}{j}(p^{hj}-1)\operatorname{Li}_j(1).
\]
Consequently the adjacent coefficients in each such row
determine all the even Teichm\"uller branches of the
Kubota--Leopoldt function, with the pole treated explicitly.
\end{introtheorem}
Theorems~\ref{det:general} and \ref{det:branch} give the proof.
Corollary~\ref{det:class} uses the additional recovery theorem
of \cite{VII} to reduce the input to one entire class of
coefficients of the upper right entry.

The determinant method begins with the one-step coefficient
extraction of \cite[Section 7]{V}. Corollary~\ref{det:twist}
and Proposition~\ref{det:short} extend the calculation to
primitive nontrivial twists of every prime-to-$p$ conductor
and simultaneous finite Taylor expansions. The recovery by
one class uses an infinite restricted function as input.

\begin{introtheorem}[A finite observation theorem]
For a known row and an admissible prime, fix $h\ge1$,
$m\ge0$ and $b\ge1$. The first $m+1$ matrix coefficients,
at height one and at height $h$, can be recovered modulo
$p^b$ from $2(m+1)$ pairs of input and output states at
height difference $h$. The assertion includes the triangular
row. Theorem~\ref{finite:result} specifies the indices and
the required input precision, including the cost of balancing.
\end{introtheorem}
This conclusion concerns a finite jet. It complements the
recovery of a full analytic function from a whole class in
\cite{VII}. Its proof uses the separation of the valuations
of the sample indices, and works also at the three coalescences.

\section*{Proof strategy and dependencies}
There are two ways to remove the difficulty presented by an inner sum. One can transport its full solution space and integrate relative to that space. Alternatively, one can keep several independent variables until the angular derivatives have identified the indices that survive. The second procedure can have a smaller period alphabet. The obstruction in Section~\ref{obs:sec} concerns the first differential system. The alternative procedure uses no change of basis on that system.

In the Hesse and epsilon constructions the two forms representing adjacent coefficients are constant in a logarithmic basis. This is the point at which projection preserves weight. Two comparisons are needed. A lift of Frobenius may move a marked section inside its residue disc, and two sections can meet in the limiting fiber. We treat the first issue by interpolating a lift with prescribed leading terms at every finite mark and the second by calculating the two normal coordinates at each node. The normalized Cartier trace then identifies the period matrix with the arithmetic transfer. In F the comparison initially has two unknown scalar factors. A transport equation determines their ratio, and the determinant fixes the remaining factor. Once either construction has given the one-step matrix, height iteration is purely algebraic.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.94cm,y=-1.86cm,
    box/.style={rounded corners=2.2pt,inner xsep=2pt,inner ysep=3pt,
     text width=4.18cm,minimum height=1.19cm,align=center,font=\footnotesize,
     line width=.6pt,draw=dpine,fill=dpine!6,text=dink},
    I/.style={box,draw=dsea,fill=dsea!5,dashed},
    R/.style={box,draw=dink,line width=1.1pt,fill=dpine!13},
    S/.style={box,draw=doak,fill=doak!9},
    arrow/.style={-{Stealth[length=1.8mm]},draw=dink,line width=.62pt}]
\node[I] (n1) at (0,0) {\textbf{Analytic pairs}\\[-1pt]\cite{I}, Section~\ref{pre:sec}};
\node[I] (n2) at (1,0) {\textbf{Tangents and trace}\\[-1pt]Thm.~\ref{ga:pure}, Lem.~\ref{ga:trace}};
\node[I] (n3) at (2,0) {\textbf{Conic and symmetry}\\[-1pt]Section~\ref{fr:sec}};
\node[box] (n4) at (0,1) {\textbf{Ten initial rows}\\[-1pt]Sections~\ref{rs:sec}--\ref{rc:sec}};
\node[box] (n5) at (1,1) {\textbf{B, delta and epsilon}\\[-1pt]Theorems~\ref{ga:result}, \ref{eps:pure}};
\node[box] (n6) at (2,1) {\textbf{Franel transform}\\[-1pt]Theorem~\ref{fr:pure}};
\node[S] (n7) at (0,2) {\textbf{Relative alternatives}\\[-1pt]Theorems~\ref{rg:result}, \ref{rf:main}};
\node[R] (n8) at (1,2) {\textbf{Fourteen transfers}\\[-1pt]Theorem~\ref{intro:answer}};
\node[R] (n9) at (2,2) {\textbf{Heights and seeds}\\[-1pt]Thms.~\ref{height:main},~\ref{finite:result}};
\node[S] (n10) at (0,3) {\textbf{Full-system obstruction}\\[-1pt]Theorem~\ref{obs:thm}};
\node[I] (n11) at (1,3) {\textbf{Determinant method}\\[-1pt]\cite[Section~7]{V}};
\node[R] (n12) at (2,3) {\textbf{Twists and jets}\\[-1pt]Cor.~\ref{det:twist}, Prop.~\ref{det:short}};
\draw[arrow] (n1) -- (n4);
\draw[arrow] (n1) -- (n5);
\draw[arrow] (n2) -- (n5);
\draw[arrow] (n3) -- (n6);
\draw[arrow] (n4) -- (n8);
\draw[arrow] (n5) -- (n8);
\draw[arrow] (n6) -- (n8);
\draw[arrow] (n7) -- (n10);
\draw[arrow] (n8) -- (n9);

\draw[arrow] (n11) -- (n12);
\end{tikzpicture}
\caption{The ordinary constructions meet at Theorem~\ref{intro:answer}. The middle column passes from moving punctures and their collisions to the adjacent recurrence pair by the normalized trace. The separate relative construction explains the scope of the obstruction. The determinant supplies the twists independently of the finite observation theorem. Proposition~\ref{det:short} proves the simultaneous precision estimate directly.}\label{route:IX}\end{figure}
\section{Recurrences, analytic inputs and period conventions}\label{pre:sec}

To compare a period calculation with a recurrence, we must specify the basis of adjacent values and the scale at which each coefficient is read.

\subsection{The normalization of a transfer}
Fix $p\ge5$. Write $v_p(p)=1$ and take the minimum entry valuation
on matrices. We use $\Qp\langle X\rangle$ for the ring of restricted
power series with coefficients tending to zero, and $\log p=0$
for the branch of the $p$-adic logarithm. The exponential is taken
formally in positive degree or in its disc of convergence.
For each row of Table~\ref{rows}, take the integers $e,a_0,b_0,c,d,\kappa$ from
the table and put
\[
 Q(y)=(2y+1)^{e-2}\big(a_0y(y+1)+b_0\big),\qquad D(y)=cy^e+d y,
 \quad a=2^{e-2}a_0,\quad \Delta=a^2-4c.
\]
Thus $a$ is the leading coefficient of $Q$. The row sequence $u_n$
and its companion matrix $L$ are given by
\begin{align*}
 u_{-1}&=0,\quad u_0=1,\qquad
 (n+1)^e u_{n+1}=Q(n)u_n-D(n)u_{n-1}\quad(n\ge0),\\
 L(y)&=\begin{pmatrix}
 Q(y)/(y+1)^e&-D(y)/(y+1)^e\\
 1&0
 \end{pmatrix}.
\end{align*}
\begin{table}[ht]
\caption{The fifteen recurrences. The last column gives primes
$p\ge5$ dividing $c\Delta$. Only the fifths row at five is
excluded from the analytic transfer statements.}\label{rows}
\centering\small
\begin{tabular}{@{}lrrrrrrrrl@{}}\toprule
Row&$e$&$a_0$&$b_0$&$a$&$c$&$d$&$\kappa$&$\Delta$&$p\mid c\Delta$\\\midrule
A&2&7&2&7&$-8$&0&0&81&\\
B&2&9&3&9&27&0&0&$-27$&\\
C&2&10&3&10&9&0&0&64&\\
D&2&11&3&11&$-1$&0&0&125&5\\
E&2&12&4&12&32&0&0&16&\\
F&2&17&6&17&72&0&0&1&\\
$(\gamma)$&3&17&5&34&1&0&0&1152&\\
$(\alpha)$&3&10&4&20&64&0&0&144&\\
$(\delta)$&3&7&3&14&81&0&0&$-128$&\\
$(\varepsilon)$&3&12&4&24&16&0&0&512&\\
$(\eta)$&3&11&5&22&125&0&0&$-16$&5\\
$(\zeta)$&3&9&3&18&$-27$&0&0&432&\\
$s_7$&3&13&4&26&$-27$&3&3&784&7\\
$s_{10}$&3&6&2&12&$-64$&4&4&400&5\\
$s_{18}$&3&14&6&28&192&$-12$&4&16&\\\bottomrule
\end{tabular}
\end{table}
For the twelve homogeneous rows ($d=0$), put $G(y)=I_2$ and
$K(y)=L(y)$. For the three Cooper rows ($d\ne0$), one has
$e=3$, $c=-d\kappa^2$ and $D(y)=dy(1-\kappa^2y^2)$. Put
$f(y)=1-\kappa y$ and $G(y)=\diag(1,f(y)/y)$. The balanced step is
\[
 K(y)=G(y+1)L(y)G(y)^{-1}
 =\begin{pmatrix}
 Q(y)/(y+1)^3&-dy^2(1+\kappa y)/(y+1)^3\\
 f(y+1)/(y+1)&0
 \end{pmatrix}.
\]
For integers $j\ge0$ define the original step product
\[
 M_j(z)=L(z+j-1)\cdots L(z),\quad M_0=I.
\]
All identities involving these changes of basis are meromorphic.
For $n\ge1$ let $X(n)=G(n)(u_n,u_{n-1})^\tr$. In the homogeneous
rows let $\chi$ be the unique sign congruent to $u_{p-1}$ modulo
$p$, whose existence follows from \cite[Section~2]{I}. For
$s_7,s_{10},s_{18}$ take respectively $1,1,(\frac{-3}{p})$,
where the last expression is the Legendre symbol. Set
$T_0=\diag(1,\chi)$.

\begin{definition}
An admissible pair is a row and a prime $p\ge5$, excluding
$((\eta),5)$. The transfer is the unique restricted analytic
matrix $T(X)$ sending $X(n)$ to $X(pn)$ for every $n\ge1$.
Write $T_m=[X^m]T(X)$, and use $T^{(h)}$ for the product
$T(p^{h-1}X)\cdots T(X)$, with empty product the identity.
We denote the identity matrix of size $r$ by $1_r$ or $I_r$ and set
$(x)_j=\prod_{i=0}^{j-1}(x+i)$ for $j\ge0$.
An amplitude in this paper means an undetermined scalar or
matrix series multiplying a locally normalized solution. Eliminating
it requires specifying the initial matrix, the transport and the two
maps to the recurrence coordinates. A choice of normalization alone
would leave a comparison to prove.
\end{definition}

We use existence and uniqueness from \cite[Sections 4--8]{I}. These results also give $T(0)=T_0$,
invertibility in the Tate algebra and the meromorphic shift identity
\begin{equation}\label{pre:shift}
 T(X+1)K(X)=K(pX+p-1)\cdots K(pX)T(X).
\end{equation}
For the homogeneous rows put
$J_c=\left(\begin{smallmatrix}0&1\\1/c&0\end{smallmatrix}\right)$.
The reflection identity there is
\[
 T(X)=\chi\exp(X\log(c^{p-1}))J_cT(-X)J_c^{-1}.
\]
For the Cooper rows the corresponding reflection uses $\det T(X)$
in place of the displayed scalar and
$\left(\begin{smallmatrix}0&-d\\1&0\end{smallmatrix}\right)$
in place of $J_c$. In particular the balance of the second
coordinate has mathematical consequences. The actual conversion
back is given in Section~\ref{height:sec}.

For the excluded pair the obstruction in \cite[Section 9]{I}
is stronger than failure of the determinant to be a unit. Even
over the fraction field of the restricted series ring over any
finite extension of $\Q_5$, neither coordinate at a new height
is a linear combination of the coordinates at finitely many
other heights as germs of sequences at positive integer infinity.
Consequently the particular generalization to that pair with
these two observables is impossible under the same hypotheses.
No obstruction to a different choice of functions is claimed.

We use the moment constructions of \cite{I} as well as its
statements of existence. The precedents for the moment method
and symmetric digits in E are the works of R.~Blanco G\'omez
identified there \cite{BG1,BG2}. The present question is the
computation of the entire transfer from normalized periods. For
the triangular row the answer in \cite{VIII} uses a
two-variable system. It serves here as the fifteenth case.
Constant-term models for all fifteen sequences were already
given by Gorodetsky \cite{Gor}. The earlier Gessel--Lucas
paper \cite[Theorems 1.1 and 1.6]{GL} treats the vertical
logarithmic law and responses at arbitrary offsets. A constant
term by itself specifies a scalar sequence. The task here is
to compare the operator on two twisted classes with the analytic
transfer, including its normalization. The proofs below check
the required constant-term formulas directly.
The papers in this series are research manuscripts. In particular
the analytic input theorems in \cite{I} remain dependencies of
the following results.

\begin{remark}[Choice of the two seeds in row B]\label{pre:err}
\cite[Section~6]{I} uses the pair $m=1,3$ for B in both
the independence argument and the final vanishing argument.
Here is why the choice matters for recovering the original terms. In fact $u_0,u_1,u_2,u_3$
are $1,3,9,21$. The determinant for $1,2$ is $3\cdot3-9=0$,
whereas that for $1,3$ is $3\cdot9-21=6$.
The digit congruence multiplies this determinant modulo $p$
by a sign at each height. As $3<p$, both samples are allowed,
and the scalar estimate at $3p^k$ has exactly the strength
used there. The abstract moving-pole lemma needs only the
existence of two such fixed samples. Thus its hypothesis and
the final use of a bounded inverse hold for this pair of seeds.
\end{remark}

\subsection{Factorial data}
Put $H_i=\sum_{a=1}^{p-1}a^{-i}$ and let $S_i(v)$ be the
polynomial equal to $\sum_{t=0}^{v-1}t^i$ for nonnegative
integers $v$. Set
\[
 g(v)=\sum_{i\ge1}\frac{(-1)^{i-1}p^i}{i}H_i S_i(v),
 \quad L_*(d)=d-v_p(d!),\quad B_p(d)=\min_{a\ge d}L_*(a).
\]
\cite[Section~4]{I}, gives the following estimate. If
$\sum_b m_b l_b=0$ for integral homogeneous linear forms $l_b$
and integers $m_b$, and $P$ is linear over $p\Zp$ without a
constant term, then both $P+\sum_bm_bg(l_b)$ and its exponential
have valuation at least $L_*(d)$ in total degree $d$. This is
the balanced factorial estimate. We also use its weaker bound
$B_p(d)\ge d(p-2)/(p-1)$, preserved by sums and products since
$B_p$ is subadditive, and by translation through integral arguments
since it is nondecreasing. For the factorial identity, group
the factors in blocks of size $p$ and separate the multiples of
$p$. One gets
\[
 (pv)!=p^v v!\,((p-1)!)^v \exp g(v).
\]
The increment of $g$ is $\sum_{a=1}^{p-1}\log(1+pv/a)$.
It is invariant under $v\mapsto-v-1$ by $a\mapsto p-a$.
The normalization $g(0)=0$ gives oddness, first at integers
and then on the disc by the identity theorem.

For completeness, here is a proof of the valuation estimate,
including its exceptional degree. Write $B_j$ for Bernoulli
numbers with $B_1=-1/2$. For $d\ge2$ the power-sum formula gives
\[
 [v^d]g=\frac1{d(d-1)}\sum_{i\ge d-1}
 (-1)^{i-1}p^i H_i\binom{i-1}{d-2} B_{i+1-d}.
\]
Indeed the coefficient in $S_i$ is
$\binom{i+1}{d} B_{i+1-d}/(i+1)$. The terms with $i\ge d$
in the numerator have valuation at least $d$, by integrality
of $B_1$ and the bound $v_p(B_j)\ge-1$ of von Staudt--Clausen.
At $i=d-1$ the same bound follows from the sum of powers
in $\mathbb F_p^\times$ unless $p-1$ divides $d-1$.
For $d\ge p+2$ the additional factor $p$ in $(d-2)!$
already pays for that possible loss in the desired estimate
$d-v_p(d!)$. The sole remaining degree is $d=p$.
Here $\sum_bm_b l_b^p$ is zero modulo $p$ coefficientwise
by Frobenius and balance. Degree one was canceled at the outset,
apart from $P$. This proves the estimate for the logarithm.

For its exponential write the positive-degree input as
$\sum_{d\ge1} F_d$, with $F_d$ homogeneous of degree $d$.
The contribution with multiplicities $n_d$ in total degree
$D=\sum d n_d$ is $\prod_d F_d^{n_d}/n_d!$.
Its valuation is at least $D-v_p(D!)$ because
\[
 \frac{D!}{\prod_d (d!)^{n_d}n_d!}\in\mathbb Z
\]
counts partitions of a labeled set into blocks of the
specified sizes. Finally $L_*(a+b)\le L_*(a)+L_*(b)$
by the integrality of binomial coefficients. Taking the
minima on the two tails gives the asserted subadditivity
of $B_p$.

Write $\omega_p$ for the Teichm\"uller character. For $j>1$ put
\[
 \ell_j=L_p(j,\omega_p^{1-j})
      =(1-p^{-j})\operatorname{Li}_j(1).
\]
We use the Kubota--Leopoldt convention of \cite{VII} and
the Coleman polylogarithm continued from
$\sum_{n\ge1}z^n/n^j$, as in \cite[Example 2.19]{Fur}.
The even values at one vanish. The displacement calculation
in Section~\ref{rc:g} gives
\[
 g(v)=g'(0)v-\sum_{\substack{j\ge3\\j\ {\rm odd}}}
                       \frac{p^j\ell_j}{j}v^j .
\]
The unknown linear coefficient cancels from every balanced
combination. Fractional centers require extra terms, derived
explicitly in that same section.

\subsection{Words, endpoints and depth}
Extend scalars to a finite unramified field containing the required
roots of unity, with arithmetic Frobenius $\varphi$. All levels
$N$ used below are prime to the prime of the corresponding calculation.
A level $N$ word has letters $du/u$ and $d\log(1-u/\xi)$,
$\xi\in\mu_N$. Its value is the Coleman iterated integral from zero
to one with tangents in $u,1-u$. We put the outer letter first
and take constant terms in local logarithms at singular endpoints.
Weight is the number of letters, depth the number of letters
indexed by a nonzero pole. In products both counts add by shuffle.
Coefficients may be algebraic, including rational functions of
the fixed prime where defined. A homogeneous expression has all
terms of the indicated weight. A filtered bound allows all
smaller weights. These statements are about expressions and
require no assertion of numerical independence or of minimal depth.
For instance $\log 2$ at even level is the integral of
$d\log(1+u)$, and $\log 3$ is the sum of the two analogous
integrals for the primitive cube roots.

We use Coleman continuation, including its uniqueness and
functoriality, and the regularized product identities in
\cite{Fur,BF,VIII}. Here is the local convention behind each
application. For $dY=X\mathcal N Y$, with $\mathcal N$ a matrix
of logarithmic forms with constant residues, take constant term
the identity at the initial tangent. Recursively integrate the
previous degree against $\mathcal N$ with zero tangential constant
at positive degree. This constructs the normalized fundamental
matrix and gives words of length $j$ in degree $j$. In the local
parameter $q$ at an endpoint with residue $R$ its local factor
is $H(q)q^{XR}$, $H(0)=1$. Indeed the recurrence at degree $l>0$
in $q$ has operator $l-X\operatorname{ad}R$, invertible formally
in $X$. The analytic part has open radius one in the coordinates
used here. To see this at fixed order in $X$, integrate the
previous order in the local equation for $H$ after subtracting
the residue on the right. The possible constant in the numerator
of $dq/q$ cancels since $H(0)=1$. Division by positive integers
costs at most their real size in $p$-adic norm. The convergence
radius is therefore preserved, starting with the identity.
The same argument with separated fractional exponents divides
by $l+\alpha-\beta$ with fixed rational shifts. Away from a zero
denominator this also has at most polynomial cost. The cases
with nontrivial fixed systems are treated separately below.
A change $q\mapsto c q+O(q^2)$ contributes the exponential
of the residue times $\log c$. This explains the need to specify
the tangent even at a point fixed by Frobenius.

\section{Five single sums with constant endpoint maps}\label{rs:sec}
We begin where one summation variable suffices. These examples
isolate the two comparisons needed throughout the paper. The
local calculation produces a Frobenius action on auxiliary
solutions. The endpoint maps must then exhibit precisely the
pair of recurrence terms on which the arithmetic transfer acts.
The second comparison fixes the meaning of each matrix entry.

This section treats $\mathrm A,\mathrm C,\mathrm D,(\gamma),s_{10}$
at every $p\ge5$. We use the balanced row for $s_{10}$, including
at $p=5$. The coordinate at the lower end of the hypergeometric
series determines the Frobenius matrix uniquely. The comparison
at the upper end requires a choice of subspace and a quotient.
We give both maps explicitly.

\subsection{Summation and the auxiliary differential system}

Let $X$ denote the upper parameter, $k$ the summation index,
$t$ the auxiliary series variable, and $\theta=t\,d/dt$.
Consider the following data. The cubic Ap\'ery row has label
$(\gamma)$. The last column is the numerator in the ratio
$w(X,k+1)/w(X,k)=N(X,k)/(k+1)^r$.
\[
\begin{array}{c|cc|l|l}
 &r&h&w(X,k)&N(X,k)\\\hline
 \mathrm A&3&0&\binom Xk^3&(X-k)^3\\
 \mathrm C&3&0&\binom Xk^2\binom{2k}k&2(2k+1)(X-k)^2\\
 \mathrm D&3&1&\binom Xk^2\binom{X+k}k&(X-k)^2(X+k+1)\\
 (\gamma)&4&2&\binom Xk^2\binom{X+k}k^2&(X-k)^2(X+k+1)^2\\
 s_{10}&4&0&\binom Xk^4&(X-k)^4
\end{array}
\]
The scalar equation of the generating series is
\begin{equation}\label{rs:eq}
 \theta^r F=t N(X,\theta)F .
\end{equation}
We use its whole solution space. Throughout, the index of the first
coordinate of an auxiliary column $Y$ is zero.

Except for $\mathrm C$, let $\lambda=-1$ in $\mathrm A$ and
$\lambda=1$ in the remaining cases. Put
\[
 P(T)=(T-1)^{r-h}(T+1)^h,\qquad
 B(T)=P(T)-T^r=\sum_{j=0}^{r-1}B_jT^j .
\]
For a solution of the unshifted equation define
\begin{equation}\label{rs:shift}
 \theta^r f=\lambda t(\theta-X)^{r-h}(\theta+X)^h f,\qquad
 F=(1+\theta/X)^h f,\qquad Y_j=X^{-j}\theta^j f .
\end{equation}
The rule $\theta t=t(\theta+1)$ gives \eqref{rs:eq}.
These equations are equivalent over the Laurent field in $X$.
Indeed choose polynomials $B_*,C_*$ over that field satisfying
$B_*(T)(T+X)^h+C_*(T)T^r=1$. Then
\[
 f=X^h\big(B_*(\theta)F+
         C_*(\theta)\lambda t(\theta-X)^{r-h}F\big).
\]
This exhibits injectivity and, since both equations have order $r$,
gives the inverse on a regular domain. It also proves that passing
back to $f$ preserves analytic germs at $t=1$.
Let $J$ have ones on the upper adjacent diagonal and zeros elsewhere,
and let $e$ be the last coordinate column. Write $B$ also for the row
$(B_0,\ldots,B_{r-1})$. The state equation is
\[
 dY=X\mathcal N Y,\qquad
 \mathcal N=J\,d\log t-eB\,d\log(1-\lambda t).
\]

For $\mathrm C$ take the curve $v^2=1-4t$ with initial sheet
$v=1$ at $t=0$, and use
\[
 Y=(F,\theta F/X,v(\theta-X)^2F/X^2)^{\mathsf t}.
\]
In this basis $dY=X\mathcal N Y$ with
\begin{equation}\label{rs:c}
 \mathcal N=
 \begin{pmatrix}
 0&1&0\\
 -1&2&1/v\\
 2/v&-3/v&-2/v^2
 \end{pmatrix}d\log t.
\end{equation}
Indeed $\theta^3 F=4t(\theta+1/2)(\theta-X)^2 F$.
Differentiating $(\theta-X)^2F$ gives a term
$2t(\theta-X)^2F/(1-4t)$, canceled by $\theta\log v$ after
multiplication by $v$. The other terms give the last row.
Under $u=(v-1)/(v+1)$ one has $t=-u/(1-u)^2$ and
\[
 d\log t=d\log u-2d\log(1-u),\quad
 d\log t/v=d\log u,\quad
 d\log t/v^2=d\log u-2d\log(1+u).
\]
The last two equalities follow by dividing by $(1+u)/(1-u)$
once and twice. The initial tangents in $t$ and $u$ agree
because $\log(-1)=0$. At $t=1$ the two points $v^2=-3$
map to $u^2-u+1=0$.

Let $N_0$ denote the residue at the initial point in the parameter
$t$. It is $J$ in \eqref{rs:shift} and the matrix of \eqref{rs:c}
at $v=1$ in $\mathrm C$. Write $\Phi_X$ for the fundamental
matrix with asymptotic normalization
$(1_r+O(t))t^{XN_0}$ there. For an endpoint $b$ over $t=1$
let $\Phi_X(b)$ be its ordinary value if regular, or the
tangential constant with parameter $1-t$ otherwise. For $\mathrm C$
write $b'$ for the endpoint with $v(b')=\varphi(v(b))$, where
$\varphi$ is unramified Frobenius. In all other rows take $b'=b$.
The entry of order $m$ of $\Phi_X(b)$ is a linear combination of
length-$m$ iterated integrals, by successive integration of
$dY=X\mathcal N Y$. It uses level one for $\mathrm D,(\gamma),s_{10}$,
at most level two for $\mathrm A$, and at most level six for
$\mathrm C$. In the last case divide $u$ by its endpoint.
This replaces the two nonzero poles by sixth roots of unity.
The logarithm of the tangent multiplier is zero.

\subsection{The constant at the origin}

Let $g$ be the normalized unit factorial logarithm. Define
\[
 b_-(X,k)=g(X)-g(k)-g(X-k),\qquad
 b_+(X,k)=g(X+k)-g(X)-g(k).
\]
In the order of the table set
\begin{align*}
 \mathcal H_{\mathrm A}&=3b_-,&
 \mathcal H_{\mathrm C}&=2b_-+g(2k)-2g(k),\\
 \mathcal H_{\mathrm D}&=2b_-+b_+,&
 \mathcal H_{(\gamma)}&=2b_-+2b_+,&
 \mathcal H_{s_{10}}&=4b_- .
\end{align*}
Use $\mathcal H$ for the selected row and put
\[
 L_X=\exp\mathcal H(X,XN_0),\qquad
 \mathscr D_b(X)=\Phi_{pX}(b)L_X\Phi_X(b')^{-1}.
\]
Here substitution in a scalar series means functional calculus
in $N_0$. All linear terms of $g$ disappear by balance. In
particular $L_X$ uses only the odd single values from the
factorial expansion.

\begin{lemma}\label{rs:digit}
Put
\[
 W_i(X,k)=e^{\mathcal H(X,k)}
       \prod_{a=0}^{i-1}\frac{N(pX,pk+a)}{(pk+a+1)^r},
       \qquad 0\le i<p .
\]
The transformation
\begin{equation}\label{rs:op}
 \widehat F(t)=\sum_{i=0}^{p-1}t^i\big(W_i(X,\theta)F\big)(t^p)
\end{equation}
takes solutions at $X$ to solutions at $pX$. The differential
operators inside parentheses act before substitution. In the
state basis, the matrix from the initial fundamental solutions
to the final ones is $L_X$. On analytic states at $b'$ the
transformation on endpoint columns is $\mathscr D_b(X)$.
\end{lemma}

\begin{proof}
All identities are taken coefficientwise in the parameter $X$.
First use the algebra $a^r=0$ and the solutions
\[
 F_{X,a}=t^a\sum_{m\ge0}c_m(X,a)t^m,\qquad
 c_m=\prod_{j=0}^{m-1}\frac{N(X,a+j)}{(1+a+j)^r}.
\]
The missing initial equation has factor $a^r$. The coefficients
of $1,a,\ldots,a^{r-1}$ give a fundamental system, since the
successive leading terms are the powers of $\log t$ divided
by their factorials. Splitting a full block yields
\[
 c_{pm+i}(pX,pa)=e^{-\mathcal H(X,a)}
                   W_i(X,a+m)c_m(X,a).
\]
For a direct check, $W_0(X,k)$ is the aligned quotient of
$w(pX,pk)$ by $w(X,k)$ at integers $0\le k\le X$. Consequently
\[
 \frac{W_0(X,k+1)}{W_0(X,k)}N(X,k)
       \prod_{j=1}^{p-1}(pk+j)^r
   =p^{-r}\prod_{j=0}^{p-1}N(pX,pk+j).
\]
This is the consecutive-ratio identity after canceling
$(k+1)^r$ against $(pk+p)^r$. It holds on all of
$\Z_p^2$ by continuity from the dense pairs $0\le k<X$.
Iterate at $k=a,\ldots,a+m-1$ as a Taylor identity and then
take the remaining $i$ factors. This proves the block formula
also in the nilpotent algebra without division by $N(X,a)$.
In particular \eqref{rs:op} takes $F_{X,a}$ to
$e^{\mathcal H(X,a)} F_{pX,pa}$.

To read the constant in the state coordinates set $a=XT$ with
$T^r=0$. The initial state of the scalar solution with leading
coefficient one, after removing $t^{XT}$, is
\[
 b(T)=
 \begin{cases}
 (1+T)^{-h}(1,T,\ldots,T^{r-1})^{\mathsf t},
                                      &\text{in \eqref{rs:shift}},\\
 (1,T,(T-1)^2)^{\mathsf t},&\mathrm C.
 \end{cases}
\]
The coefficient columns of $b$ are a basis and
$N_0b(T)=Tb(T)$. The output at $(pX,pa)$ has the same
initial state. Thus multiplication by $e^{\mathcal H(X,a)}$
on this generating column is exactly $L_X b(T)$.

We give the continuation details needed to specialize the operator.
The factorial bound and the digit denominators imply that the
degree-$d$ part in $X,k$ of $W_i$ has valuation at least
$d(p-2)/(p-1)$. In the state coordinates differentiation of a
rational row and multiplication by $X\mathcal N/d\log t$
cost at most a bounded increase in the degree in integral
rational generators at each step. For \eqref{rs:shift} use $t$
and $(1-\lambda t)^{-1}$. For \eqref{rs:c} use $v,v^{-1}$
and $(1\pm v)^{-1}$, noting that $\theta v=-2t/v$.
Conversion between $F$ and its state uses a fixed finite
number of derivatives with bounded Laurent loss in $X$.
Therefore \eqref{rs:op} gives an overconvergent matrix of
rows, coefficientwise in $X$, on a strict neighborhood of the
complement of the punctures. For example bounding every generator
by $p^\epsilon$ with sufficiently small positive $\epsilon$
makes the resulting degree series converge geometrically.
On the cover in $\mathrm C$ the lift of $t\mapsto t^p$ uses
\[
 v'=v^p\left((1-4t^p)/v^{2p}\right)^{1/2}.
\]
The quotient reduces to one on the good domain and the square
root is the branch near one. At the initial point $v'=1$,
and at the endpoint $v'=\varphi(v)$ by reduction and the
two separated roots. The initial series comparison thus proves
the identity of Coleman states
\[
 \widehat Y(t)=\Phi_{pX}(t)\,L_X\,c_0
 \quad\text{when the input is }Y(t)=\Phi_X(t)c_0 .
\]
Indeed the initial fundamental series converge in the open
initial disc at each fixed degree, by the logarithmic recursion,
and the equality there continues from its outer annulus.

At a singular endpoint the possible state vectors of analytic
germs are exactly the kernel of $eB$. In the local fundamental
form $H(q)q^{-XeB}$, $q=1-t$, the matrix $H(0)=1_r$
is analytic coefficientwise on $|q|_p<1$. The logarithmic
factor is constant precisely on that kernel. In $\mathrm A$
and $\mathrm C$ the endpoint is ordinary. An input analytic
germ yields an analytic output by \eqref{rs:op}. In detail,
on a radius $R<1$ sufficiently close to one the operator
$\theta$ on analytic functions of $1-t$ has norm at most
$R^{-1}$. The geometric coefficient bound dominates its
successive powers, and $|1-t^p|_p\le R$ on that disc.
The fixed inverse transformation in \eqref{rs:shift} preserves
analyticity as well. This analytic germ agrees with the
continued state on an outer annulus by termwise comparison.
Its constant is therefore the tangential constant, and it is
in the output kernel at a singular endpoint. Taking
$c_0=\Phi_X(b')^{-1}Y(b')$ gives the stated endpoint matrix.
In particular the argument does not substitute $t=1$ into
the pole of an unrestricted Frobenius matrix.
\end{proof}

\subsection{The two coordinates and the exact transfer}

Define a subspace $V_b$ of endpoint columns by the middle
column of the following table. In the last column $\Pi_b$ is
a map to two coordinates, displayed as a pair for readability.
\begin{equation}\label{rs:table}
\begin{array}{c|l|l}
 &\text{conditions on }Y & \Pi_b Y\\\hline
 \mathrm A&Y_1=Y_0/2&(Y_0,\ 3Y_2/2-Y_0/4)\\
 \mathrm C&Y_1=2Y_0/3&(Y_0,\ Y_2/v(b))\\
 \mathrm D&Y_2=Y_0-Y_1&(Y_0+Y_1,\ 2Y_0-3Y_1)\\
 (\gamma)&Y_0=2Y_2&(3Y_2+2Y_1,\ 3Y_2-2Y_1)\\
 s_{10}&Y_1=Y_0/2,\ Y_3=3Y_2/2-Y_0/4&(Y_0,\ Y_0-5Y_2)
\end{array}
\end{equation}
In the three singular cases the kernel condition $BY=0$
is included. For $s_{10}$ the additional condition
$Y_1=Y_0/2$ is used in writing it. All columns in $V_b$ thus
represent analytic germs. Write $S_b$ for the inverse of
$\Pi_b|_{V_b}$, setting $Y_3=0$ in $(\gamma)$ before taking
the inverse. These are constant matrices. In particular a factor
$1/5$ in this inverse is allowed at five.

\begin{theorem}\label{rs:main}
For the five rows above, at every $p\ge5$, the transfer in the
recurrence coordinates satisfies the formal identity
\begin{equation}\label{rs:result}
 {\displaystyle
  T(X)=\Pi_b\,\Phi_{pX}(b)
       \exp\mathcal H(X,XN_0)\,\Phi_X(b')^{-1}S_{b'}.}
\end{equation}
For the cubic row $(\gamma)$ any constant section with the indicated
image condition gives the same result. Each coefficient of order
$m$ has a finite expression of weight $m$ and depth at most $m$,
at the levels specified above. This includes the pairs
$(\mathrm D,5)$ and $(s_{10},5)$.
\end{theorem}

\begin{proof}
For any analytic solution at the endpoint put
$m_j=(\theta^j F)(1)$ and use the functional $[k^j]=m_j$.
The evaluation of \eqref{rs:eq} after applying $\theta^d$ gives
\begin{equation}\label{rs:moment}
 [k^{r+d}-N(X,k)(k+1)^d]=0,\qquad d\ge0.
\end{equation}
These are the polynomial moment relations in \cite{I},
up to an overall sign. Indeed its version with a test at $k-1$
is obtained by using the shifted test here. By
Lemma~\ref{rs:digit} the fine moments on the output germ are
\[
 \widehat m_j=
 \left[\sum_{i=0}^{p-1}(pk+i)^j W_i(X,k)\right].
\]
The equality is coefficientwise convergent by the analytic norm
estimate in that lemma. We must check that the two endpoint
maps recover the same row operations on these moments as in
the construction of the recurrence transfer.

For $\mathrm A$ and $\mathrm C$ the first moments required by
the integer identities are $XY_0/2$ and $2XY_0/3$.
These are exactly the imposed conditions. In $\mathrm A$ the
previous entry is represented by $3m_2/(2X^2)-m_0/4$.
In $\mathrm C$ it is represented by $m_0-2m_1/X+m_2/X^2$,
which is $Y_2/v(b)$. These formulas use the same polynomials
at the output, without requiring an additional output constraint.
Relation \eqref{rs:moment} eliminates degrees at least three
with respective pivots $2,-3$. Thus the reduction acts on our
functional exactly as on the integer sums. The quotient
converges with the integral pivots of \cite[Section~4]{I}.

For $\mathrm D$, the coefficient of $k^{d+2}$ after cancellation
in \eqref{rs:moment} is $X-1-d$. The two initial moments are
$m_0=Y_0+Y_1$ and $m_1/X=Y_1+Y_2$. The integer identity for
the previous entry is $5m_1/X-3m_0$, yielding the indicated
row on $Y_2=Y_0-Y_1$. All higher moments are therefore
determined over $\Q_p((X))$ by the same recursion as in
\cite[Section~6]{I}.

For $(\gamma)$ the relation at the endpoint is $Y_0=2Y_2$.
The normalized moments are
\begin{align*}
 m_0&=3Y_2+2Y_1,\\
 m_1/X&=Y_1+2Y_2+Y_3,\\
 m_2/X^2&=Y_2+2Y_3-X(Y_1-2Y_3).
\end{align*}
Indeed the last state equation gives
$\theta Y_3/X=t(Y_0-2Y_2)/(1-t)$, whose value at one is
$-X(Y_1-2Y_3)$ by differentiation of the numerator.
\cite[Section~4]{I}, represents the previous entry by
\[
 (17+12/X)m_0-24(1+1/X)m_1/X+12m_2/X^3.
\]
Substitution cancels the pole and gives $3Y_2-2Y_1$.
The free parameter $Y_3$ is equivalent to retaining $m_1$
as an auxiliary moment. The pivot of \eqref{rs:moment} in
degree $d+3$ is $-(d+2)$. Thus the three lowest moments
suffice, with a factorial loss of at most $v_p((j-1)!)$
on degree $j$. This is dominated by the digit bound.
The auxiliary-coordinate elimination of \cite[Section~4]{I},
is an identity of reduced rows on these three moments.
It gives zero coefficient on the independent coordinate
$m_1$ for both outputs. Consequently the answer is unchanged
for any choice of $Y_3$.

For $s_{10}$ the polynomial difference is
\[
 \Delta P=(X-k)^4P(k+1)-k^4 P(k).
\]
Its leading pivot on $k^j$ is $j-4X$ at degree $j+3$.
Reflection $k\mapsto X-k$ preserves the difference space,
since it sends $\Delta P$ to $-\Delta(P(X+1-k))$.
Every polynomial has a unique reduction to degree at most
two over $\Q_p((X))$. Odd reduced classes are multiples of
$k-X/2$, and our functional annihilates them. On the even
classes \cite[Section~8]{I}, uses the two representatives
\[
 1,\qquad -\frac{20(k-X/2)^2+X^2}{4X^2}.
\]
They give $Y_0,Y_0-5Y_2$ on the input. For the output one
uses the same second representative. To see that the
potential extra first moment disappears, the odd linear
representative at the output descends to an odd class.
Here is a direct verification. Let $P$ be any polynomial
and put $P^\vee(l)=P(pX-l)$. Write $W_i=W_i(X,k)$.
The term $i=0$ in the descent commutes with reflection
since $W_0(X,X-k)=W_0(X,k)$. For $1\le i<p$ one has
\[
 W_{p-i}(X,X-k-1)
   =\frac{(k+1)^4}{(X-k)^4}W_i(X,k).
\]
This follows from the two factorial ratios for complementary
fine indices at integer pairs $0\le k<X$, followed by analytic
continuation. The denominator cancels since the $i$th weight
contains $(X-k)^4$. With
$H(k)=W_i(X,k)P^\vee(pk+i)/(X-k)^4$, the direct descended
term is $(X-k)^4H(k)$ and the reflected complementary one is
$k^4H(k-1)$. Their difference is $\Delta(H(k-1))$.
The evaluations of these differences vanish by
\eqref{rs:moment} and convergence, since the canceled quotient
retains a positive exponential coefficient bound. Taking
$P(l)=l-pX/2$ proves the output assertion.
Thus the balanced two entries descend by the same symmetrized
moment projection as in \cite{I}.

We spell out the specialization issue for the two moving-pole
reductions. Reduction over a Gauss field alone would not justify
the Taylor identity at $X=0$. For $\mathrm D$, \cite[Section~6]{I}, gives the degree-$D$ piece of the reduced operator
with polynomial part and partial fractions of valuation at
least $\epsilon D-O_p(\log(D+2))$ for some $\epsilon>0$,
including the fixed normalizations by $pX$.
Its positive poles lie among the integers $1,\ldots,D$
and are simple. At fixed Taylor degree $m$, expansion of each
such fraction at zero costs at most $(m+1)\log_p(D+1)$ digits.
Summation and extraction therefore commute. The same section
proves cancellation of the summed residues and removes the
possible pole at zero. For $s_{10}$ the symmetrized polynomial
truncation through degree $D$ in the numerator after clearing
$X^2$ has simple poles at positive odd $j/4$, $j\le D$,
with residue valuations at least
$3D/80-O_p(\log(D+2))$ by \cite[Section~8]{I}.
The pole at zero is removable in each truncation.
Expansion of its positive poles has the same logarithmic
cost at fixed order, so their contributions tend to zero.
Its polynomial part converges in Gauss norm to the desired
transfer. Each polynomial truncation of the input may indeed
be symmetrized, because our functional kills all odd
polynomials. The truncations converge coefficientwise after
evaluation, by the Cauchy estimate of Lemma~\ref{rs:digit}
also for the reflected operator $X-\theta$.
This proves that the moving-pole calculations evaluate to
the formal transfer at zero in both cases.

We have now shown that applying the endpoint map to the
output gives $T(X)$ times the endpoint map on the input.
Use the indicated right inverse on the input and
Lemma~\ref{rs:digit} to obtain \eqref{rs:result}.
Every matrix other than the period and factorial factors is
constant. In $\mathcal H(X,XN_0)$ the degree-$j$ term is a
constant matrix times the weight-$j$ factorial coefficient,
and products add weights. Matrix inversion with constant
identity preserves the same grading. The stated depth bound
follows by counting at most one nonzero letter per integration
and multiplying by the depth-one factorial values.
\end{proof}

\section{Nine explicit matrices in odd orders three through seven}
\label{rs:low}

The three level-one formulas in Theorem~\ref{rs:main} have a
particularly short consequence. In this section put
$\zeta_j=\operatorname{Li}_j(1)$ and
$\ell_j=(1-p^{-j})\zeta_j=L_p(j,\omega_p^{1-j})$ for $j>1$.
The letter $\zeta$ here denotes a Coleman value, independently
of the name of the triangular row.

\begin{theorem}\label{rs:coeff}
For $\mathrm D,(\gamma),s_{10}$ and every prime $p\ge5$,
\begin{equation}\label{rs:jet}
 T(z/p)=1_2+z^3\ell_3 M_3+z^5\ell_5 M_5+
       \tfrac12 z^6\ell_3^2 M_3^2+z^7\ell_7 M_7+O(z^8),
\end{equation}
where the constant matrices are as follows, in the original
transfer convention of Theorem~\ref{rs:main}.
\[
\renewcommand{\arraystretch}{1.12}
\begin{array}{c|ccc}
 &M_3&M_5&M_7\\ \hline
 \mathrm D&
 \begin{pmatrix}-2&1\\1&2\end{pmatrix}&
 \dfrac12\begin{pmatrix}-2&11\\11&2\end{pmatrix}&
 \dfrac1{16}\begin{pmatrix}110&195\\195&-110\end{pmatrix}\\[12pt]
 (\gamma)&
 \dfrac16\begin{pmatrix}-17&1\\-1&17\end{pmatrix}&
 \dfrac13\begin{pmatrix}-7&11\\-11&7\end{pmatrix}&
 \dfrac13\begin{pmatrix}5&59\\-59&-5\end{pmatrix}\\[12pt]
 s_{10}&
 \dfrac15\begin{pmatrix}-6&-4\\-1&-84\end{pmatrix}&
 \dfrac15\begin{pmatrix}-4&24\\6&-986\end{pmatrix}&
 \dfrac1{20}\begin{pmatrix}-32&932\\233&-46408\end{pmatrix}
\end{array}
\]
In particular one must retain the second coordinate of the
balanced Cooper transfer when using its odd coefficients.
\end{theorem}

\begin{proof}
We specify a small rational calculation, implemented by
\texttt{simple\_low.py}. Write $0,1$ for $d\log t,d\log(1-t)$
and $I(w)$ for the Coleman word integral from zero to one
with the parameters $t,1-t$, outermost letter first.
We need the following relations of the level-one specialization
of \cite[Section~4]{VIII}. The integral product is the ordinary
shuffle. A word starting in $0$ and ending in $1$ is admissible.
Read such a word from the left in blocks $0^{a-1}1$ as a list
of indices $a$ in descending summation order. For two admissible
words, take all interleavings of their lists, allowing a tie of
one index from each list. Add the indices at a tie, keeping a
factor $-1$ per tie since $d\log(1-t)$ contributes a minus sign.
Encode the resulting lists by the same blocks. The sum agrees
with the integral shuffle. This also holds when the first factor
is the single letter $1$ and the second is admissible, by the
single logarithmic regularization in that proof. Finally
$I(0)=I(1)=0$ and $I(0^{j-1}1)=-\zeta_j=0$ for positive
even $j$.

At each weight $j$ use the $2^j$ binary words in lexicographic
order. At one use the two vanishing words. At higher weights
generate the following rows.
\begin{enumerate}
 \item For $i\in\{1,2\}$ with $i<j$, shuffle each relation
 already generated in weight $i$ with every word of length $j-i$.
 \item For every ordered pair of positive lengths summing to $j$,
 use all integral shuffles minus their series interleavings
 just described, including the single logarithmic case.
 \item At even $j$ add $0^{j-1}1$.
\end{enumerate}
The computation over the rationals, omitting zero rows and
retaining repetitions, gives
\[
\begin{array}{c|rrrrrrr}
 j&1&2&3&4&5&6&7\\\hline
 \text{rows}&2&5&19&40&80&165&336\\
 \text{rank}&2&4&7&16&31&63&127\\
 \text{columns}&2&4&8&16&32&64&128 .
\end{array}
\]
For $j=3,5,7$ normalize the single column $a_j$ in the right
kernel by $a_j(0^{j-1}1)=-1$. At six give the shuffle of
$001$ with itself value one on $a_6$. These normalizations
are solvable over $\Q$ by the same elimination. Consequently
$I(w)=a_j(w)\zeta_j$ in the three odd weights and
$I(w)=a_6(w)\zeta_3^2$ at six. This uses no division by a
numerical period. The full ranks at $1,2,4$ give zero.

Use $J,e,B$ of Section~\ref{rs:sec} and set
\[
 U_0=J,\quad U_1=-eB,\qquad
 K_j=\sum_{|w|=j}a_j(w)U_{w_1}\cdots U_{w_j}.
\]
Successive integration shows these are the coefficients
of $\Phi_X(1)$ after removing the indicated periods.
From the factorial logarithm, in odd weights put
\[
 G_j=\frac1j\left((r-h)\big(1_r-J^j-(1_r-J)^j\big)
             +h\big((1_r+J)^j-1_r-J^j\big)\right).
\]
In $L_X$ the logarithm in degree $j$ is
$-(p^j-1)\zeta_jG_j$. There are no mixed contributions
to orders three, five or seven, since the coefficients
in weights one, two and four vanish. Formula~\eqref{rs:result}
therefore gives
\[
 M_j=\Pi_b(K_j-G_j)S_b,\qquad j=3,5,7.
\]
Multiplying these explicit matrices gives the table.
At order six put $A=K_3$, $G=G_3$, $C=K_6$ and $q=p^3-1$.
Before projection and removing the factor $\zeta_3^2$, the
coefficient in the unscaled argument $X$ is
\[
 q(2C-A^2-AG+GA)+q^2(C+G^2/2-AG).
\]
Indeed the three factors contribute the series with cubic
matrices $p^3 A,-qG,-A$ and sixth matrices
$p^6 C,q^2G^2/2,A^2-C$. Adding the ordered cross terms
gives the displayed expression. Under left and right
multiplication by $\Pi_b,S_b$ its two matrices become
$0$ and $M_3^2/2$, respectively, by the same rational
calculation. Substitution of $z/p$ proves \eqref{rs:jet}.
\end{proof}

For an arithmetic check independent of the word reductions,
the same program computes the recurrence states at $n$ and $pn$
for $1\le n\le4$ and $p=11,13,17,19,23,29$. It uses
\[
 \ell_j=\frac1{p(j-1)}
  \sum_{k\ge0}\binom{1-j}{k}p^k B_k
            \sum_{a=1}^{p-1}a^{1-j-k}
\]
by the unit-average expansion of \cite{VII}, with Bernoulli
numbers $B_k$ in the convention $B_1=-1/2$.
Indices $k\ge10$ have valuation at least eight after division
by $p(j-1)$ in these tests. All $144$ coordinate comparisons
of the truncated right side of \eqref{rs:jet} at $z=pn$ with
the actual output agree modulo $p^8$. This last check is a
finite observation. The proof of the coefficient identities
uses the word calculation above.

\section{A common double value in degree eight and the ninth matrices}
\label{rs:ext}

Continue with $\mathrm D,(\gamma),s_{10}$ and the notation of
Section~\ref{rs:low}. The next calculation gives a single common
scalar in the logarithms of three transfers. Use the matrix
commutator $[A,B]=AB-BA$ and put
\[
 C_{35}=[M_3,M_5],\qquad
 Z_{35}=I(00100001),\qquad
 d_{35}=-Z_{35}/5+7\zeta_3\zeta_5/10.
\]
Thus $Z_{35}$ uses index three on the larger summation index and
five on the smaller one. This specifies a Coleman value by its
word. No series evaluation on the unit circle is intended.
For a height $a\ge1$ let $Y=p^a$ and
\[
 T^{(a)}(X)=T(p^{a-1}X)\cdots T(pX)T(X),
 \qquad
 D_{35}(Y)=(Y^8-1)d_{35}+\tfrac12(Y^5-Y^3)\zeta_3\zeta_5 .
\]
At $a=1$ the product consists only of $T(X)$.

\begin{theorem}\label{rs:ninth}
At every prime $p\ge5$ the matrix logarithm with zero constant
term satisfies
\begin{equation}\label{rs:nine}
 \log T^{(a)}(X)=
 \sum_{j\in\{3,5,7,9\}}(Y^j-1)\zeta_jM_jX^j
       +D_{35}(Y)C_{35}X^8+O(X^{10}).
\end{equation}
In addition to the matrices of Theorem~\ref{rs:coeff} one uses
\[
\renewcommand{\arraystretch}{1.12}
\begin{array}{c|cc}
 &C_{35}&M_9\\\hline
 \mathrm D&
 \begin{pmatrix}0&-20\\20&0\end{pmatrix}&
 \dfrac1{144}\begin{pmatrix}4022&1879\\1879&-4022\end{pmatrix}\\[10pt]
 (\gamma)&
 \begin{pmatrix}0&-20\\-20&0\end{pmatrix}&
 \dfrac1{9}\begin{pmatrix}-8&496\\-496&8\end{pmatrix}\\[10pt]
 s_{10}&
 \begin{pmatrix}0&232\\-58&0\end{pmatrix}&
 \dfrac1{45}\begin{pmatrix}-262&19032\\4758&-1307888\end{pmatrix}
\end{array}
\]
In particular $[z^9]\log T(z/p)=\ell_9 M_9$ in these three rows.
\end{theorem}

\begin{proof}
First isolate the one-variable change of basis. For odd $j\ge3$
use $G_j$ defined in Section~\ref{rs:low} and put
\[
 R(X)=\Phi_X(1)\exp\left(-\sum_{j\ge3\ {\rm odd}}
                        \zeta_jG_jX^j\right).
\]
All $G_j$ commute since they are polynomials in $J$.
The exact origin factor in Lemma~\ref{rs:digit} then gives
$\mathscr D_b(X)=R(pX)R(X)^{-1}$. This matrix preserves $V_b$
of \eqref{rs:table}, by analyticity at one and, for $s_{10}$,
the odd-moment identity. It preserves the kernel of $\Pi_b$
on that subspace by the auxiliary-coordinate elimination.
Consequently so does the product $R(p^aX)R(X)^{-1}$ for every
$a\ge1$. Taking the coefficientwise $p$-adic limit as $a$ tends
to infinity shows that $R(X)^{-1}$ preserves the same spaces.
Its constant term is the identity, so its formal inverse also
preserves them. It follows that
\[
 H(X)=\Pi_b R(X) S_b,\qquad
 T^{(a)}(X)=H(YX)H(X)^{-1}.
\]
Here products descend because changing the representative in
$V_b$ by a vector in the kernel does not affect the next
projected output.

We detail the additional rational operations required to compute
$\log H$. Use the same relation rows as in Section~\ref{rs:low}.
The respective numbers of rows, ranks and word counts are
$(689,254,256)$ and $(1408,510,512)$ at eight and nine.
For each of these weights take a matrix $U$ whose two columns
form a basis of the right kernel of the relation matrix.
Denote the word shuffle by $\mathbin{\amalg}$. Let $W$ have the
following two rational rows, interpreted as combinations of words.
\[
\begin{array}{c|cc}
 &\text{first row}&\text{second row}\\\hline
 8&00100001&001\mathbin{\amalg}00001\\
 9&-000000001&-001\mathbin{\amalg}001\mathbin{\amalg}001
\end{array}
\]
The minus signs multiply whole rows. In both cases $WU$ is
invertible by rational elimination. The two columns of
$U(WU)^{-1}$ express every word value in terms of $Z_{35}$
and $\zeta_3\zeta_5$ at eight, and $\zeta_9$ and $\zeta_3^3$
at nine. This follows because applying $W$ to the column of
all actual integrals gives exactly these pairs by shuffle.

Use the same matrix word sum as for $K_j$ in
Section~\ref{rs:low}, once per normalized column. Call the two
matrices $K_8,K'_8$ and $K_9,K'_9$, in that order. For a
matrix $A$ put $\pi(A)=\Pi_b A S_b$. The required products
are displayed below. They also give a short way to reproduce
the calculation in \texttt{simple\_ext.py}.
\begin{align*}
 \pi(K_8)&=-C_{35}/5,\\
 \pi(K'_8-K_3G_5-K_5G_3+G_3G_5)
   &=\tfrac12(M_3M_5+M_5M_3)+7C_{35}/10,\\
 \pi(K_9-G_9)&=M_9,\\
 \pi(K'_9-K_6G_3+K_3G_3^2/2-G_3^3/6)&=M_3^3/6.
\end{align*}
Indeed the matrices inside $\pi$ are the coefficients obtained
by multiplying the two factors of $R$ in their specified order.
The same computation at six gives
$\pi(K_6-K_3G_3+G_3^2/2)=M_3^2/2$.
Thus the ordinary matrix logarithm removes the symmetrized
product at eight. At nine its coefficient on $\zeta_3^3$ is
$(1/6-1/2+1/3)M_3^3=0$. We obtain
\[
 \log H(X)=\sum_{j\in\{3,5,7,9\}}\zeta_jM_jX^j
                  +d_{35}C_{35}X^8+O(X^{10}).
\]
Finally let $A=\log H(YX)$ and $B=-\log H(X)$. In
$\log(\exp A\exp B)$ the first two terms are $A+B$ and
$[A,B]/2$. The degree-three matrices commute with one another,
so the commutator starts at degree eight. Every bracket with
another factor starts at degree eleven or later. The degree-eight
term of $[A,B]/2$ is
$(Y^5-Y^3)\zeta_3\zeta_5 C_{35}/2$. This proves
\eqref{rs:nine}, including the sign for the indicated order of
the transfer product.
\end{proof}

\paragraph{Extraction and comparison.}
In any of the three rows the matrices $M_3,M_5$ and the
commutator have nonzero upper right entries. At any single height
one therefore recovers $\zeta_3,\zeta_5$ from the degree-three
and degree-five logarithmic coefficients, followed by
\[
 Z_{35}=\frac72\zeta_3\zeta_5-
 \frac{5}{Y^8-1}\left(
   \frac{[X^8](\log T^{(a)}(X))_{12}}{(C_{35})_{12}}
       -\frac{Y^5-Y^3}{2}\zeta_3\zeta_5\right).
\]
The divisions are in $\Q_p$. In particular they require no
assumption about nonvanishing of a period. This is a common
recovery formula and makes no assertion of independence of the
double value from products or single values.

As a separate finite check, \texttt{simple\_ext.py} uses the
same prime and seed sets as Section~\ref{rs:low}, now modulo
$p^{10}$. In the ordinary expansion of $T(z/p)$ it includes
$\ell_9M_9+\ell_3^3M_3^3/6$ at nine and
$\ell_3\ell_5(M_3M_5+M_5M_3)/2$ at eight. The omitted degree-eight
term is $z^8C_{35}D_{35}(p)/p^8$. At $z=pn$ it determines the
single common factor $D_{35}(p)$ from the first coordinate of
$\mathrm D$ at $n=1$, where the multiplier is $-20$.
The remaining $138$ coordinates agree with that same factor.
The ten terms of the unit-average computation used previously
suffice, since an error of valuation eight is multiplied by at
least $p^3$. This test compares the three recurrences after
eliminating a scalar. It does not evaluate the double integral
independently.

\section{A symmetric summation for E and the Domb row}
\label{rp:E}

Here the ordinary Domb summand replaces the summand of
\cite{I} for $(\alpha)$. This change removes a nonconstant
rank-two differential equation from the weight-zero calculation.

\subsection{Two coordinates at the point of summation}
Put $m=2$ for E and $m=3$ for $(\alpha)$, and put
$\sigma=(-1)^{m-1}$. With a nonnegative upper argument $n$ let
\[
 w_m(n,k)=\binom nk^{m-1}\binom{2k}k\binom{2n-2k}{n-k},
 \quad u_j(n)=\sum_{k=0}^n k^j w_m(n,k),\qquad A(n)=u_0(n).
\]
Symmetry gives $u_1=nA(n)/2$. For $k\ge1$ one has
$k^m w_m(n,k)=2n^{m-1}(2k-1)w_m(n-1,k-1)$.
Thus $u_m(n)=2n^m A(n-1)$. For $m=2$ the representation of E
is that of \cite[Section~4]{I}. For $m=3$ the third central moment
vanishes, giving
$u_2(n)=n^2(A(n)/6+4A(n-1)/3)$.
For completeness let $v_i=u_i(n-1)$. The same shift identity gives
\[
 u_4(n)=2n^2(2v_2+3v_1+v_0),\qquad
 u_5(n)=2n^2(2v_3+5v_2+4v_1+v_0).
\]
Substituting these and the first three moments in
$\sum_{i=0}^5\binom5i(-n/2)^{5-i}u_i(n)=0$ gives
\[
 -\frac{n^2}{12}\big(n^3A(n)-(2n-1)(10n(n-1)+4)A(n-1)
                  +64(n-1)^3 A(n-2)\big)=0.
\]
The values $A(0)=1,A(1)=4$ identify the row.

Write $\theta=t\,d/dt$ and take the double cover $t=y^2$.
For a formal parameter $X$ use the equation
\begin{equation}\label{rp:ode}
 (\theta-X-1/2)\theta^m f
       =\sigma t(\theta+1/2)(\theta-X)^m f .
\end{equation}
The coefficient ratio of the polynomial $\sum w_m(n,k)t^k$
is precisely the ratio for this equation at $X=n$.
Define
\[
 F_j=X^{-j}\theta^j f,\qquad
 S=\sum_{j=0}^{m-1}(-1)^{m-j}\binom mj F_j,\qquad
 W=\frac{F_m-\sigma t(F_m+S)}{y}.
\]
Our state $Z$ has entries $F_0,\ldots,F_{m-1},W$. The equation gives
\begin{align}
 F_m&=\frac{yW+\sigma y^2 S}{1-\sigma y^2},&
 \theta F_j&=X F_{j+1}\quad(0\le j<m),&
 \theta W&=X F_m/y .\label{rp:state}
\end{align}
For the last equality, differentiate $yW$ and cancel the terms
with coefficient $1/2$ using \eqref{rp:ode}. After multiplication
by $2\,dy/y$, the system is $dZ=X\mathcal N_m Z$, with
$\mathcal N_m$ logarithmic at $0,\infty$ and the two roots of
$1-\sigma y^2$. The apparent factor $1/y$ in the last equation
cancels by the first. The matrices have constant algebraic residues.
At $y=0$ the residue is $2\operatorname{diag}(J_m,1)$, where
$J_m$ has ones on the first superdiagonal and zeros elsewhere.

Let $B_m$ be the following constant matrices, now unrelated to
Bernoulli numbers.
\[
 B_2=\begin{pmatrix}1&0\\1/2&0\\0&4\end{pmatrix},
 \qquad
 B_3=\begin{pmatrix}1&0\\1/2&0\\1/6&4/3\\0&4\end{pmatrix}.
\]
At $y=1$ the vectors $B_m v$ are the initial conditions for the
reflection-invariant analytic solutions. Indeed for $m=2$ the point
is ordinary. For $m=3$ the residue kernel imposes $W+S=0$,
as seen from \eqref{rp:state}. The recursion in positive local
degree is invertible over $\Q_p[[X]]$, so each vector in that
kernel gives exactly one analytic germ. Reflection is
$f(t)\mapsto t^X f(1/t)$. It preserves \eqref{rp:ode} by
$\theta\mapsto X-\theta$ and interchanges the two sides up to
a common factor. In either case invariance is equivalent to
$F_1=F_0/2$ since $F_2$ transforms to $F_2-2F_1+F_0$.
The free values are $F_0,F_2$. For $m=3$, $W=-S$ on the kernel.
In particular the actual polynomial at $X=n>0$ gives
$B_m(A(n),A(n-1))^{\mathsf t}$ at $y=1$.

\subsection{Frobenius in the two origin sectors}

Use $g$ for the complete-block factorial logarithm normalized by
$g(0)=0$. Put
\begin{align*}
 H_m(X,k)={}&(m-1)g(X)+g(2k)+g(2X-2k)
                    -(m+1)(g(k)+g(X-k)),\\
 P_j(Y,K)={}&\prod_{a=0}^{j-1}
 \frac{(2K+2a+1)(Y-K-a)^m}{(K+a+1)^m(2Y-2K-2a-1)}
                  \qquad (j\ge0),\\
 P_{-j}(Y,K)={}&P_j(Y,Y-K)\qquad (j>0).
\end{align*}
For $b=(p-1)/2$ define the scalar digit operator
\begin{equation}\label{rp:digit}
 \widehat f(t)=\sum_{j=-b}^{b} t^j
  \left( e^{H_m(X,\theta)} P_j(pX,p\theta) f\right)(t^p),
\end{equation}
where the derivatives act before substitution.
All denominators in the finite product have unit constant terms.
The coefficients of total degree $d$ in each multiplier have
valuation at least $d-v_p(d!)$ by balance and the factorial
estimate. Expressing derivatives against \eqref{rp:state} increases
the rational degree by a bounded amount per derivative. Thus
\eqref{rp:digit}, with the derivatives needed for the other state
entries, defines an overconvergent matrix away from the indicated
punctures, initially with a bounded Laurent pole in $X$.

\begin{lemma}\label{rp:origin}
The operator \eqref{rp:digit} is horizontal, taking parameter $X$
to $pX$ above $y\mapsto y^p$. Its origin matrix in the normalized
logarithmic system \eqref{rp:state} is
\[
 D_m(X)=\operatorname{diag}\left(
 e^{H_m(X,XJ_m)},\,
 (-1)^{b(m+1)}
 e^{2m g(X)-m g(2X)+2(m+1)X\log(2^{p-1})}\right).
\]
\end{lemma}

\begin{proof}
For a solution starting with $t^k$, its successive coefficients
are obtained by multiplying by $P_j(X,k)$ for all $j\ge0$
when the denominators are nonzero. In \eqref{rp:digit} consecutive
digits inside one block have the required ratio at parameter
$pX$. At the crossing from $b$ to $-b$ in the next block, the
ratio follows from
\[
 e^{H_m(X,k+1)-H_m(X,k)}P_1(X,k)=P_p(pX,pk).
\]
This is an identity of rational functions after expanding the
increments of $g$. It follows by splitting complete factorial
blocks at integers $0\le k<n=X$ and then by polynomial identity,
since for fixed $k$ there are infinitely many $n$ and then
infinitely many $k$. It continues after cancellation to the
logarithmic initial conditions below.

For $k=Xr$ with $r^m=0$ the initial term $t^{Xr}$ gives a full
logarithmic family of $m$ solutions, since the missing incoming
term is killed by $k^m$. The negative digits on this initial
term vanish by the same factor. Its normalized state starts in
the first $m$ entries with $(1,r,\ldots,r^{m-1})^{\mathsf t}$,
an eigenvector of $J_m$ in the truncated ring, and has zero
initial $W$. Therefore the matrix on this sector is
$e^{H_m(X,XJ_m)}$. The remaining initial exponent is
$k=X+1/2$, for which the first output exponent is
$pk-b=pX+1/2$. In both cases the scalar Frobenius series exist
termwise in the parameter since for a positive index the
denominators at $X=0$ are nonzero in characteristic zero.
The two sectors constitute a fundamental system, proving
horizontality first near zero and then by the identity principle.
The decomposition into even and odd powers of $y$ in the scalar
equation also shows that there is no mixing of the sectors.

In the second sector the leading $W$ is $(k/X)^m y^{2X}$.
Consequently the remaining diagonal entry is
\[
 e^{H_m(X,X+1/2)}
 P_b(pX,-p/2)\left(\frac{1+2pX}{p(1+2X)}\right)^m .
\]
Let $O(X)=\prod_{1\le j<p,\ j\ {\rm odd}}(1+2pX/j)$,
$E(X)=\prod_{j=1}^b(1+pX/j)$.
Reversing the order of the factors of $P_b$ shows that the
product after the exponential equals
$(-1)^{b(m+1)}O(X)^m/E(X)$.
In fact the numerator factors depending on $X$ use the odd
integers $3,5,\ldots,p$ and the last displayed power replaces
$p$ by $1$. At $X=0$ the product of the ratios of the two
odd progressions to the power $m$ gives $((-1)^b p)^m$, and the
remaining signs give $(-1)^b$, before division by $p^m$.

We record the duplication identity
\[
 g(X+1/2)-g(1/2)=g(2X)-g(X)+\log O(X)
                          -2X\log(2^{p-1}).
\]
To verify it, take the difference at $X+1$ and $X$, and use
$g(v+1)-g(v)=\sum_{a=1}^{p-1}\log(1+pv/a)$.
The numerators in the products for $X+1/2$ and $X$, after
doubling, run over $2pX+2a+p,2pX+2a$. Those for the two
increments at $2X$ run over $2pX+a+p,2pX+a$.
The first pair replaces exactly the odd indices below $p$
by those indices shifted by $2p$. The denominator contributes
$2^{-2(p-1)}$. Both sides vanish at zero, hence agree by
continuity on $\Z_p$. Using oddness of $g$, $g(-1)=0$, and
$g(2X+1)-g(2X)=\log(O(X)E(X))$ proves the formula for $D_m$.
\end{proof}

\subsection{Comparison by moments close to zero}

Let $\Phi_m(X)$ be the Coleman transport of \eqref{rp:state}
from zero to one on the $y$-line, with parameters $y,1-y$
and unit tangents. Use ordinary evaluation at one for E.
Let $C_m$ select the first entry and one quarter of the last.
In particular $C_m B_m=1_2$.

\begin{theorem}\label{rp:two}
For these two rows, at every $p\ge5$,
\[
 \Phi_m(pX)D_m(X)\Phi_m(X)^{-1} B_m=B_m T(X).
\]
Consequently the degree-$j$ entries are finite expressions of
weight $j$ with at most $j$ nonzero letters, counting each
logarithm as one. The letters on the $y$-line are at zero and
the two roots of $1-\sigma y^2$, with endpoint one. This gives
level four for E and level two for $(\alpha)$.
\end{theorem}

\begin{proof}
In \eqref{rp:digit} an analytic germ at one gives an analytic
output. On the closed disc $|1-t|_p\le R<1$ the norm of $\theta$
is at most $R^{-1}$ and $t\mapsto t^p$ preserves the disc.
Choose $R$ close enough to one for the multiplier estimates to
dominate this cost. Convergence holds coefficientwise in $X$,
including derivatives. On the outer annulus this gives the
continued Frobenius map by uniqueness, so the tangential
constant equals the value of this germ. Reflection of the input
reflects the output, since it interchanges $k$ and $X-k$, fixes
$H_m$ and interchanges $j$ with $-j$. Thus the map on the left
has image in $\operatorname{im} B_m$. Its entries have pure weight
in each degree by the logarithmic system and the formula for
$D_m$. In that formula the linear term of $g$ cancels, and the
higher odd terms are the unit moments. In particular a single
logarithm of two is available from the letter at $-1$ when
working at level two or four.

We verify the identity with the original transfer without a
uniqueness assumption on a formal series from its integer
samples. For a reflected analytic germ let
$U_j=(\theta^j f)(1)$. Its first three values are the same
polynomial rows in $(A(X),A(X-1))^{\mathsf t}$ as in the
preceding integer calculation, with this last notation standing
for arbitrary initial data. In the Domb case $U_2$ uses the
coefficient $1/6$ of $A(X)$. For higher orders the two
polynomials
\[
 K(k)=k^m(2X-2k+1),\qquad N(k)=(2k+1)(X-k)^m
\]
give the zero moment of $K(k)P(k-1)-N(k)P(k)$ by applying
$P(\theta-1)$ to the scalar equation.
This holds for the actual sums by telescoping, too.
For $P(k)=k^a$, $a\ge0$, the leading coefficient is $-4$ at
degree $a+3$ for E, and $2(a+1-2X)$ at degree $a+3$ for
$(\alpha)$. Thus the moment rows are integral polynomials for
E and have integral numerators with denominator dividing
$\prod_{i=1}^{j-2}(i-2X)$ for $U_j$ in the Domb case.
This statement uses integrality over $\Z_p$ for $p\ge5$.

Here are the details of the limiting argument, also useful when
a pivot moves. To obtain the first and second coordinates of the
output, evaluate \eqref{rp:digit} and its second derivative under
$\theta$ at one, then solve for the preceding entry by the
displayed moment formulas at $pX$. Clear the possible division
by $X^2$ throughout. In total degree $d$ of the digit multiplier
the derivatives require moments of index at most $d+2$ and
the coefficient valuation is at least $3d/4-O(1)$.
For the output of the analytic germs one may interchange
the multiplier sum and evaluation by the preceding disc estimate.
After reduction by the moment recurrence each summand now has
integral numerator up to the same valuation and denominator
dividing $\prod_{i=1}^{d}(i-2X)$, or denominator one.
For any fixed Taylor order $s$, the coefficient loss is at most
$v_p(d!)+s\log_p(d+1)$ by geometric expansion of the factors.
This proves coefficientwise convergence and a positive linear
saving for the large-$d$ tail at each fixed order.

For integer samples take $n=ap^h$, $a=1,2$, and use
$d\le\lfloor p^{h/2}\rfloor$ for the retained part. The moments
at these indices follow the same recurrence, since $i<2n$.
Expansion through degree $s$ at $X=n$ leaves an error of
valuation at least
\[
 (s+1)h+3d/4-v_p(d!)-(s+1)\log_p(d+1)-O(1).
\]
The bound follows by expanding each inverse factor, since
$|2n/i|_p<1$ throughout. The omitted integer moments are integral
before reduction and the actual digit terms have linear
valuation gain. The omitted formal coefficients through degree
$s$ have the preceding tail bound. Hence the formal matrix
obtained after clearing $X^2$ gives the integer output through
order $s$ with error of valuation at least $(s+1)h-O_s(1)$.
The integer output is exactly $n^2 T(n)X(n)$ by block splitting
in the original sum. The endpoint omissions vanish in the
positive shifts at $k=n$ and the negative shifts at $k=0$.
Here $X(n)$ denotes the original recurrence column of \cite{I}.

Subtract the Taylor polynomial of $X^2 T(X)$ through degree $s$.
If a first difference occurs in degree $s$, divide the two
integer comparisons by $n^s$ and let $h$ grow. The difference
matrix in degree $s$ then sends both columns to vectors tending
to zero. The two columns have uniformly bounded inverses as
a pair by \cite[Section~4]{I}, with initial determinants $-4$
and $-12$, respectively. Thus the difference is zero.
This proves equality at every order, and one cancels $X^2$.
\end{proof}

For height $h$ the same formula replaces $pX$ in the leftmost
factor by $p^hX$ and replaces $D_m(X)$ by
$D_m(p^{h-1}X)\cdots D_m(X)$. The intervening transports cancel
before coefficient extraction, so the weight bound is uniform.

\section{The Domb transfer through degree six}
\label{rd:sec}

We give an explicit reduction for $(\alpha)$ in the coordinates
of Section~\ref{rp:E}. Put $L=\log 2$,
$\zeta_j=\operatorname{Li}_j(1)$ for $j>1$ and
\[
 V(X)=\diag(1,\exp(6LX)),\qquad
 \widetilde T(X)=V(pX)^{-1}T(X)V(X).
\]
Throughout this section the polylogarithms are Coleman functions,
with $\operatorname{Li}_1(z)=-\log(1-z)$.
Define for $j=4,5,6$
\[
 R_j=-\zeta_j+\sum_{i=1}^j
       \frac{L^{j-i}}{(j-i)!}\operatorname{Li}_i(1/2)-\frac{L^j}{j!},
 \qquad
 P_\pm=\begin{pmatrix}0&64\\\pm1&0\end{pmatrix}.
\]
For the sixth degree use one further explicit Coleman integral
\[
 H_6=\int_0^1
 \frac{(L-\log(1+y))^4}{4!}\log y\,
 \big(d\log(1-y)-d\log(1+y)\big)
\]
with the tangents of Theorem~\ref{rp:two}.

\begin{theorem}\label{rd:coeff}
There is a unique matrix $U(X)\in 1_2+X\Mat_2(\Q_p[[X]])$
with $\widetilde T(X)=U(pX)U(X)^{-1}$.
Writing $U_j=[X^j]U(X)$, we have $U_1=U_2=0$ and
\begin{align*}
 U_3&=\zeta_3\begin{pmatrix}-2/3&56/3\\-7/24&2/3\end{pmatrix},
 & U_4&=2R_4 P_+,\\
 U_5&=\zeta_5\begin{pmatrix}-7/3&196/3\\-49/48&7/3\end{pmatrix}
           +12R_5 P_-,\\
 U_6&=-\tfrac52\zeta_3^2\,1_2+
        \left(68H_6+276R_6-\tfrac{119}{32}\zeta_3^2\right)P_+ .
\end{align*}
Consequently
\[
 \widetilde T(X)=1_2+\sum_{j=3}^6(p^j-1)X^j U_j
                     -(p^3-1)X^6 U_3^2+O(X^7).
\]
For height $h$ the analogous normalized product has the same
formula with $p$ replaced by $p^h$ in the explicit powers only.
\end{theorem}

\begin{proof}
Write $J=J_3$ and use the matrices $B_3,C_3,\Phi_3$ of
Section~\ref{rp:E}. Put
\begin{align*}
 G_1&=\diag(0,0,0,8),\\
 G_j&=\frac1j\diag\big(2\cdot1_3+(2^j-4)(1_3-J)^j,\,
                             3(2-2^j)\big)\qquad(j\ge3\ \text{odd}),\\
 \Lambda(X)&=\exp\left(XL G_1-
      \sum_{\substack{j\ge3\\j\ {\rm odd}}}X^j\zeta_j G_j\right),
 \qquad A(X)=\Phi_3(X)\Lambda(X).
\end{align*}
The $G_j$ commute. As $J^3=0$ the origin formula of
Lemma~\ref{rp:origin} gives $D_3(X)=\Lambda(pX)\Lambda(X)^{-1}$.
Here the sign in the last entry is positive, the linear part
of $g$ cancels and $[X^j]g=-(p^j-1)\zeta_j/j$ for odd $j\ge3$.
Thus $A(pX)A(X)^{-1}B_3=B_3 T(X)$.
For $Y(X)=A(X)^{-1}B_3$ we have $Y(pX)T(X)=Y(X)$.
The matrix $C_3Y(X)$ is invertible with constant term $1_2$.
Consequently $Y(X)(C_3Y(X))^{-1}$ is invariant under $X\mapsto pX$.
Each positive degree vanishes since $p^j-1\ne0$, leaving $B_3$.
It follows that $A(X)B_3=B_3 C_3 A(X)B_3$. Hence
\[
 U(X)=V(X)^{-1} C_3 \Phi_3(X)\Lambda(X) B_3
\]
has the required property. Uniqueness follows by taking the
quotient $U^{-1}U'$ for any second solution $U'$ and using the
same invariance. Expansion gives the stated transfer coefficients.
At height $h$ the product telescopes to $U(p^hX)U(X)^{-1}$.

We detail the rational reduction of this formula. Write
$*,a,b$ for $d\log y,d\log(1-y),d\log(1+y)$, respectively,
and $I(w)$ for the integral from zero to one with the outermost
letter first. Then $I(b)=L$ and $I(*^{j-1}a)=-\zeta_j$ for $j>1$.
Integration first in the outer $b$'s gives
\[
 R_j=I(b^{j-1}a)-I(b^j),\qquad
 H_6=I(b^4a*)-I(b^5*).
\]
Indeed the first term for $R_j$ is the integral of
$(-\log z)^{j-1}d\log(1-z)/(j-1)!$ from $1/2$ to $1$
after $z=(1+y)/2$. A primitive is
$-\sum_{i=1}^j(-\log z)^{j-i}\operatorname{Li}_i(z)/(j-i)!$,
as seen by differentiation. The remaining power integral is
$L^j/j!$. For $H_6$ the innermost letter integrates to $\log y$,
and the four outer copies of $b$ give the fourth divided power
in the displayed integral. These iterated integral identities
also follow by expanding the powers and applying shuffle.

From \eqref{rp:state}, the coefficient of $X^j$ in $\Phi_3(X)$
is $\sum_{|w|=j}I(w)N_{w_1}\cdots N_{w_j}$, where
\[
 N_* =2\diag(J,1),\quad
 N_a=\begin{pmatrix}0&0&0&0\\0&0&0&0\\1&-3&3&-1\\1&-3&3&-1\end{pmatrix},
 \quad
 N_b=\begin{pmatrix}0&0&0&0\\0&0&0&0\\1&-3&3&1\\-1&3&-3&-1\end{pmatrix}.
\]
Thus every coefficient to check is a rational row on words,
using shuffle to expand the exponentials and matrix products.
We give the complete elimination rule, implemented in
\texttt{domb\_low.py}. Use lexicographic order $*<a<b$.
A word is admissible if it starts away from $a$ and ends away
from $*$. In degree one use $I(a)=I(*)=0$. For $2\le j\le6$
use the following rows.
\begin{enumerate}
\item For each split $j=r+s$ with $1\le r\le s$ take all pairs of
admissible words of lengths $r,s$, in lexicographic order within
an equal-length pair. Allow also $a$ as the first word for $r=1$.
Use their shuffle minus the colored series product of
\cite[Section~4]{VIII}, including its single logarithmic regularization.
Explicitly, parse each word into blocks $*^{k-1}c$.
Number $a,b$ by $0,1$ and encode the block as $(k,c-c_{\rm prev})$
modulo two in the second slot, starting with $c_{\rm prev}=0$.
Interleave the two lists, allowing a tie of one entry from each.
A tie adds the indices, adds the colors modulo two, and contributes
a minus sign. Decode by cumulative colors.
\item In even degree use $I(*^{j-1}a)=0$. For each admissible word
on $*,a$ use its value minus $2^{\#*}$ times the sum over all
replacements of each $a$ independently by $a$ or $b$. This follows
by pullback under $y\mapsto y^2$, with no tangent correction
for admissible words.
\item Shuffle every generated row of weight $i=1,2$ with $i<j$
against every word of length $j-i$.
\end{enumerate}
Omitting zero rows, exact rational elimination gives
\[
\begin{array}{c|rrrrrr}
 j&1&2&3&4&5&6\\ \hline
 \text{rows}&2&10&58&183&560&1751\\
 \text{columns}&3&9&27&81&243&729\\
 \text{rank}&2&8&25&78&238&721\\
 \text{rank with the four differences}&2&8&25&78&238&721
\end{array}
\]
Here the four differences are the four entries of
$[X^j](V^{-1} C_3\Phi_3\Lambda B_3)$ minus the proposed $U_j$,
with all scalar periods replaced by their words above.
The last two rows prove all the coefficient identities without
an assumption of linear independence of periods.
\end{proof}

In particular $U_3^2=-5\zeta_3^2\,1_2$. Since $V$ fixes the first
coordinate, with $\ell_j=(1-p^{-j})\zeta_j$ the original transfer gives
\[
 T(z/p)_{11}
 =1-\tfrac23\ell_3 z^3-\tfrac73\ell_5 z^5
      -\tfrac52\ell_3^2 z^6+O(z^7).
\]
Thus the diagonal entry already recovers the two ordinary
Kubota--Leopoldt values in weights three and five. The reduction
of the full matrix through degree five also uses classical
polylogarithms at $1/2$. It makes no independence assertion for
these additional values.

\section{Fractional exponents in the fifths and two Cooper rows}
\label{rc:sec}

This section treats $(\eta)$ at $p\ge7$ and $s_7,s_{18}$ at
$p\ge5$, in the coordinates of the recurrence table. In particular
the argument includes $(s_7,7)$. We give the construction with an
indicial polynomial of arbitrary multiplicity at zero. The nonzero
exponents require a correction to the digit operator. Simply applying
the digit multiplier to a power series with a fractional starting
power would miss the first coefficient of the image.

Write $t$ for a generating variable, $\theta=t\,d/dt$,
$X$ for the formal parameter of the transfer, and $h$ for the
summation index. A level $N$ expression in this section uses algebraic
constants and Coleman integrals on the line punctured at
$0,\infty,\mu_N$ from zero to one, regularized in $u,1-u$.
Its length bound counts letters, additively in products. We allow
shorter words and length zero. Throughout this section
$z^{\underline j}=\prod_{i=0}^{j-1}(z-i)$ and
$z^{\overline j}=\prod_{i=0}^{j-1}(z+i)$.

\begin{theorem}\label{rc:main}
For $s_7,s_{18},(\eta)$ respectively, set $N=2,6,5$.
Each entry of $[X^m]T(X)$ has a finite level $N$ expression
of length at most $8(m+70)$. The construction in
\eqref{rc:final} involves no unknown scalar. For the two Cooper
rows the second coordinate is $(1-\kappa n)u_{n-1}/n$.
\end{theorem}

\subsection{The three generating equations}
For positive $n$ use the following weights from \cite{I}, with
$h=0,\ldots,\lfloor n/2\rfloor$, $0,\ldots,\lfloor n/3\rfloor$
and $0,\ldots,n$, respectively.
\[
\begin{array}{c|l}
 &w(n,h)\\ \hline
s_7&\displaystyle
 \frac{(2n-h)!(2n-2h)!}{h!^2(n-h)!^3(n-2h)!}\\[4pt]
s_{18}&\displaystyle
 (-1)^h\frac{(2h)!(2n-2h)!(2n-3h-1)!}
 {h!^3(n-h)!^3(n-3h)!}\\[4pt]
(\eta)&\displaystyle
 (-1)^h\binom nh^3\binom{4n-5h-1}{3n-1}
\end{array}
\]
The last binomial uses the polynomial convention at negative upper
arguments. Both ends of its summation interval are needed.
The following $a_X,b_X$ are auxiliary polynomials in $h$.
They are unrelated to the step coefficients in the recurrence table.
\begin{align*}
s_7:\quad
 a_X(h)&=(X-h)^2(X-2h)^{\underline2},&
 b_X(h)&=2h^2(2X-h+1)(2X-2h+1),\\
s_{18}:\quad
 a_X(h)&=-(2h+1)(X-h)^2(X-3h)^{\underline3},&
 b_X(h)&=a_X(X-h),\\
(\eta):\quad
 a_X(h)&=-(X-h)^3(X-5h)^{\underline5},&
 b_X(h)&=h^3(4X-5h)^{\overline5}.
\end{align*}
Factorial cancellation gives
$b_n(h+1)w(n,h+1)=a_n(h)w(n,h)$, including the boundaries.
For $(\eta)$, clear the common falling products in the binomial
identity first to retain the internal zero interval.
Divide both polynomials by their common leading coefficient
$4,54,-5^5$, respectively, for the differential calculation.
Call the resulting monic polynomials $a,b$, retaining the
parameter $X$ implicitly. Put
\[
 \mathcal L_X=b(\theta)-t\,a(\theta),\qquad
 \Delta_X f=a(h)f(h+1)-b(h)f(h).
\]
Write $d_*=2r$ for the common degree. The generating equation
$\mathcal L_X F=0$ implies the relation $[\Delta_X f]=0$
for the functional $[P]=(P(\theta)F)(1)$ on any solution analytic
at one. Indeed $f(\theta)t=t f(\theta+1)$. The finite sums
against $w(n,h)$ satisfy the same relation.

The following table lists $r$, the roots of $b$ with multiplicity
and a list $\mathcal J$ of rational numbers.
\[
\begin{array}{c|c|l|l}
&r&\text{roots of }b&\mathcal J\\ \hline
s_7&2&0,0,\,2X+1,\,X+1/2&1,1/2\\
s_{18}&3&0,0,\,X+1/2,\,(2X+j)/3\ (0\le j<3)&1/2,1/3,2/3\\
(\eta)&4&0,0,0,\,(4X+j)/5\ (0\le j<5)&1/5,2/5,3/5,4/5
\end{array}
\]
Substitution gives two useful identities.
\begin{equation}\label{rc:base}
 \mathcal L_0=\left(\prod_{\alpha\in\mathcal J}
                 (\theta-\alpha)\right)(1-t)\theta^r,
 \qquad [h^{d_*-1}](a-b)=r .
\end{equation}
In the first identity the order of operators matters. In particular
$\Delta_X h^j$ has leading term $(j+r)h^{j+d_*-1}$.
Successive reduction to powers through $d_*-2$ costs at most
$v_p((D+r)!)$ digits in degree $D$. Each pivot $j+r$ is used
at most once along a descending path. All remaining coefficients
are integral at the allowed primes, and the total degree grows
at most linearly by the degree bound on $a,b$.

\subsection{Local solutions and their continuation}
At $t=1$ take $q=t-1$. The coefficient of $q^{k-d_*+1}$
in $\mathcal L_X q^k$ is
\[
 -k^{\underline{d_*-1}}(k-d_*+1+r).
\]
This follows from the two highest derivatives in
$(1-t)\theta^{d_*}+(b_{d_*-1}-t a_{d_*-1})\theta^{d_*-1}
+\cdots$, where the subscripts denote polynomial coefficients.
For $k\ge d_*-1$ the pivot is nonzero and independent of $X$.
Hence any prescribed $d_*-1$ initial moments $[h^j]=(\theta^jF)(1)$
for $0\le j\le d_*-2$ give a unique analytic
power series at one. To see convergence on $|q|_p<1$ coefficientwise
in $X$, use \eqref{rc:base} recursively. Solving a factor
$\theta-\alpha$ is integration against $t^{-\alpha}dt/t$
followed by multiplication by $t^\alpha$. At one the binomial
series for $t^{\pm\alpha}$ converges on this disc.
Division by $1-t$ is allowed in the Laurent expansions.
Starting from the formal solution, the integration constants
match its Taylor series, so any principal parts cancel.
Division of a Taylor coefficient by an integer in taking a
primitive costs at most logarithmically many digits in its index.
This proves convergence by induction in $X$.

At zero let $\lambda=\lambda(X)$ be any root of $b$ and $e_\lambda$
its multiplicity over $\Q(X)$. Use the algebra with
$\epsilon^{e_\lambda}=0$ and put $v=\lambda+\epsilon$.
A fundamental matrix $Y_X(t)$ has as columns the coefficients
of $1,\epsilon,\ldots,\epsilon^{e_\lambda-1}$ in the state
$(F,\theta F,\ldots,\theta^{d_*-1}F)^{\mathsf t}$ of
\begin{equation}\label{rc:series}
 F_{X,v}(t)=t^v\sum_{k\ge0}c_k(v)t^k,\qquad
 c_k(v)=\prod_{j=0}^{k-1}\frac{a(v+j)}{b(v+j+1)} .
\end{equation}
Here $t^v=t^{\lambda(0)}
 \exp((\lambda-\lambda(0)+\epsilon)\log t)$.
No two different roots differ by a nonzero constant integer over
$\Q(X)$, by the table. The series solves the equation by comparison
of consecutive coefficients, with $b(v)=0$. Fractional powers
are read on $t=u^N$, with the branch $u=1$ at $t=1$.
The state matrix has determinant
\begin{equation}\label{rc:det}
 \det Y_X(t)=V(X)t^{\sum_\lambda e_\lambda\lambda}
                      (1-t)^{-r},
\end{equation}
where $V$ is the confluent Vandermonde determinant of the listed
roots using divided derivatives. Indeed the trace in $\theta$
coordinates is $\sum e_\lambda\lambda+rt/(1-t)$.
The leading determinant at zero comes from the columns of
$v^j$ by differentiation in $\epsilon$ after removal of
the logarithmic upper triangular factors. Thus $V$ is nonzero
and its order at $X=0$ is at most $\binom{d_*}{2}$.

For every column the Laurent expansion starts in $X$-degree at
least $-2$. The only possible denominator vanishing at $X=0$
in \eqref{rc:series} is the factor at $v=\epsilon$, $j=0$ in
$s_7$ coming from the root $2X+1$. It gives at most two powers
of $X$ in the denominator since $\epsilon^2=0$ there.
All coefficients at zero in the Puiseux and logarithmic
series are rational.

We explain why continuation of these columns in each degree
uses only finite words. Having constructed orders below $m$,
solve \eqref{rc:base} with right side
$-\sum_{i>0}[X^i]\mathcal L_X\,[X^{m-i}]F$.
This uses at most $2r$ integrations, with multiplication by
rational functions on $t=u^N$. The additional homogeneous
solutions are obtained by integrating the $t^\alpha/(1-t)$
for $\alpha\in\mathcal J$ against $dt/t$ successively $r$ times
and adjoining $1,\log t,\ldots,(\log t)^{r-1}$.
The constants are fixed by the rational expansion at zero.
More explicitly the logarithmic polynomial in degree zero
is fixed first. Then one uses each $t^\alpha$ coefficient,
whose leading pivot in the indicated primitive is $\alpha^{-r}$.
The distinct numbers in $\mathcal J$ lie in $(0,1]$, so these
pivots do not mix. This also proves convergence of the prescribed
local expansions at zero by construction.

A rational one-form on the cover with poles at zero, infinity
and $\mu_N$ is a sum of logarithmic forms and a rational
differential $df$. For a word $W$, integrate $W\,df$ by parts
to replace it by $fW-\int f\,dW$. The derivative shortens the
word, so the procedure terminates. This gives rational functions
times iterated integrals, with length increasing by at most one
per integration. The coefficient in $Y_X$ of order $m\ge-2$
therefore has length at most $d_*(m+3)$. Every local coefficient
at one has this bound as well. Indeed expanding a word there
uses its tangential constant and primitives of the shorter
words, and $\log u$ at $u=1$ has zero constant.
The change from $1-u$ to $1-t$ can introduce $\log N$.
It has length one since $\prod_{\zeta\in\mu_N,\ \zeta\ne1}
(1-\zeta)=N$, and a coefficient of logarithmic degree $j$
before the change has length at most the original length minus
$j$ by the same primitive induction. Thus this change preserves
the bound.

\subsection{Factorial derivatives at fractional centers}\label{rc:g}

Use the factorial logarithm $g$ normalized by $g(0)=0$ and
$g(z+1)-g(z)=\sum_{i=1}^{p-1}\log(1+pz/i)$.
For $j\ge1$ and $\alpha\in N^{-1}\Z$, the difference
$g^{(j)}(\alpha)-g^{(j)}(0)$ has level $N$ and length at most
$j$. For $j\ge2$ the same holds for $g^{(j)}(0)$.
Here are details of both evaluations. Summing the difference
equation gives, for integers $b>0$,
\[
 g(z+b)-g(b)-g(z)=\sum_{\substack{1\le i<pb\\p\nmid i}}
                          \log(1+pz/i).
\]
Take $j-1$ derivatives at zero, divide by $b$ and let $b$ tend
to zero through powers of $p$. For $j\ge2$ the result is
\[
 g^{(j)}(0)=(-1)^{j-2}(j-1)!\,p^j L_p(j,\omega_p^{1-j}),
\]
using the unit Volkenborn evaluation in \cite{VII}. The value
is a multiple of $\operatorname{Li}_j(1)$, also when it vanishes.

Shifting $\alpha$ by an integer changes its derivative by a rational
number. It suffices to take $\alpha=a/N$, $0<a<N$.
Let $f$ be the order of $p$ modulo $N$, $q=p^{1+fL}$ and
$b=a(p^{fL}-1)/N$. Differentiating $j$ times and using oddness
of $g$ to change $-\alpha$ to $\alpha$ gives
\[
 g^{(j)}(\alpha)-g^{(j)}(0)=
 (j-1)!\,p^j\lim_{L\to\infty}
       \sum_{\substack{1\le i\le a(q-p)/N\\p\nmid i}}i^{-j}.
\]
Replacing the upper endpoint by $\lfloor aq/N\rfloor$
adds $\lfloor ap/N\rfloor$ terms. Their unit status is fixed
for large $L$ and their arguments have nonzero rational limits
since $aq\bmod N=ap\bmod N\ne0$. For the enlarged range use
the permutation $i\mapsto v=Ni\bmod q$ of the units.
Here $0<v<q$ and
$\lfloor Ni/q\rfloor=l$ if and only if
$v\equiv-lp\bmod N$, for $0\le l<N$.
Thus $l<a$ selects the required interval and
$i^{-j}\equiv N^j v^{-j}\bmod q$. Fourier expansion of these
residue indicators uses only $\zeta\in\mu_N$.

For completeness, the unweighted complete unit sum tends to
zero by the Volkenborn limit. For $\zeta\ne1$ we use
\begin{equation}\label{rc:depletion}
 \lim_{L\to\infty}\sum_{\substack{0<v<q\\p\nmid v}}
       \frac{\zeta^v}{v^j}
  =(1-\zeta^p)\left(\operatorname{Li}_j(\zeta)
                -p^{-j}\operatorname{Li}_j(\zeta^p)\right).
\end{equation}
To verify the analytic step, put
$D_j(z)=\operatorname{Li}_j(z)-p^{-j}\operatorname{Li}_j(z^p)$,
including $\operatorname{Li}_0=z/(1-z)$. These functions are
overconvergent outside the residue disc of one and vanish at
zero and infinity. For $D_0$ this follows from the rational
formula. If it holds for $D_{j-1}$, the form
$D_{j-1}(z)\,dz/z$ extends across zero and infinity and has
an overconvergent primitive on that closed disc in the coordinate
$1/(1-z)$. Indeed termwise integration still has radius greater
than one. Normalize to vanish at zero. Agreement there and Coleman
uniqueness identify the primitive with $D_j$. The vanishing at
infinity follows from $D_j(1/z)=(-1)^{j-1}D_j(z)$.
For $j=1$ this identity follows from the logarithm formula.
For $j>1$ differentiate and use
$\operatorname{Li}_j(z)+(-1)^j\operatorname{Li}_j(1/z)
=-(\log z)^j/j!$, itself obtained by induction and evaluation
at one using the even vanishing.

Now the numerator sum on the left of \eqref{rc:depletion}, with
$z$ in place of $\zeta$, divided by $1-z^q$ has Taylor coefficients
at zero congruent to those of $D_j$ modulo $q$, by periodicity
of inverse powers of units. The congruence holds on the entire
closed disc $|1-z|_p\ge1$ including infinity. In the coordinate
$z/(1-z)$ this is the Gauss bound for a power series on the
closed unit disc, and substitution $z=w/(1+w)$ preserves integral
coefficients. Evaluating at $\zeta$ proves \eqref{rc:depletion}.
The polylogarithms at $\zeta$ are words of the given level
by scaling the integration variable. This proves the claims
about the factorial derivatives.

\subsection{The digit operator with the missing terms restored}
Let $\rho(X,h)$ be the aligned multiplier. In the listed order
of rows, its explicit expressions are $\exp(\Lambda_7)$,
$p^{-1}\exp(\Lambda_{18})$ and $\exp(\Lambda_5)$, where
\begin{align*}
 \Lambda_7={}&g(2X-h)+g(2X-2h)-2g(h)-3g(X-h)-g(X-2h),\\
 \Lambda_{18}={}&g(2h)+g(2X-2h)+g(2X-3h)\\
                &\quad-3g(h)-3g(X-h)-g(X-3h),\\
 \Lambda_5={}&3g(X)-3g(h)-3g(X-h)+g(4X-5h)-g(X-5h)-g(3X).
\end{align*}
For the two last rows $\rho(X,X-h)=\rho(X,h)$ by oddness of
$g$. The factor $1/p$ occurs because one factorial in $s_{18}$
ends in $-1$. Write $a^+,b^+$ for $a,b$ with parameter $pX$
and set
\[
 H_i(h)=\rho(X,h)\prod_{j=0}^{i-1}
      \frac{a^+(ph+j)}{b^+(ph+j+1)}
 \qquad (0\le i\le p).
\]
One has the identity
\begin{equation}\label{rc:block}
 H_p(h)=\frac{a(h)}{b(h+1)}\rho(X,h+1).
\end{equation}
This follows by factoring the factorials into units and multiples
of $p$ at integral arguments strictly inside the low interval of
support. The powers of $(p-1)!$ cancel by linear balance.
Such pairs are dense in $\Z_p^2$ since the upper parameter may
be increased by any sufficiently large multiple of a power of
$p$. Clearing denominators proves the identity of analytic
functions, hence also their formal identity.

For $0\le i<p$, all possible nonunit denominators in $H_i$ divide
$b(h+1)$ up to constants. Indeed the root $0$ would occur only
at $j=p-1$. A nonzero intercept $\gamma\in(0,1]$ of a root
$\gamma+cX$ of $b$ contributes a nonunit linear factor only for
$j+1\equiv\gamma\bmod p$. In that event the root of the factor
in $h$ is $\gamma'+cX-1$ with
$\gamma'=1+(\gamma-j-1)/p\in(0,1]$. Multiplication by $p$
permutes these intercepts modulo one within each slope,
including the singleton $1$ for $s_7$. Roots with intercept zero
and nonzero slope again require $j=p-1$.
Consequently, after a fixed denominator in $X$ is allowed,
we can choose restricted functions $P_i,Q_i$ satisfying
\begin{equation}\label{rc:split}
 H_i(h)=P_i(h)+\frac{a(h)}{b(h+1)}Q_i(h+1).
\end{equation}
To construct them take $Q_i(h+1)$ to be the polynomial remainder
of $b(h+1)H_i(h)$ times the inverse of $a(h)$ modulo $b(h+1)$.
Coprimality over $\Q(X)$ follows by the root lists or direct
substitution. The remaining numerator is divisible by the
monic polynomial $b(h+1)$. For $i=0$ take $P_0=\rho$, $Q_0=0$.

We record the convergence used here and below. After multiplying
by a fixed nonzero polynomial in $X$, each input of total degree
$D$ gives polynomials of total degree at most $D+O(1)$ and
valuation at least $D/3-O(1)$. Indeed a unit linear denominator
expands in $pX,ph$. In each $\Lambda$ the linear terms of $g$
cancel, and the factorial bound gives this estimate after
exponentiation. The fixed inverse modulo $b(h+1)$ needs only
one resultant denominator. Monic division in $h$ does not
increase total degree, since the coefficient at $h^j$ of
$b(h+1)$ has degree at most $d_*-j$ in $X$. These estimates
allow both evaluation of the operators below and reduction by
$\Delta_X$, with residual gain at least $D/12-O(1)$.

For a solution of $\mathcal L_X F=0$ define the image
\begin{equation}\label{rc:lift}
 \widehat F(t)=\sum_{i=0}^{p-1}
 \left\{t^i(P_i(\theta)F)(t^p)
       +t^{i-p}(Q_i(\theta)F)(t^p)\right\}.
\end{equation}
The second term is essential. Let $v=\lambda+\epsilon$ be as
in \eqref{rc:series}. If $\lambda(0)=0$ put $l=0$.
Otherwise put $l=\lceil p\lambda(0)\rceil-1$. Then $pv-l$ is a
root at the new parameter, thickened by $p\epsilon$. Set
\[
 C_\lambda(X,\epsilon)=\rho(X,v)
                 \prod_{j=-l}^{-1}\frac{b^+(pv+j+1)}{a^+(pv+j)}.
\]
We claim that
\begin{equation}\label{rc:origin}
 \widehat F_{X,v}(t)=C_\lambda(X,\epsilon)\,
                         F_{pX,pv-l}(t).
\end{equation}
For the exponent $p(v+k)+i$ with $k\ge0$ the coefficient is
$c_k(v)H_i(v+k)$ by \eqref{rc:split}. These coefficients obey
the target equation by \eqref{rc:block}. The coefficient at
$pv-p+i$ is $Q_i(v)$, evaluated by multiplying \eqref{rc:split}
by $b(h+1)/a(h)$ and taking $h=v-1$. By \eqref{rc:block} this is
\[
 \rho(X,v)\prod_{j=i-p}^{-1}
                   \frac{b^+(pv+j+1)}{a^+(pv+j)}.
\]
No denominator here vanishes over the formal field. In fact the
slopes of the roots of $a$ differ from those of $b$, except for
the pairs $X$ and $X+1/2$ in $s_7,s_{18}$, and the pair $-1/2$
and $0$ in $s_{18}$. In the equal-slope cases equality after
scaling would require a half-integer shift since $p$ is odd.
If $i-p<-l$ the product contains $b^+(pv-l)=0$.
Otherwise it is exactly the target recurrence run backwards.
When $l=0$ all the negative shifts vanish.
This proves \eqref{rc:origin}, including the nilpotent powers.

Let $M(X)$ be the constant-in-$t$ matrix prescribed by
\eqref{rc:origin}. In the column for $\epsilon^j$ put
$p^k[\epsilon^{j-k}]C_\lambda$ in row $k$ of the target
root block for $0\le k\le j$, and zero elsewhere.
The Laurent order in $X$ is at least $-d_*$. Indeed the products
are empty at multiple roots, and for a simple root each affine
factor of $a^+$ can vanish at $X=0$ for at most one $j$.
All such zeros are simple for the individual factors. The
exponential in $\rho(X,v)$ has constant term one in $X$.
Indeed $\Lambda(0,h)=0$ identically by oddness, and the linear
$g'(0)$ parts cancel by balance. Its coefficient of degree $s$
in $X$ and degree $j$ in $\epsilon$ has length at most $s+j$
by the derivative calculation at centers in $N^{-1}\Z$.
It follows that $[X^s]M$ has length at most $s+d_*+2$.

We justify passing from zero to the endpoint at one in
\eqref{rc:origin}. An application of $\theta$ to a rational row
against the state differentiates the row and adds its product
with the companion differential matrix. The latter has integral
entries in $X,t,(1-t)^{-1}$ of bounded degree. Thus $D$ steps
increase these degrees by $O(D)$, and the estimates after
\eqref{rc:split} imply that \eqref{rc:lift} and its first
$d_*-1$ derivatives are represented by an overconvergent matrix
$\mathcal D_X(t)$ acting on the old state at $t^p$.
For the pullback use $(1-t^p)\equiv(1-t)^p\bmod p$.
Only fixed meromorphic denominators in $X$ have been used.
On the cover, \eqref{rc:origin} gives
\begin{equation}\label{rc:matrix}
 \mathcal D_X(t)Y_X(t^p)=Y_{pX}(t)M(X).
\end{equation}
Near zero the series comparison is valid on an outer annulus
by the linear estimates, or by expanding the rational rows
there in $t$. The identity continues to the outer annulus at
one by Coleman uniqueness on the cover. The substitution
$u\mapsto u^p$ preserves the good domain since $p\nmid N$.

If $S_X(t)$ is an analytic solution state at one, then
$Y_X(t)^{-1}S_X(t)$ is constant on that annulus by the
differential equation. Its value is the Laurent and logarithmic
constant term of the product at one. In particular the pullback
at $t^p$ has this same constant. On such a state the operator
\eqref{rc:lift} is analytic throughout the open disc at one.
Indeed on each closed disc of radius $R<1$ sufficiently close
to one, the norm of $\theta^k$ on analytic functions is at
most $R^{-k}$ by the derivative bound. Since
$|t^p-1|_p\le R$ on the disc, the estimates on $P_i,Q_i$
give convergence there. The continued state is thus analytic
at one. This argument avoids substituting $t=1$ directly in
a matrix with singular rational entries.

\subsection{Comparison of the endpoint functionals}

For a polynomial $L$ in the index, the fine moment of
\eqref{rc:lift} is the coarse moment of
\begin{equation}\label{rc:mom}
 \sum_{i=0}^{p-1}
 \big(P_i(h)L(ph+i)+Q_i(h)L(p(h-1)+i)\big).
\end{equation}
This follows by differentiating the two monomials in the lift.
We now verify that this formula gives the transfer on the
prescribed coordinates, including for analytic germs.

For the actual summation at $s_7,s_{18}$, the factorial ratio
gives \eqref{rc:mom} by \eqref{rc:split} and an index shift.
For sufficiently large $n$, none of the $b_n(h+1)$ vanish on
the support. At $h=0$ the previous-index term is absent because
$Q_i(0)=0$, as seen either from the remainder at $h=-1$ in
\eqref{rc:split} or from the negative-shift formula. At the other
end the zero of $a_n$ removes the next index. The falling products
in the numerator vanish as soon as the fine index exceeds the
support.

For $(\eta)$ a denominator can meet the internal zero interval,
so we supply the polynomial argument. Temporarily restore the
original leading coefficients of $a_X,b_X$. Write $z=4X-5h$,
$P=(z-1)^{\underline5}$ and $5i=pk+s$, $0\le s<p$.
Then $P H_i(h)$ is analytic and is a restricted factor times
\[
 (z-1-k)^{\underline{5-k}}(X-5h)^{\underline k}.
\]
In fact the $5i$ factors of the falling numerator and denominator
of the last binomial contribute this ratio after the multiples
of $p$ are removed. Equivalently the restricted factor is the
$E_i$ of \cite{I}, in its section on the unramified fifths.
For $n\ge2$ let
\[
 C(n,h)=(-1)^h\binom nh^3
       \binom{4n-5h-6}{3n-6}\Big/\prod_{j=1}^5(3n-j).
\]
Thus $w(n,h)=C(n,h)P$ and the fine weight is
$C(n,h)P H_i(h)$, including at roots of $P$, by the common
weight identity of \cite{I}. As $Q_i(h+1)$ is divisible by
$(h+1)^3$ by the same remainder calculation, write it
$(h+1)^3 V_i(h)$. Multiplying \eqref{rc:split} by $P$ and
using
\[
 C(n,h)a_n(h)=(h+1)^3w(n,h+1)
\]
gives the polynomially extended index shift, also where $P=0$.
The displayed identity follows by cancellation before
specialization of the binomials. This proves \eqref{rc:mom}
on the actual sums.

For $s_{18},(\eta)$ an odd $L$ about $pX/2$ leads to an odd
class in $h$ about $X/2$ after reduction by $\Delta_X$.
Here is the argument without reflecting a summation interval.
Write $R(h)=a(h)/b(h+1)$. Reversal of the $p-i$ final factors
of the block, \eqref{rc:block} and the symmetry of $\rho$
give $H_i(h)=R(h)H_{p-i}(X-h-1)$ for $0<i<p$.
In particular the split of the $i$th multiplier with $L$ inserted
is obtained from the $(p-i)$th split by swapping the two
polynomial parts, reflecting their arguments and changing both
signs. Explicitly if the latter is $P(h)+R(h)Q(h+1)$, the former is
$-Q(X-h)-R(h)P(X-h-1)$. Both splittings give the same reduced
class in \eqref{rc:mom}. Indeed two splittings differ by terms
$-a(h)f(h+1),b(h)f(h)$ because $a(h)$ and $b(h+1)$ are
coprime. To see this for series, divide the difference of the
second parts shifted by one by $b(h+1)$ and use the polynomial
inverse modulo $b(h+1)$ to see that the remainder is zero.
The resulting series retains the estimates already proved.
Its contribution is $-\Delta_X f$. Reflection preserves the
difference space since $b(h)=a(X-h)$. The aligned term is
already odd, proving the asserted parity.

We finish the construction. Let $\mathcal R_X$ be the two-row
linear map on states at one given by the next formulas, using
$[h^i]=(\theta^iF)(1)$. Write its entries as $A,Z$.
\begin{align*}
s_7:\quad A&=[1],&
 Z&=\frac{28[h^2]-X(8X^2-2X)A-X(7-35X)[h]}
             {3X^2(1+3X)},\\
s_{18}:\quad A&=3[X-2h],&
 Z&=-\frac{27[(X-2h)^3]+X^2(8X+3)A}{8X^2(4X+1)}.
\end{align*}
For $(\eta)$ use the moment notation $H_j=[(X-2h)^j]/2$.
With this local convention take
\[
 A=\frac{5H_1}{3X},\qquad
 Z=\frac{-125H_5-3X^4(8+9X)A+
          5(24X+42X^2+8X^3)H_3}
        {24X^4(2+9X+9X^2)} .
\]
These identities for actual summation are the changes of basis
of \cite{I}. In particular $Z$ for $(\eta)$ is the ordinary
coordinate $u_{n-1}$.

Reduction to $1,\ldots,h^{d_*-2}$, with parity when applicable,
shows that \eqref{rc:mom} for the two output coordinates factors
through $(A,Z,[h])$ in $s_7$, through $(A,Z)$ in $s_{18}$,
and through $(A,Z,H_3)$ in $(\eta)$. Indeed the odd subspaces
on the last two reduction intervals have bases of powers of
$X-2h$ with exponents $1,3$ and $1,3,5$, respectively.
The coefficients are meromorphic rows with only fixed
denominators on the closed unit disc by the estimates above.
For actual sums the output is $T(X)(A,Z)^{\mathsf t}$
at all sufficiently large positive integers. By the independence
tests of \cite{I} for the three enlarged columns (using $[h]/X$
in $s_7$ and $H_3/X^3$ in $(\eta)$) and the two ordinary
columns in $s_{18}$, the two rows must equal $(T\ \ 0)$
in the enlarged cases and $T$ in the other case. Explicitly,
clear denominators and divide by the first nonzero power of $X$
in a hypothetical difference. The chosen columns at arguments
$p^k n$ have bounded inverses as $k$ grows, so evaluation there
would force the nonzero constant row to vanish. Hence this
identity is an identity of reduced rows and holds on every
analytic solution at one.

Choose an analytic solution matrix $S_X(t)$ with two state
columns at $t=1$ by prescribing $(A,Z)=(1,0),(0,1)$
and all unused initial moments zero. In $s_7$ use $[h]=0$.
In the other two rows use powers of $X-2h$ as initial coordinates,
setting the extra odd moment and all even moments to zero.
The preceding displayed formulas solve for the other moments by
multiplication by polynomials in $X$, with constant denominators.
The resulting initial states have no pole in $X$.
Use $\operatorname{ct}_1$ for the coefficient of
$(1-u)^0\log^0(1-u)$ on the branch at $u=1$, taking it after
the indicated products. By \eqref{rc:matrix} and the endpoint
calculation,
\begin{equation}\label{rc:final}
 {\displaystyle
 T(X)=\mathcal R_{pX}\,
  \operatorname{ct}_1\left(
  Y_{pX}(t) M(X)
       \operatorname{ct}_1(Y_X(t)^{-1}S_X(t))
                 \right).}
\end{equation}
All inputs here are constructed without coefficients of $T$.
The identity is read in Laurent series before the removable
negative powers cancel.

\begin{proof}[Completion of the proof of Theorem~\ref{rc:main}]
In a coefficient of order $m$ in \eqref{rc:final}, use
\eqref{rc:det} and the adjugate. There are $d_*$ factors from
$Y$ in total. If their orders are $n_i$ and the order from
$M$ is $s$, then
\[
 \sum n_i+s\le m+4+\binom{d_*}{2},
 \qquad n_i\ge-2,\qquad s\ge-d_*.
\]
The four accounts for the worst pole in $\mathcal R_{pX}$.
The powers of $t$ in the inverse determinant have rational
expansions at one in every order of $X$. The Laurent and
logarithmic orders at one are finite in each fixed degree, so
only finite jets are needed for the two constant terms.
The constructed words have length at most
\[
 \sum_i d_*(n_i+3)+s+d_*+2
 \le d_*\left(m+4+\binom{d_*}{2}+4d_*\right)+2
 \le 8(m+70).
\]
This proves the claim in all three cases.
\end{proof}

\subsection{A logarithmic gauge and a filtration bound}
\label{rc:sharp}

The preceding argument establishes finiteness without a special
basis. We now remove the loss in the length estimate.

\begin{theorem}\label{rc:filtered}
In all three rows of Theorem~\ref{rc:main} the length bound
can be replaced by $m$. In particular all expressions have
depth at most $m$. This is a filtration bound. Rational
functions of the deformation parameter can mix lengths.
\end{theorem}
\begin{proof}
Put the elements $\alpha_i$ of $\mathcal J$ in strictly decreasing
order, $1\le i\le r$. The monic factorization is
\begin{align*}
 b(h)&=X^r B(h/X)\prod_i(h-\alpha_i-c_i X),\\
 a(h)&=X^r A(h/X)\prod_i(h+1-\alpha_i-d_i X).
\end{align*}
Here we use $A,B$ locally for monic polynomials of degree $r$ in
one variable.
Their values and the slopes are
\[
\begin{array}{c|cc|cc}
 &B(v)&A(v)&(c_i)&(d_i)\\ \hline
s_7&v^2&(v-1)^2&(2,1)&(1/2,1/2)\\
s_{18}&v^2(v-2/3)&(v-1)^2(v-1/3)&
 (2/3,1,2/3)&(1/3,0,1/3)\\
(\eta)&v^3(v-4/5)&(v-1)^3(v-1/5)&
 (4/5)_4&(1/5)_4
\end{array}
\]
The last two tuples repeat their displayed entries four times.
Write $C_i=\theta-\alpha_i-c_iX$ and
$D_i=\theta-\alpha_i-d_iX$.
For a solution $F$, set $W_0=t A(\theta/X)F$,
$W_r=B(\theta/X)F$. The equation becomes
$\prod_i C_i W_r=\prod_i D_i W_0$.

There are unique intermediate functions $W_i$ satisfying
\[
 \left(\prod_{j\le i} C_j\right)W_i=
 \left(\prod_{j\le i} D_j\right)W_0,\qquad
 \left(\prod_{j>i}D_j\right)W_i=
 \left(\prod_{j>i}C_j\right)W_r .
\]
The two left operators are coprime even at $X=0$, since the
sets of intercepts are disjoint. Apply their polynomial Bezout
identity to the right sides. The equality of the cross
products gives both equations and uniqueness. This construction
uses no poles in $X$ beyond those already present in $W_0,W_r$.
Similarly $C_iW_i-D_iW_{i-1}$ is killed by both
$\prod_{j<i} C_j$ and $\prod_{j>i} D_j$, so it vanishes.

Form the $2r$ entries
\[
 F_j=X^{-j}\theta^j F\quad(0\le j<r),\qquad
 Z_i=t^{-\alpha_i}(W_i-W_{i-1})\quad(1\le i\le r).
\]
Write $B(v)=v^r+\sum_{j<r}B_jv^j$, and similarly for $A$.
With $F_r=X^{-r}\theta^r F$ one obtains
\begin{align*}
 (1-t)F_r&=\sum_i t^{\alpha_i}Z_i
              -\sum_{j<r}(B_j-tA_j)F_j,\\
 \theta F_j&=XF_{j+1}\quad (j<r),\\
 \theta Z_i&=X\big(c_i Z_i+(c_i-d_i)t^{-\alpha_i} W_{i-1}\big).
\end{align*}
All entries thus satisfy an equation $dY=X\Omega Y$ with
$\Omega$ a matrix of logarithmic forms independent of $X$ on
the cover $t=u^N$. Indeed $F_r$ has bounded coefficients at
zero and infinity and simple poles at $t=1$. At zero use
$W_{i-1}=W_0+\sum_{j<i}t^{\alpha_j}Z_j$, and at infinity
use $W_{i-1}=W_r-\sum_{j\ge i}t^{\alpha_j}Z_j$.
After multiplication by $t^{-\alpha_i}$ both expressions
have bounded coefficients at the respective ends by the
ordering of the exponents. Multiplication by $dt/t$ proves
the assertion about logarithmic poles.

We next normalize the columns of \eqref{rc:series}. If
$\lambda(0)=0$, use $\epsilon=X\delta$ and take the coefficients
in $\delta$ in the same truncated algebra. This multiplies the
old column $j$ by $X^j$. For $\lambda(0)>0$ multiply the column
by $X^r$. Write $S(X)$ for this diagonal change of columns.
In the logarithmic gauge the resulting fundamental matrix
$\mathcal E_X$ has no negative powers of $X$. For the positive
intercepts this follows from the factor $X^r$, since no shifted
denominator vanishes at $X=0$. For the zero intercepts the
starting value $v/X$ is a root of $B$ in the truncated algebra.
Every $c_k(v)$ for $k\ge1$ is divisible by $X^r$ there.
Indeed $a(v)$ contributes $X^r$ and also one additional factor
of $X$ in $s_7$ when $\alpha_1=1$. This latter factor compensates
the unique vanishing factor in $b(v+1)$, whose quotient by $X$
is a unit in the truncated algebra. The subsequent denominators
are units. Thus all $F_j$ including $F_r$ have no negative
powers, as do all $W_i$ by the Bezout construction.
These assertions at zero extend by the logarithmic equation.

The constant matrix $\mathcal E_0$ is invertible.
In the first $r$ entries the zero-intercept columns at $X=0$
give the confluent Vandermonde of the roots of $B$ and the
positive-intercept columns vanish. In the latter columns, indexed
by $\alpha_i$, the entry $F_r$ at $X=0$ equals
$\alpha_i^r t^{\alpha_i}/(1-t)$. In fact at $X=0$ the ratio
$b(h+1)/a(h)$ equals $(h+1)^r/h^r$, after cancellation.
The first equation for $F_r$ then gives
$\sum_j t^{\alpha_j} Z_j=\alpha_i^r t^{\alpha_i}$.
Each $Z_j$ at order zero is constant by the differential
equation, proving invertibility of the remaining block.

At zero the entire tangential matrix of $\mathcal E_X$ has
rational coefficients by the series and Bezout formulas.
The recurrence $d\mathcal E_m=\Omega\mathcal E_{m-1}$
for its coefficients proves length at most $m$ by induction.
In particular all its coefficients in the local expansion
at one satisfy this bound. Its inverse has the same property
since $\mathcal E_0$ is an invertible constant matrix. The
constant-in-$t$ matrix in \eqref{rc:matrix} becomes
$S(pX)^{-1}M(X)S(X)$. For the zero-intercept blocks, the change
introduces precisely $X^{j-k}$ in the entry corresponding to
$[\epsilon^{j-k}]C_\lambda$. Thus the length at order $m$
is at most $m$. In the positive blocks the change contributes
only $p^{-r}$. There are no vanishing denominators at $X=0$
in the formula for $C_\lambda$ in these blocks, since
$p\lambda(0)+j\ge p\lambda(0)-l>0$ in the product, and the
roots of $a$ at $X=0$ are nonpositive. The Taylor estimate
in Section~\ref{rc:g} gives the same bound.

It remains to check the endpoint projections, which could
otherwise consume powers of $X$. Put $\sigma=1$ for $s_{18}$
and $\sigma=0$ for the other two rows. For the source columns
$S_X(t)$ in \eqref{rc:final} first multiply by $X^\sigma$.
Their prescribed moments then satisfy
\[
 X^\sigma[h^j]\in X^{\min(j,r)}\Q[[X]]
                     \qquad(0\le j\le 2r-2).
\]
For $s_7$ this follows by solving for $[h^2]$ with $[h]=0$.
For $s_{18}$ the prescribed first and third centered moments
have orders at least zero and two before scaling. For $(\eta)$
the first and fifth centered moments have orders at least
one and four. All unused centered moments are zero in these
last two cases. Expanding $h^j=2^{-j}(X-(X-2h))^j$ proves the
initial estimate. The estimate extends to every $j$ by
$[\Delta_X h^k]=0$. In fact the coefficient of $h^i$ in either
$a$ or $b$ has order at least $\max(0,r-i)$ by factorization,
and this property persists upon multiplication by a polynomial
integral in $X$. Every lower term therefore contributes at
order at least $r$, and the leading pivot is independent of $X$.
Consequently each scaled source state converted to the logarithmic
gauge has analytic coefficients at $X=0$ with rational Taylor
coefficients at one. This follows also for derivatives of the
state since any derivative at one is a rational combination of
higher moments. The inner constant in \eqref{rc:final} now comes
from multiplying this converted state by $\mathcal E_X^{-1}$,
using the same change of columns as above.

For the output, the moment row $\theta^jF$ in this gauge
contains the factor $X^{\min(j,r)}$. This is immediate up to
$r$ from the equation for $F_r$, and holds for higher $j$ by
differentiation. The remaining coefficients are rational in the
cover variable, regular in $X$, with poles in the cover variable
allowed before taking the local constant term. In $s_7$ these
factors cancel the $X^2$ in the second row of $\mathcal R_X$.
In $(\eta)$ they provide $X$ for $H_1$, $X^3$ for $H_3$ and
$X^4$ for $H_5$, exactly sufficient for the displayed map.
In $s_{18}$ the two rows have a common factor $X$ left after
division, since the first centered moment supplies $X$ and
the third supplies $X^3$. Thus the output factor $X^\sigma$
up to a power of $p$ pays for undoing the source scaling.

All products contributing to a coefficient of degree $m$ can
now be taken in nonnegative degrees, with length at most the
degree in every factor. Local extraction of a constant does not
increase the bound. This proves the theorem.
\end{proof}

\subsection{Cancellation of the lower lengths in the three rows}
\label{rc:cancel}

There are two sources of lower lengths in the preceding
construction. The basis at zero depends on $X$, and so does
the projection at one in the original moments. Here we compute
both changes of basis.

\begin{theorem}\label{rc:pure}
In the three rows of Theorem~\ref{rc:main}, every coefficient
$[X^m]T(X)$ has a homogeneous expression of weight $m$ at the
indicated level.
\end{theorem}
\begin{proof}
For a rational function $f$ regular and nonzero at $X=0$,
put $f^*=f/f(0)$. For a linear expression $y=y_0+y_1X$
with rational intercept define
\[
 U(y)=\prod_{0<k<y_0}(y-k)^*\quad(y_0>0),\qquad
 U(y)=1/U(-y)\quad(y_0<0),\qquad U(y)=1\quad(y_0=0),
\]
where the product is over integers. We will use the following
consequence of Section~\ref{rc:g}. For $y_0\in N^{-1}\Z$,
\begin{equation}\label{rc:correction}
 g(y)-g(y_0)-g'(0)(y-y_0)-\log\frac{U(py)}{U(y)}
\end{equation}
is homogeneous, meaning that every coefficient of positive
degree has weight equal to its degree. At zero this is the
calculation of $g^{(j)}(0)$. For $0<y_0<1$ the enlarged
sum in that section is homogeneous by \eqref{rc:depletion}.
The correction to derivative $j$ in the center variable is
\[
 -(j-1)!p^j\sum_{1\le k<py_0}(k-py_0)^{-j}.
\]
Indeed the added terms have arguments tending to $k-py_0$,
all units. This is exactly the derivative contributed by
$\log U(py)$. For $y_0\ge0$, shifting by one changes the
logarithm in \eqref{rc:correction} by
$\sum_{i=1}^{p-1}\log((py+i)^*)$. This follows by canceling
the factors with indices divisible by $p$, leaving just
the new indices $1,\ldots,p-1$ after the shift.
It equals the corresponding change of $g(y)-g(y_0)$.
Oddness gives all negative intercepts.

Write $\Lambda=\sum_b m_b g(l_b(X,h))$ for the listed
logarithm in the aligned term of the chosen row and put
\[
 R(X,h)=\prod_b U(l_b(X,h))^{m_b}.
\]
Here $h$ is affine in $X$. Oddness gives $\Lambda(0,h(0))=0$
and balance cancels the linear terms in $g'(0)$. Thus $\exp\Lambda$
is a homogeneous series times $R(pX,ph)/R(X,h)$.
All stars and products refer to the variable $X$, including
after any of these substitutions.

We compute the tangential value of $\mathcal E_X$ at zero.
For the positive intercept $\lambda_i=\alpha_i+c_i X$ put
\[
 J_i(X)=X^r B(\lambda_i/X)
          \prod_{k>i}\frac{\lambda_i-\alpha_k-c_k X}
                              {\lambda_i-\alpha_k-d_k X}.
\]
The tangential matrix equals $\mathcal E_0 D(X)$ where
$D(X)$ is diagonal with entries one at the zero intercepts
and $J_i^*$ at the positive ones. Indeed in the $i$th
positive column only $Z_i$ can have a constant at zero.
The initial term of $W_0$ starts one power later, and the
coefficient of $t^{\lambda_i}$ in $W_r$ is
$X^rB(\lambda_i/X)$. The second defining equation for $W_i$
gives $J_i$, and the first for $W_{i-1}$ gives zero at that
exponent. For zero intercepts write $v=Xw$, with the nilpotent
parameter included in $w$. The first $r$ tangential entries
are $w^j$. The $W_i$ start at exponent at least $v+1$ since
$B(w)=0$ and the Bezout construction preserves the starting
order. Only $\alpha_1=1$ in $s_7$ can contribute a further
constant. In that case $C_1 W_1=D_1 W_0$ gives
$(c_1-d_1)A(w)/(w-c_1)$ for $Z_1$, independent of $X$.
This proves the tangential formula.

We claim that
\[
 \mathcal M(X)=D(pX)S(pX)^{-1}M(X)S(X)D(X)^{-1}
\]
is homogeneous. At zero intercept this follows from
$\epsilon=X\delta$ and the expansion of $g$ at zero. For
the other blocks use the following table, with $K$ evaluated
only at $h(0)>0$. The last column gives
$R(X,\lambda_i)J_i^*$ in order of decreasing intercept.
\[
\begin{array}{c|c|c}
 &K(X,h)&R(X,\lambda_i)J_i^*\\ \hline
 s_7&h^2&((1+2X)^2,(1+2X)^2)\\
 s_{18}&h^2(2X-3h)&
 ((1+X)^2,(1+2X)^2(1+2X/3),(1+2X)^2)\\
 (\eta)& h^3(4X-5h)&
 ((1+4X/j)^3)_{j=4,3,2,1}
\end{array}
\]
In particular the last column equals $K(X,\lambda_i)^*$.
These small products follow by inserting the affine forms in
$U$ and canceling. For example in $(\eta)$ one has
$5\lambda_i=j+4X$ and
\[
 R(X,\lambda_i)=
 \frac{U(5\lambda_i-X)}{U(5\lambda_i-4X)}
 =\prod_{k=1}^{j-1}(1+3X/k),
 \qquad
 J_i^*=(1+4X/j)^3
       \prod_{k=1}^{j-1}(1+3X/k)^{-1}.
\]
Here the factor of $B$ with slope $4/5$ contributes a constant.

To give the cancellation for an arbitrary number of shifts,
for $h(0)>0$ we have
\begin{equation}\label{rc:krat}
 \frac{R(X,h+1)}{R(X,h)}
 =\left(\frac{a(h)}{b(h+1)}
             \frac{K(X,h+1)}{K(X,h)}\right)^* .
\end{equation}
In fact for positive intercepts $U(y+1)/U(y)=y^*$, and
for two negative intercepts this ratio is $(y+1)^*$.
Expand each change of an argument into unit steps. For
negative arguments the factors are exactly the ordinary
factorial ratios for $y!$ after normalization. A factorial
$(y-1)!$ instead requires the correction $(y_{\rm new}/y)^*$.
For positive arguments the factors correspond to $(y-1)!$,
giving correction $(y/y_{\rm new})^*$ for an ordinary $y!$.
These are formal ratios of consecutive factors only.
The positive arguments are $h$ and, in $s_{18}$, $2h$.
Their signed multiplicities give $h^2,h^2,h^3$ in $K$.
The negative arguments shifted by $-1$ supply the remaining
factors of $K$ as displayed. In $(\eta)$ the last binomial
contributes $(4X-5h-1)!/((X-5h)!(3X-1)!)$ in these ratios.
This proves \eqref{rc:krat}.

Let $p\lambda_i-l=\lambda_{i'}(pX)$ be the target exponent.
Use \eqref{rc:krat} successively from this exponent to
$p\lambda_i$. The normalized rational factor of $C_{\lambda_i}$
in \eqref{rc:origin} is then
\[
 \frac{R(pX,\lambda_{i'}(pX))}{R(X,\lambda_i)}
 \left(\frac{K(pX,p\lambda_i)}
              {K(pX,\lambda_{i'}(pX))}\right)^*
 =\frac{J_i^*(X)}{J_{i'}^*(pX)} ,
\]
since $K$ is homogeneous in $X,h$ as a rational function.
This is canceled by $D(pX),D(X)^{-1}$, proving the claim.

We turn to one. Use $u_j=F_j(1)$ for $0\le j<r$ and
$z_i=Z_i(1)$, and write $V$ for the hyperplane
\[
 \sum_{i=1}^r z_i=\sum_{j<r}(B_j-A_j)u_j.
\]
Analytic states at one take values in $V$ by the equation
for $F_r$. They fill this space over the formal Laurent field.
Indeed evaluation is injective since the logarithmic system
has unique analytic solutions for any admissible initial value,
by the successive pivots $kI-X\operatorname{Res}_1\Omega$
for $k>0$. The gauge retains $F$ and the original analytic
space has dimension $2r-1$.

On $V$ the moment projection is exactly $X^\sigma\Pi$,
where $\sigma$ is as in Theorem~\ref{rc:filtered}, and $\Pi$
is constant. With $z_r$ eliminated the two entries of $\Pi$ are
\begin{align*}
s_7:&\quad u_0,\qquad
 -(12u_0-21u_1+14z_1)/3,\\
s_{18}:&\quad 3(u_0-2u_1),\qquad
 -3(-u_0+5u_1-5u_2+6z_1+3z_2)/2,\\
(\eta):&\quad 5(u_0-2u_1)/6,\qquad
 (u_0-8u_1+18u_2-12u_3+10z_2+10z_3)/6 .
\end{align*}
For explicit verification put $P=F_r$ and $v_i=t^{\alpha_i}Z_i$.
Differentiate
\[
 (1-t)P+\sum_{j<r}(B_j-tA_j)F_j-\sum_i v_i=0
\]
once, and twice for $(\eta)$, substituting
\[
 \theta F_j=XF_{j+1},\quad
 \theta v_i=(\alpha_i+c_iX)v_i+
 X(c_i-d_i)\left(t\left(P+\sum_{j<r}A_j F_j\right)
                         +\sum_{k<i}v_k\right).
\]
Set $t=1$ after differentiation. The coefficients of $P(1)$
in the first equation and of $(\theta P)(1)$ in the second
are $-1,-2$, since $B_{r-1}-A_{r-1}=\sum_i(c_i-d_i)$.
Substitute the resulting values into the moment formulas using
$[h^r]=X^r P(1)$ and $[h^{r+1}]=X^r(\theta P)(1)$.
Cancellation of the denominators gives the displayed rows.

Finally let $\Phi_X$ denote the transport of $dY=X\Omega Y$
between the two tangents, and let $L$ be any rational constant
right inverse of $\Pi$ taking values in $V$. The displayed
entries show that the rank is two. By \eqref{rc:matrix}
on analytic solutions at one we obtain
\[
 T(X)=p^\sigma\Pi\Phi_{pX}\mathcal E_0
              \mathcal M(X)\mathcal E_0^{-1}\Phi_X^{-1}L.
\]
Indeed the initial tangential matrix was computed above, and
the analytic endpoint has ordinary value equal to its
tangential constant. The source and target scalings leave
$p^\sigma$. Each transport and its inverse are homogeneous,
and we proved the same for $\mathcal M$. This proves the theorem.
\end{proof}

\section{Computing transport with a fixed coefficient system}
\label{rel:sec}

For four of the rows a connection occurs whose constant part in the
deformation parameter is nontrivial. Here we specify the enlarged
class of periods used for those rows. In particular we distinguish
a finite number of integrals from a finite number of field operations
on rational numbers. A single period can itself require a limit for
its numerical evaluation.

\subsection{Relative integration}

Write $\theta=t\,d/dt$. Work on the projective line with finitely
many residue discs removed, with a marked puncture $t=1$ and a
regular singular origin. All functions used as input to the following
operation are analytic at zero. A dagger function will mean one
extending to some strict neighborhood of this domain and, at zero,
to the open disc there. In our applications its algebra is generated
with exponential decay in degree by $t$ and $(t-a)^{-1}$ for the
nonzero finite punctures $a$. They have pairwise distinct, nonzero
reductions. Pullbacks under $t\mapsto t^p$ are allowed when they
preserve the set of good residue classes. For example if $a$ is fixed
modulo $p$, invert $t^p-a$ by factoring out $(t-a)^p$ and using the
geometric series for the remaining inverse.

Let $A_0(t)$ be a rational matrix regular at zero with nilpotent
value $N$. On matrices of the same size set
\[
 \nabla_0 Z=\theta Z-A_0(t)Z+pZ A_0(t^p).
\]
For $B$ in the image on dagger matrices vanishing at zero, define
$\mathcal J(B)$ to be the solution $\nabla_0 Z=B$, $Z(0)=0$,
in this space. Equivalently this is a normalized primitive with
coefficients in the homomorphism connection from the pulled-back
system to the original one. If $Y$ is a local fundamental matrix
of $\theta Y=A_0Y$, then
\[
 d\big(Y(t)^{-1}Z(t)Y(t^p)\big)
      =Y(t)^{-1}B(t)Y(t^p)\,dt/t .
\]
This displays the integral and its fixed coefficient functions.
One may first integrate near zero, with the constant specified by
the analytic solution, then continue the result in the dagger
algebra whenever it exists. We will prove existence for each
\emph{combined} integrand used. We do not assume all matrix-valued
forms have such primitives.

\begin{lemma}[Normalized primitives]\label{rel:prim}
Let $A(X,t)=\sum_{j\ge0}A_j(t)X^j$ have rational coefficients in
$t$, with $A(X,0)=N$ independent of $X$. Suppose a coefficientwise
dagger matrix $\mathscr D(X,t)$ satisfies
\begin{equation}\label{rel:matrix}
 \theta\mathscr D=A(pX,t)\mathscr D-p\mathscr D A(X,t^p),
 \qquad \mathscr D(X,0)=C(X).
\end{equation}
Knowing $A,C$ determines the matrix uniquely. Write $C_n=[X^n]C$
and $\mathscr D_n=[X^n]\mathscr D$. If the starting order is zero,
the recursion below uses at most $n+1$ successive integrations
in the fixed connection to reach order $n$.
\begin{align}
 B_n={}&\sum_{j=1}^n
   \left(p^j A_j\mathscr D_{n-j}
       -p\mathscr D_{n-j}A_j(t^p)\right)-\nabla_0 C_n,\notag\\
 \mathscr D_n={}& C_n+\mathcal J(B_n).\label{rel:rec}
\end{align}
A finite Laurent pole of order $l$ in $X$ changes the bound to
$n+l+1$. For an analytic input germ at $t=1$ the value and any
prescribed finite jet of the transformed germ, whenever analytic
there, are determined by these same integrations followed by
Laurent coefficient extraction. No connection matrix at the
upper endpoint is needed as an extra input.
\end{lemma}
\begin{proof}
On the positive-degree Taylor coefficient of index $d$ at zero,
the unknown occurs with operator
\[
 Z\longmapsto dZ-NZ+pZN .
\]
Left and right multiplication commute and the two nilpotent parts
are nilpotent of bounded order. The inverse is a finite geometric
sum in these parts divided by $d$. This proves uniqueness of a
Taylor solution with given initial value. The initial equation is
$NC_n=pC_nN$. The assumed dagger solution of \eqref{rel:matrix}
provides the primitive of each combined integrand by induction on
$n$, since its difference from $C_n$ has zero initial value.
In comparing coefficients we used $p^j$ only on the target
deformation. Shifting the initial Laurent degree gives the second
bound.

For completeness we describe an explicit continuation procedure.
It also proves that the Taylor series at the origin determines
the required Laurent data. There is no unknown scalar in this
procedure. For a scalar entry $Z$ of a dagger matrix one can write
\[
 Z=\sum_{d\ge0}z_d t^d+
          \sum_{a}\sum_{d\ge1}z_{a,d}(t-a)^{-d},
 \qquad
 v_p(z_d),v_p(z_{a,d})\ge \epsilon d-C
\]
for some $\epsilon>0,C$. Indeed, split the defining rational
monomials by partial fractions. The distinct residue classes make
every denominator from the splitting a unit, and the pole orders
and polynomial degree grow at most linearly. Conversely these
bounds give the stated extension. Let $s$ be the number of
nonzero finite punctures, and put
$P_D=\prod_a(t-a)^D$. Recover a rational approximation by taking
\begin{equation}\label{rel:approx}
 Z^{[D]}=\frac{[P_D Z]_{\le(s+1)D}}{P_D},
\end{equation}
where the brackets mean Taylor truncation at zero. This is exact
on the displayed partial fractions truncated at degree $D$.
The remaining tail has valuation at least $\epsilon D-C$ in the
good-domain norm and in Taylor coefficients at zero. Multiplying
by $P_D$, truncating and dividing back have norm at most one in
the indicated operations. Consequently $Z^{[D]}$ converges to
$Z$ in that norm. It also converges on slightly thinner endpoint
annuli by the same estimates with a smaller slope. In particular
the identity of two such functions follows from agreement at zero.
This constructs the continuation in terms of the initial Taylor
recursion alone.

For an input germ analytic on $|1-t|_p<1$, substitute $t^p$ and
multiply on the annulus by the dagger matrix. The coefficients of
nonnegative powers in the germ have subexponential growth in norm.
The negative Laurent coefficients of the matrix decay exponentially,
so each fixed coefficient of the product converges. This is the
required jet if the output is analytic. It is computed by
\eqref{rel:approx} as well. For instance, all coefficients of the
error have valuation at least $\epsilon D-C$ and for orders
$-d<-D$ the original exponential bound holds. These two estimates
absorb the subexponential growth. The same argument works for
any fixed number of Laurent coefficients and any bounded pole
order in $X$. This proves the endpoint assertion.
\end{proof}

A \emph{relative period} here is such an endpoint coefficient of
successive normalized integrals in a specified rational coefficient
system, starting from the explicit origin data. We count one
relative integration each time $\mathcal J$ is applied. Local
Taylor solutions, rational matrix operations and selection of
specified Laurent coefficients do not add integrations. This
convention measures length relative to $A_0$. It gives no bound
on the ordinary cyclotomic weight of the fixed-system functions.
It is useful that \eqref{rel:rec} uses only the fixed rational
connection, lower orders and the given origin constants. A digit
construction witnessing existence can then be discarded from the
evaluation formula. In particular, no value of the transfer being
computed occurs on its right-hand side.

\subsection{Uniform control of the analytic endpoint}

We record a useful sufficient condition for the analytic step.
Suppose the fixed equation at $t=1$ has a full logarithmic basis
on the open unit disc, with its inverse of the same type, allowing
meromorphic factors of bounded pole order at the center. This means
the coefficients are Laurent series with a finite principal part,
convergent on $0<|1-t|_p<1$, multiplied by polynomials in
$\log(1-t)$. Variation of constants in that basis at each order
of $X$ gives a solution of the same type. To check convergence,
integrate each monomial $q^i(\log q)^j\,dq/q$, $q=1-t$.
For $i\ne0$ one divides at most $j+1$ times by $i$. For $i=0$
one takes $(\log q)^{j+1}/(j+1)$. These operations preserve the
open radius. Thus any formal analytic germ obtained by solving
the endpoint relations extends to the whole open disc at each
degree of $X$. The constants of the local inhomogeneous solutions
are fixed by the prescribed germs. In particular the ordinary
Taylor condition excludes logarithms.

If a digit operator acting on such germs has terms of differential
order $d$ with coefficient valuation at least $\epsilon d-C$,
its output is analytic at that endpoint. Indeed on a disc
$|1-t|_p\le r<1$ the operator $\theta$ has norm at most $r^{-1}$
by the integral monomial differentiation rule. Take $r$ sufficiently
close to one that $p^{-\epsilon}<r$. This proves convergence on
a cofinal family of closed subdiscs. The same reasoning holds for
integral rational changes of state regular there. For a finite
meromorphic change of state one may first work on the outer
annulus and then verify removal of its possible poles. These
arguments distinguish evaluation of an analytic germ from the
generally invalid operation of substituting $t=1$ directly
into a matrix with a pole at that point.

\section{The three relative equations with Gauss parameters}
\label{rg:sec}

The point of the next change is to keep all the nonconstant
coefficient systems at weight zero within two fixed Gauss equations.
We give a finite construction in the relative period convention of
Lemma~\ref{rel:prim}. It does not require a choice of horizontal
solution for the deformed recurrence.

\subsection{A common shift of parameters}
For $t$ the generating variable let $\theta=t\,d/dt$. Use the
following summands on their factorial support.
\[
\begin{array}{c|cc|l}
 &r&d&w(X,k)\\\hline
 \mathrm B&3&3&(-1)^k3^{X-3k}X!/(k!^3(X-3k)!)\\
 (\delta)&4&3&(-1)^k3^{X-3k}\binom X{3k}\binom{3k}k
                   \binom{2k}k\binom{X+k}k\\
 (\varepsilon)&4&2&4^{X-2k}\binom X{2k}\binom{2k}k^2
                   \binom{X+2k}{2k}
\end{array}
\]
Only nonnegative integral $X$ is used in this table. Write
$A(n)=\sum_k w(n,k)$ for the original row, by the summation
formulas of \cite[Section~4]{I}.
For arbitrary formal $X$ put
\[
 a=\begin{cases}-(1+X)/3&d=3,\\(X-1)/2& d=2,\end{cases}
 \quad b=\begin{cases}X&d=3,\\X/2&d=2,\end{cases}
\]
\[
 P_X(k)=(k+a)(k+b)^{r-3},\qquad
 R_X(k)=(k-X/d)(k+(1-X)/d).
\]
In this section $d$ denotes the integer in the table,
and $Q_X^{\pm}$ are the following summation polynomials.
\[
 Q_X^-(k)=P_X(k) R_X(k),\quad
 Q_X^+(k)=P_X(k+1)R_X(k),\quad
 q_X(k)=Q_X^-(k)-k^r=\sum_{j<r}q_j(X)k^j .
\]
The consecutive quotient in the table is $Q_X^+(k)/(k+1)^r$.
Consider the two equations
\begin{equation}\label{rg:shift}
 \theta^r F=t Q_X^-(\theta)F,\qquad
 f=P_X(\theta)F,\qquad
 \theta^r f=t Q_X^+(\theta)f .
\end{equation}
The middle operation takes the first equation to the last since
$P_X(\theta)t=tP_X(\theta+1)$. Work over $\Q_p((X))$.
Choose $B,C$ with $BP_X+C k^r=1$ by the polynomial Euclidean
algorithm. Then
$F=B(\theta)f+C(\theta)t R_X(\theta)f$ on this image.
The transformation is an isomorphism because both solution
spaces have rank $r$ at a regular point. Its inverse has only
polynomial dependence on $t,\theta$, so the correspondence
preserves analytic germs at $t=1$ in both directions.

Let $J$ have ones immediately above the main diagonal and put
$e=(0,\ldots,0,1)^{\mathsf t}$, $q_X=(q_0,\ldots,q_{r-1})$.
Use the column $Y=(F,\theta F,\ldots,\theta^{r-1}F)^{\mathsf t}$.
Its equation is
\[
 \theta Y=A(X,t)Y,\qquad A(X,t)=J+\frac{t}{1-t}e q_X.
\]
At zero the residue is $J$. At one it is $-e q_X$, which is
nilpotent modulo $X$ since $q_{r-1}$ is $-X$ in B and zero
in the two cubic rows. At $X=0$,
$q_X(k)=-k^{r-2}/d^2$. The last two entries give
\[
  \theta^2 h=t(\theta^2-d^{-2})h,\qquad h=\theta^{r-2}F.
\]
The preceding entries are successive primitives with respect to
$d\log t$. Thus the fixed equations use $d=2,3$ only.

\subsection{The matrix at zero}

Expand the factorials in the table. For each factorial of a linear
form $v$ with multiplicity $n_v$ use $n_vg(v)$, with the complete
block logarithm $g$. Write
\[
 H(X,k)=\sum_v n_vg(v)+(X-dk)\log(\beta^{p-1}),
 \qquad
 \beta=\begin{cases}3&d=3,\\4&d=2.\end{cases}
\]
The sign $(-1)^k$ cancels at aligned indices. Use the rational
function
\[
 h(X,k)=\frac{P_X(k)}{P_{pX}(pk)}
       =p^{3-r}\frac{k+a(X)}{pk+a(pX)},
\]
where $a(X)$ denotes the parameter $a$ defined above.
For $0\le i<p$ put
\begin{align*}
 W_i^+(X,k)&=e^{H(X,k)}
       \prod_{j=0}^{i-1}\frac{Q_{pX}^+(pk+j)}{(pk+j+1)^r},\\
 W_i^-(X,k)&=e^{H(X,k)}h(X,k)
       \prod_{j=0}^{i-1}\frac{Q_{pX}^-(pk+j)}{(pk+j+1)^r}.
\end{align*}
The formal factor $p^{3-r}$ is a constant. The other denominators
are units at the origin, with each positive power in the
denominator expansion carrying a corresponding power of $p$.
In particular the degree-$j$ coefficients of either multiplier
have valuations at least $3j/4-O(1)$ by the factorial estimate.
Direct telescoping gives
\begin{equation}\label{rg:tel}
 P_{pX}(pk+i)W_i^-(X,k)=W_i^+(X,k)P_X(k).
\end{equation}

Apply the digit operator
\[
 \widehat F(t)=\sum_{i=0}^{p-1} t^i
                   (W_i^-(X,\theta)F)(t^p).
\]
Denote its state matrix by $\mathscr D(X,t)$, so
$\widehat Y(t)=\mathscr D(X,t)Y(t^p)$, using derivatives on the
old variable before substitution. Then
\begin{align}
 \theta\mathscr D&=A(pX,t)\mathscr D
                   -p\mathscr D A(X,t^p),\label{rg:frob}\\
 \mathscr D(X,0)&=\operatorname{diag}(1,p,\ldots,p^{r-1})
                         e^{H(X,J)} h(X,J).\label{rg:initial}
\end{align}
For a proof, write $U_X^\pm(k)=Q_X^\pm(k)/(k+1)^r$.
The complete-block identity
\[
 e^{H(X,k+1)-H(X,k)} U_X^+(k)
   = \prod_{j=0}^{p-1} U_{pX}^+(pk+j)
\]
follows from the factorial quotient on pairs of integers in
the support. After taking factorial increments it is rational,
so those pairs prove it identically, as in the proof of
Lemma~\ref{rp:origin}. Using $U_X^+/U_X^-=P_X(k+1)/P_X(k)$
changes the left exponential factor to
$e^{H(X,k+1)-H(X,k)}h(X,k+1)/h(X,k)$ for the minus version.
Together with the successive ratios inside a block this proves
the digit identity on the whole logarithmic family
$t^z\sum_{j\ge0}t^j\prod_{i<j}U_X^-(z+i)$ with $z^r=0$,
where $i$ starts at zero. Indeed the output is the same family
at $pX,pz$, times $e^{H(X,z)}h(X,z)$, with the missing initial
term killed by $z^r$. The initial column
$(1,z,\ldots,z^{r-1})^{\mathsf t}$ is a $J$-eigenvector with
eigenvalue $z$ over the truncated ring, and its coefficients
are a basis. This gives \eqref{rg:frob} and \eqref{rg:initial}.

The matrix is overconvergent coefficientwise in $X$ away from
$0,1,\infty$ and regular in $t$ at zero. Indeed acting by
$\theta$ on a row differentiated against $Y$ can increase degree
in $t,(1-t)^{-1}$ by at most a constant. The matrix $A$ is
integral in these generators for $p\ge5$ and $1-t^p$ reduces to
$(1-t)^p$ modulo $p$. Hence the linear valuation increase of
the multipliers gives convergence on a strict neighborhood.
In particular the formal comparison at zero proves the
overconvergent identity on the connected good domain.
There are no negative powers of $X$ in $\mathscr D$.
Lemma~\ref{rel:prim} applied to \eqref{rg:frob} now determines its
coefficients by relative primitives for the fixed $A(0,t)$,
with boundary \eqref{rg:initial}. This step avoids treating
a full deformed Frobenius matrix as an input period.

\subsection{Explicit maps at the singular endpoint}

Let $V_X=\ker q_X$ over $\Q_p((X))$. An analytic solution of
the shifted system is uniquely determined by $v=Y(1)\in V_X$,
by the residue recursion with nilpotent reduction.
Write $Y_v$ for this solution. Define the map
\[
 \mathscr B(X)v=
  \left.\mathscr D(X,t)Y_v(t^p)\right|_{t=1}\in V_{pX}.
\]
This is the constant of the product continued to the endpoint.
Indeed the digit expressions for $\widehat F$ and its derivatives
are analytic on the endpoint disc at every fixed degree in $X$.
As in the preceding section, the operator norm of $\theta$ is
at most $R^{-1}$ on the closed disc of radius $R<1$ sufficiently
close to one. The linear valuation bound dominates this cost.
Comparison on the outer annulus therefore identifies the
constant, even where the unrestricted matrix has a singularity.
On the original scalar solutions the same operator uses
$W_i^+$ by \eqref{rg:tel}.

Let $M_X$ carry $v\in V_X$ to the first $r-1$ moments of $f$,
indexed $0,\ldots,r-2$, namely
$(\theta^j P_X(\theta)F)(1)$. It is convenient to use as free
coordinates of $v$ the entries indexed
$0,\ldots,r-3,r-1$. The missing entry is obtained from $q_Xv=0$
since $q_{r-2}(0)=-1/d^2$. For $r=4$ one more derivative is
needed. Differentiating $(1-t)\theta^r F=t q_X(\theta)F$
gives
\[
 (1+q_{r-1}) (\theta^r F)(1)
              =-\sum_{i=0}^{r-2}q_i v_{i+1}.
\]
These rules define a rational matrix without a pole at zero.
For reference, substitution gives the determinants
\[
 \begin{array}{c|ccc}
  &\mathrm B&(\delta)&(\varepsilon)\\\hline
 \det M_X&
 \dfrac{(X+1)^3}{3(3X^2-1)}&
 \dfrac{X^4(X+1)^4}{9(6X^2+1)}&
 \dfrac{X^4(X-1)^4}{64(2X^2-2X+1)} .
 \end{array}
\]

For B set
\[
 L_X^*=\begin{pmatrix}1&0\\X/3&-X\end{pmatrix},
 \qquad C_X^*=(L_X^*)^{-1}.
\]
For the cubic rows put
\[
\begin{array}{c|ccc}
 &R&\rho&h_*\\\hline
 (\delta)&(23X^3+12X^2-8X)/81&(6X^2+6X-2)/9&4/3\\
 (\varepsilon)&3X^3/4-X/2&(2X^2+2X-1)/4&4
\end{array}
\]
and use
\[
 L_X^*=\begin{pmatrix}1&0\\0&0\\-R/h_*&X^3/h_*\end{pmatrix},
 \qquad
 C_X^*=\begin{pmatrix}1&0&0\\R/X^3&-h_*\rho/X^3&h_*/X^3\end{pmatrix}.
\]
Both pairs satisfy $C_X^*L_X^*=1_2$. In the cubic case the middle
moment is free. The choice zero is justified by the elimination
below.

\begin{theorem}\label{rg:result}
For the rows $\mathrm B,(\delta),(\varepsilon)$ one has
\[
 {\displaystyle
 T(X)=C_{pX}^* M_{pX}\,\mathscr B(X)\, M_X^{-1} L_X^*.}
\]
Free coordinates are used on $V_X$ and $V_{pX}$ in this display.
In the convention of Lemma~\ref{rel:prim}, the coefficient of order
$n$ requires at most $n+2$ successive relative integrations in
$\mathrm B$, and $n+5$ in the two cubic rows, starting from the
specified factorial and logarithmic data. For any tower height,
one may keep these same bounds, replacing the pullback by
$t\mapsto t^{p^h}$ throughout the relative equation and using the
corresponding ordered origin matrices.
\end{theorem}

\begin{proof}
We first justify the local radius required by the relative lemma.
At $X=0$, with $u=1-t$ and $\mu=1/d$, the Gauss part reads
\[
 u(1-u)h''-u h'+\mu^2 h=0.
\]
Over $\Q_p[z]/(z^2)$ use the two coefficients of
\[
 u^z\left(z+\sum_{j\ge1}
       \frac{z(z+\mu)_j(z-\mu)_j}{(z+1)_j(z)_j}u^j\right),
\]
where $(v)_j$ denotes the rising product and one cancels $z$
before reducing. The indicial term is $z^2(z-1)=0$ and the
remaining terms cancel by the consecutive ratio. The constant
coefficient in $z$ begins with $-\mu^2u$ and the other begins
with $1$, giving a fundamental pair. The leading coefficients
of the ratios at $z=0$ are integral by binomial integrality at
$\pm\mu\in\Z_p$, up to the factor $j$ from the shortened
denominator. The first derivatives introduce sums of reciprocals
of $i\pm\mu$ and of positive integers of size at most $j$.
Their norms grow at most polynomially since $d=2,3$ is a unit.
Thus the logarithmic series converge for $0<|u|_p<1$.
The determinant using $h,\theta h$ is constant by trace zero.
The preceding entries are obtained by successive $d\log t$
primitives, adjoining the elementary solutions with $h=0$.
They have the same radius and the full fundamental determinant
is again constant. The last subsection of Section~\ref{rel:sec}
now gives the required endpoint radius at every fixed degree.
This justifies the analytic interpretation of $\mathscr B$ above.

To identify the matrix, pass by \eqref{rg:tel} to the original
equation for $f$. Write $U_j=(\theta^j f)(1)$ with arbitrary
analytic initial moments. For $a\ge0$ the moment rule is
\[
 [Q_X^+(k)(k+1)^a-k^{r+a}]=0,\qquad [k^j]=U_j.
\]
Indeed apply $\theta^a$ to the equation at $t=1$. The coefficient
of degree $a+r-1$ is $a+1-X$ for $\mathrm B$ and $a+2$ for
the cubic rows. These pivots are invertible in $\Q_p[[X]]$.
The rules for reducing the first $r-1$ moments are therefore
identical to those of \cite{I}. For the cubics, the two rows of
$C_X^*$ are precisely its contiguous-coordinate projection.
The first and second rows obtained from $W_i^+$ use the
multipliers $W_i^+$ times powers of $pk+i$ up to degree two.
Their reductions in the three input moments converge
coefficientwise, with valuation loss bounded by the factorial
of the largest moment index. \cite[Section~4]{I}, proves that the
auxiliary column is zero in coordinates consisting of the
original pair and $U_1$. Equivalently the two reduced rows
are $T(X)C_X^*$, since $U_2=\rho U_1+
 (X^3 A(X-1)-R A(X))/h_*$ in these coordinates.
They may be applied to the section $L_X^*$, giving the claim.

For B, the lower coordinate follows from
$U_1=XA(X)/3-XA(X-1)$ for the original sum. For a general
analytic germ the same row equation simply defines the projection
$C_X^*$. Each moment row after substituting $L_X^*$ has denominator
dividing $\prod_{j=1}^{i-1}(j-X)$ for moment index $i\ge1$,
with integral numerator. For degree $D$ of a multiplier,
the output requires $i\le D+1$. Hence the loss in a fixed
coefficient of order $s$ is at most
$v_p(D!)+s\log_p(D+1)$ before dividing by $pX$.
The positive linear saving permits summation coefficientwise.
For integer samples $n=ap^j$ with $a=1,3$, retain
$D\le\lfloor p^{j/2}\rfloor$ and clear $X$ in the output.
Each retained moment then has its exact integer value, since
the pivot indices are less than $n$. The Taylor remainder after
order $s$ has valuation at least
\[
 (s+1)j+3D/4-v_p(D!)-(s+1)\log_p(D+1)-O(1).
\]
This is the geometric expansion used in Theorem~\ref{rp:two},
now with $i-X$ replacing $i-2X$. The discarded terms have a
linear valuation gain before integer moment reduction, since
the original summand is integral. For the two columns the
initial determinant is $6$ in B by $A(1)=3$, $A(2)=9$,
$A(3)=21$. It is a unit at every allowed
prime, and stays a unit by the scalar digit congruence.
The first differing coefficient argument of that theorem
therefore identifies the cleared row with $X T(X)$.
This proves the formula also in the presence of the moving
poles.

For the order count, $M_X^{-1}L_X^*$ is regular in B and has
at most a simple pole in the two cubic rows. We detail the
cancellation in the latter assertion. The three rows of that
product, in the stated free coordinates, for $(\delta)$ are
\[
 \begin{pmatrix}
 \dfrac{-9(2X+1)(2X^2+2X+1)}{4X(X+1)^4}&
 \dfrac{9(2X-1)(10X^2+2X+1)}{4X(X+1)^4}\\[4pt]
 \dfrac{-3(3X^2+3X+1)}{4(X+1)^3}&
 \dfrac{9(7X^2-X+1)}{4(X+1)^3}\\[4pt]
 \dfrac{-X(5X+4)}{12(X+1)}&\dfrac{9X^2}{4(X+1)}
 \end{pmatrix}.
\]
For $(\varepsilon)$ they are
\[
 \begin{pmatrix}
 \dfrac{-2(2X^2-2X+1)}{X(X-1)^4}&
 \dfrac{8(2X-1)(2X^2-2X+1)}{X(X-1)^4}\\[4pt]
 \dfrac{X^2-X+1}{(X-1)^3}&
 \dfrac{-4(3X^2-3X+1)}{(X-1)^3}\\[4pt]
 \dfrac{-X(X-2)}{4(X-1)}&\dfrac{-X^2}{X-1}
 \end{pmatrix}.
\]
Both displays follow by multiplying on the left by $M_X$.
The output $C_{pX}^* M_{pX}$ costs at most one further degree
in B and three in the cubic rows. Therefore the largest
required degree of $\mathscr D$ is $n+1$ or $n+4$, respectively.
This gives the stated counts.

Finally take the product of the digit matrices
$\mathscr D(p^{h-1}X,t)\mathscr D(p^{h-2}X,t^p)\cdots
 \mathscr D(X,t^{p^{h-1}})$.
It satisfies \eqref{rg:frob} with $p$ replaced by $p^h$ and
origin given by the corresponding product of
\eqref{rg:initial}. The endpoint action descends to the original
pair after each step since the whole reduced output is $T(X)C_X^*$.
The relative lemma holds with that pullback by the same proof.
Only the two outermost coordinate changes remain, so the bounds
are independent of the height.
\end{proof}

\section{The binomial transform of the Franel sequence}\label{rf:sec}
The nested sum in F is different from a single factorial quotient.
The construction below removes its inner transfer from the final
answer. Only its existence and its first two vanishing orders are
needed to justify the comparison.

\subsection{A fixed differential equation}
Use $a_n$ for the Franel sequence (row A), and $u_n$ for F.
\cite[Section~6]{I}, gives
\[
 u_n=\sum_{k=0}^n (-1)^k8^{n-k}\binom nk a_k .
\]
The argument below uses $X$ as a formal variable.
Put $Q_A(x)=7x(x+1)+2$, let $\theta=t\,d/dt$, and set
\begin{equation}\label{rf:ode}
 \mathcal L_X=\theta^3-\frac{t}{8}(\theta-X)Q_A(\theta)
                -\frac{t^2}{8}(\theta+1)(\theta-X)(\theta+1-X).
\end{equation}
To see this operator directly, take $z^3=0$, and write
$a_k(z)$ for the shifted first column in row A, so that
$a_{-1}(z)=0$, $a_0(z)=1$ and
\[
 (z+k+1)^2 a_{k+1}(z)
 =Q_A(z+k)a_k(z)+8(z+k)^2 a_{k-1}(z).
\]
Set
\[
 c_0(X,z)=1,\quad
 \frac{c_{k+1}(X,z)}{c_k(X,z)}=\frac{z+k-X}{8(z+k+1)},
 \qquad
 F_{X,z}(t)=\sum_{k\ge0} c_k(X,z)a_k(z)t^{k+z},
\]
where the quotient specifies multiplication, without division by
$c_k$. Substitution gives $\mathcal L_X F_{X,z}=0$. At the two
initial indices the backward column is zero and $z^3=0$.
The three coefficients of $1,z,z^2$ give a fundamental system
by the independent leading powers of $\log t$. At $z=0$,
$X=n$, multiplication by $8^n$ recovers the generating polynomial
of the summands.

For the state $Y=(F,\theta F,\theta^2 F)^{\mathsf t}$, let
$A(X,t)$ be the companion matrix $\theta Y=A(X,t)Y$, obtained
by solving \eqref{rf:ode} for $\theta^3 F$. Explicitly, put
$P(t)=1-7t/8-t^2/8=(1-t)(1+t/8)$. The top two rows shift to the
next component and the last row is the coefficient list in
ascending powers of $k$ of
\[
 \frac{t(k-X)Q_A(k)+t^2(k+1)(k-X)(k+1-X)
              -(7t+t^2)k^3}{8P(t)} .
\]
At zero the matrix is the nilpotent shift $J$ of size three.
The fixed equation at $X=0$ is
\[
 \mathcal L_0=\mathcal H\theta,\qquad
 \mathcal H=\theta P(t)\theta-t/4-t^2/8,
\]
where $\theta P(t)\theta$ denotes operator composition. Thus
only the Franel differential equation and one primitive occur
in the fixed coefficient system. The punctures $0,1,-8,\infty$
have distinct reductions at every $p\ge5$.

\begin{lemma}\label{rf:disc}
The fixed equation has a full logarithmic basis of open radius
one at one. The same holds coefficientwise for any formal analytic
solution at $X=0$ deformed by \eqref{rf:ode} at that endpoint.
\end{lemma}
\begin{proof}
At zero, the two coefficients modulo $z^2$ of
$\sum_{k\ge0}a_k(z)(t/8)^{k+z}$ solve $\mathcal H$. The
initial error is a multiple of $z^2$ and the two leading
logarithmic powers are independent. Their series have radius at
least one by the shifted coefficient estimate of \cite[Section~2]{I},
$v_p([z^i]a_k(z))\ge-i\lfloor\log_p k\rfloor$ for $k\ge1$.
At one use the map
\[
 x=\frac{8(1-t)}{8+t},\qquad h=\frac8{8+t}.
\]
The chain rule gives
$\mathcal H_t(h f(x))=t(1-t)^{-1}(\mathcal H_x f)(x)$.
Indeed, writing $l=\theta x/x$, the coefficients of
$\theta_x^2 f,\theta_x f,f$ on the left are
$P h l^2$, $\theta(P h l)+P l\,\theta h$, and $\mathcal H_t h$.
Substitution gives the common multiple displayed above.
This map carries the unit disc about one to that about zero, as
$8$ and $9$ are units. The logarithm changes by a logarithmic
constant and a convergent power series. The Wronskian of the two
solutions in the $\theta$ coordinate is a nonzero constant divided
by $P(t)$, by the equation in divergence form. Adjoin the constant
function and integrate the two solutions against $dt/t$ to get
the basis for $\mathcal L_0$. Its determinant is the same
Wronskian, so the inverse also has the required radius.
Variation of constants as in Section~\ref{rel:sec} finishes
the proof.
\end{proof}

\subsection{The complete Frobenius germ of the nested sum}
Write $T_A(x)$ for the transfer of A and $M_j^A(x)$ for its
unbalanced recurrence product. Set
\[
 b(X,k)=g(X)-g(k)-g(X-k)+(X-k)\log(8^{p-1}),
 \qquad
 C(X)=\diag(1,p,p^2)\exp b(X,J).
\]
We will use this explicit $C(X)$ in \eqref{rel:rec}. In particular
it contains no Franel transfer coefficient.

\begin{lemma}\label{rf:lift}
The system $A(X,t)$ admits a coefficientwise dagger matrix
$\mathscr D$ as in \eqref{rel:matrix}, analytic at zero with
$\mathscr D(X,0)=C(X)$. It takes analytic input solutions at one
to analytic solutions at one.
\end{lemma}
\begin{proof}
For $0\le j<p$ define two scalar series by the row
\[
 (D_j,H_j)=e^{b(X,k)}
   \frac{(pk-pX)_j}{8^j(1+pk)_j}
   e_1^{\mathsf t}M_j^A(pk)T_A(k).
\]
Here $e_1$ is the first column of the identity of size two.
One has $H_j=k^2 I_j$ with $I_j$ restricted. For $j=0$
this follows from $T_{A,12}=O(k^3)$, and for $j>0$ the
second column of $M_j^A(pk)$ has the required factor already
in the first recurrence step. With $k$ denoting a differential
variable set
\[
 W_j(X,k;t)=D_j(X,k)+
      \frac{t^p}{8}(k-X)(k+1)I_j(X,k+1).
\]
Use the scalar operator
\begin{equation}\label{rf:op}
 \widehat F(t)=\sum_{j=0}^{p-1}t^j
           \left(W_j(X,\theta;t)F\right)(t^p),
\end{equation}
where only the argument of the differentiated input is replaced
by $t^p$. In particular the explicit factor $t^p$ remains $t^p$.
The estimates for $T_A$ in \cite{I} and those for the balanced
factorial exponential bound each series in total degree $d$ by
$v_p\ge (p-2)d/(p-1)-O(1)$. Translation in $k$ by one preserves
the estimate. After the companion reduction, each differentiation
raises the degree in $t,P(t)^{-1},X$ by at most a fixed constant
and costs no $p$-adic digits. Consequently the matrix of
\eqref{rf:op} and its first two derivatives against the state
at $t^p$ is dagger. The same bound and Lemma~\ref{rf:disc}
give convergence on analytic input germs at one.

To prove horizontality, apply \eqref{rf:op} to $F_{X,z}$.
For the scalar binomial factor, splitting complete blocks gives
\[
 c_{pk+j}(pX,pz)=
 e^{b(X,k+z)-b(X,z)}
 \frac{(p(k+z-X))_j}{8^j(1+p(k+z))_j}c_k(X,z).
\]
For example the quotient of the factors not divisible by $p$ in
a complete block beginning at $k+z$ is the exponential of
$b(X,k+z+1)-b(X,k+z)$ by the increment identity for $g$
and its oddness. The remaining first factor in the numerator and
last factor in the denominator supply the small block. This
derivation is valid in the nilpotent algebra even at a zero of
a numerator. In the Franel recurrence, iteration of the transfer
gives
\[
 a_{pk+j}(pz)=
 e_1^{\mathsf t}M_j^A(p(k+z))T_A(k+z)
     (a_k(z),a_{k-1}(z))^{\mathsf t}\pmod{z^3}.
\]
Indeed the reflected first column of $T_A(z)$ is $e_1+O(z^3)$,
by \cite{I}, Theorem 4.1. Multiplying these two identities first
gives $D_j$ on the forward term and $H_j$ on the backward term.
The latter vanishes at $k=0$ because $a_{-1}=0$. Reindex it
by $k\mapsto k+1$ and use
\[
 c_{k+1}(X,z)(k+1+z)^2
    =c_k(X,z)(k+z-X)(k+z+1)/8 .
\]
The reindexing contributes $t^p$, exactly as in $W_j$.

We have proved $\widehat F_{X,z}=e^{b(X,z)}F_{pX,pz}$.
The initial state vector is proportional to
$(1,z,z^2)^{\mathsf t}$ on which $J$ acts by $z$ modulo
$z^3$. The target vector has $pz$ in place of $z$.
This gives exactly $C(X)$, in the displayed order.
The fundamental system at zero proves \eqref{rel:matrix}
there and then on the complete dagger domain by uniqueness.
The same equation holds on the analytic endpoint germs by
continuation of the rational rows and convergence of the
differential operator on the endpoint disc.
\end{proof}

\subsection{The endpoint map}
Let $B_X$ be the map taking a column $(v,w)^{\mathsf t}$ to the
analytic state germ $Y$ at $t=1$ specified by
\[
 F(1)=v,\qquad \theta F(1)=X(v-8w).
\]
Define $C_X^*(y_0,y_1,y_2)^{\mathsf t}
   =(y_0,(y_0-y_1/X)/8)^{\mathsf t}$.
The following construction requires only the rational matrices
of this section, the factorial logarithm and the fixed connection
$\mathcal H\theta$.
\begin{theorem}\label{rf:main}
For every $p\ge5$ the transfer in F is
\[
 T(X)=C_{pX}^*
  \left[\mathscr D(X,t)\big(B_X\big)(t^p)\right]_{t=1},
\]
where $\mathscr D$ is evaluated by \eqref{rel:rec} with the
specified $C(X)$. Its order $m$ uses at most $m+2$ successive
relative primitives and origin factorial coefficients of index
at most $m+3$.
\end{theorem}
\begin{proof}
Write $m_j=(\theta^j F)(1)$. Applying $\theta^d$ to the
differential equation gives the vanishing of the moment functional
$[k^j]=m_j$ on
\[
 -8 k^{d+3}+
 (k-X)Q_A(k)(k+1)^d+
 (k+1)(k-X)(k+1-X)(k+2)^d .
\]
The coefficient of $k^{d+3}$ cancels and the next coefficient is
$9(d+1-X)$. These identities are equivalent to those for F in
\cite[Section~6]{I}. Indeed use the test polynomial $(k+1)^d$ there in place of $k^d$. Directly, the three terms are
$-8k^3 k^d$, $-Q_A(k)(X-k)(k+1)^d$ and
$(X-k)(X-k-1)(k+1)(k+2)^d$.
They determine $m_{d+2}$ successively with $m_0,m_1$ as
prescribed, without a pole in $X$ at zero. These jets determine
a unique formal analytic germ since polynomials in $\theta$
give the ordinary derivatives by falling factorials at $t=1$.
The moment identities imply the differential equation to all
orders there. Lemma~\ref{rf:disc} gives convergence.

At one, \eqref{rf:op} yields the two original digit moment
weights of \cite{I}. For the zeroth moment the explicit $t^p$
can be set equal to one. For the first moment the unreindexed
term has multiplier $pk+j$ and reindexing changes it to
$p(k+1)+j$. Differentiating $t^p$ supplies exactly the extra
$p$. Thus $C_{pX}^*$ projects to the specified adjacent entry.

More explicitly, polynomial reduction at the first $d$ steps
has only simple poles among $1,\ldots,d+1$, with common
denominator dividing $\prod_{i=1}^{d+1}(X-i)$ and integral
numerators, up to a fixed unit. This follows by induction using
the pivot $9(d+1-X)$. A residue at $i$ loses at most
$v_p((d+1)!)$ digits. At any fixed Taylor order $j$ at zero
the expansion of a simple pole costs at most
$(j+1)\log_p(d+1)$ more digits. The positive linear slope in
the digit weights absorbs both losses. Hence the formal
endpoint moments coincide coefficientwise with the rational
reductions summed at zero in the moving-pole lemma of \cite[Section~6]{I}. That lemma and the subsequent pole cancellation
identify precisely these two reduced rows with $T(X)$.
In evaluating the formal identity the auxiliary $T_A$ is
eliminated by uniqueness in Lemma~\ref{rel:prim}.
The output projection divides by $X$ at most once and $J^3=0$,
so degree $m$ uses the matrix through $m+1$ and factorial
coefficients through $m+3$. This proves both bounds.
\end{proof}

\section{An obstruction to the ordinary logarithmic construction}
\label{obs:sec}
The relative formulas already compute coefficients in all four
rows. What is missing is a bound in ordinary cyclotomic words.
One tempting approach is to simplify each auxiliary connection
at deformation zero and then integrate its higher coefficients.
We first locate the precise obstruction to this approach. This
will tell us which part of the construction must change and
which arithmetic comparisons we can keep.

It is natural to ask whether the four remaining coefficient systems
can be treated by the same change of unknowns as in
Section~\ref{rc:sharp}. For the equations used here this can be
decided by a calculation in characteristic zero. The obstruction
concerns a presentation of the full differential equation. It
does not exclude a different summand, or an identity for a small
set of its matrix coefficients.

\begin{theorem}\label{obs:thm}
Take the full shifted scalar equation for $F$ in
\eqref{rg:shift} or the equation \eqref{rf:ode}.
After any fixed finite algebraic cover of the variable line,
there is no single-valued algebraic gauge on that cover, rational
or meromorphic in $X$ near zero, transforming the family into
\[
 dY=X\Omega(X)Y
\]
with $\Omega$ regular in $X$ at zero on the ordinary locus
away from finitely many additional points. The gauge itself
may have a pole at $X=0$. Here the assertion is for algebraic
families in characteristic zero, or analytic families over the
complex numbers in the parameter, and gauges invertible at
generic $X$.
\end{theorem}
\begin{proof}
For an algebraic formula one can embed a finitely generated
coefficient field in $\mathbb C$. It suffices to work with the
complex family. At $X=0$ the map $F\mapsto\theta^{r-2}F$ in
the Gauss cases, or $F\mapsto\theta F$ in the Franel case,
is a surjection of local solution spaces onto a rank-two
quotient. Indeed local primitives on a simply connected
ordinary disc give preimages. The kernel consists of polynomials
in $\log t$ of the appropriate degrees. Its monodromy is
unipotent on the whole fundamental group.

Choose the basepoint on $0<t<1$. On the rank-two quotient
the equations have the respective divergence forms
\begin{align*}
 (t h')'+\frac{\mu^2}{1-t}h&=0,\qquad \mu=1/d,\quad d=2,3,\\
 (tP(t)h')'-(1/4+t/8)h&=0,\qquad P(t)=(1-t)(1+t/8).
\end{align*}
In the first case the exponents at zero are both zero and
those at one are zero and one. There is exactly one holomorphic
line at either end. At zero this follows by the recurrence for
the Taylor coefficients. At one a holomorphic solution must
vanish by the simple pole, and its first derivative determines
all subsequent coefficients. A nonzero solution with this form
exists by the series in the proof of Theorem~\ref{rg:result}.
All exponents are integral and nonnegative. Regular singular
theory therefore gives nonidentity unipotent monodromy at
both ends, with these holomorphic lines as fixed lines.
The lines are distinct. Indeed the solution with $h(0)=1$ is
\[
 h(t)=\sum_{j\ge0}\frac{(\mu)_j(-\mu)_j}{(j!)^2}t^j.
\]
Here $(a)_j=a(a+1)\cdots(a+j-1)$, with $(a)_0=1$.
Its partial sum through $j=n$ at one equals
$\prod_{k=1}^n(1-\mu^2/k^2)$, since the difference of two
successive products is precisely the corresponding summand.
The product has positive limit by convergence of
$\sum_k\mu^2/k^2$ and $0<\mu<1$. The series converges absolutely
there, so this is also its limit along the real segment. It
cannot be the solution holomorphic at one.

In the second case $tP(t)$ has a simple zero at each end.
The two local exponents coincide at zero at either end,
and a holomorphic solution is determined by its value there.
Its coefficient recurrence at positive degree $j$ has a
nonzero multiple of $j^2$ as pivot. Thus both monodromies
are again nonidentity unipotents. If their fixed lines were
equal, a nonzero solution would extend holomorphically to both
ends along the segment. Multiply the equation by $\overline h$,
integrate and use the zero boundary term. It gives
\[
 \int_0^1 \left(tP(t)|h'(t)|^2+(1/4+t/8)|h(t)|^2\right)dt=0,
\]
which is impossible by positivity.

In either case let the two monodromies be $1+N_0,1+N_1$ on
the quotient. In a basis made of the distinct fixed lines
$N_0$ and $N_1$ have a single nonzero entry in opposite
off-diagonal positions. Hence
$\operatorname{tr}(N_0N_1)\ne0$.
After deleting branch points and any further exceptional
points, suitable positive powers of both loops lift to closed
loops based at the same chosen point of the finite cover.
The paths can be perturbed to avoid the extra points without
changing their original monodromy. For the product of these
lifted powers $a,b>0$, the trace on the full system of rank $R$
at $X=0$ equals
\[
 R+ab\operatorname{tr}(N_0N_1)\ne R.
\]
The trace is continuous in $X$ by analytic dependence of
transport along a compact path, for example by the uniformly
convergent series of successive integrals. On the proposed
transformed equation the same trace tends to $R$ because
the connection tends to zero on the path. At generic nonzero
$X$ a single-valued gauge preserves this trace, even if its
inverse diverges at zero. The two limits contradict each other.
\end{proof}

Thus the relative coefficients have a concrete role in this
particular construction. The theorem gives no transcendence or
independence result for their specializations at $p$-adic points.
In particular it cannot prove that the doubly projected transfer
itself is outside a cyclotomic period algebra.

\section{Frobenius on iterated punctured lines}\label{ga:general}

The equations of Section~\ref{rg:sec} have a rank-two quotient
at deformation zero. We will change the integral representation
\emph{before} taking the constant term. The important feature of
the new representation is that its successive fibers are lines
with marked points. This makes the order-zero connections
constant after relative cohomology. We give the comparison
in detail, since a factorization of the Laurent polynomial
alone would give neither a period formula nor an identification
with the arithmetic transfer.

\subsection{The class of fibrations}

Let $N$ be prime to $p$, let $K$ be the unramified field
containing $\mu_N$, and let $\sigma$ be its Frobenius. Work
first over the algebraic constants inside this field.
A nonzero constant is allowed in a logarithm if its logarithm
is an algebraic linear combination of level $N$ words of
length one. Require this also of its Frobenius conjugates.
This applies, for example, to products of roots of unity and
nonzero differences of roots of unity in $\mu_N$. All
functions defining the punctures will have good reduction on
the indicated open sets. An invertible function on a punctured
affine line in the construction is a product of an invertible
function on its base and integer powers of the finite puncture
factors. The constant factors of these units and of the
puncture differences must be $p$-adic units with allowed
logarithm. An exponent zero is always permitted.

The first variable is $y$ on the line with $0,\infty$ and
some or all of $\mu_N$ removed. The second is $z$ on the
line with $\infty$ and the distinct finite sections $a_i(y)$
removed, one of them zero. All differences of distinct finite
sections are units on the first line. At the tangent $y=0$
we require that the finite sections have finite limits in
$\{0\}\cup\mu_N$, possibly after a common rescaling by a constant
$p$-adic unit with allowed logarithm.
The collisions allowed here are disjoint pairs with simple
contact, with leading differences having allowed logarithms.
Thus at a collision $a_j-a_i=c y+O(y^2)$ with $c$ a unit.
One may omit the second line if unnecessary.

In the three-variable case the last line, of coordinate $x$,
has punctures $0,1,r,\infty$, with $r,1-r$ units on the
two-variable base. At each finite section $z=a_i(y)$ we
require that the value of $r$ be $0,1$ or $\infty$ as a
rational function in $y$. The leading coefficients in the
local parameters $r,1-r,1/r$, respectively, must be units
of the first line as above. In this case take $N$ even.
A sign change of a fiber coordinate is understood if the
fixed points are $0,-1,\infty$ instead. All these conditions
are preserved by applying $\sigma$ to the constants.

Let $f$ be a unit of the resulting open set of dimension $s$
and use the twisted differential
\[
 \nabla_X=d+X\,d\log f\wedge .
\]
The symbol $f^X$ records this differential. It need not be a
single-valued function. We work over $K((X))$ with coefficients
in rational functions regular on the open set or in their
dagger algebra. By dagger we mean series in the coordinates
and inverses of the deleted factors, with coefficient valuations
bounded below by a positive multiple of their total degree
minus a constant. This convention is applied at each degree
in $X$. A top logarithmic form is a constant linear combination
of wedges of one logarithmic puncture differential per line.
The constants in such a representative are algebraic over
$\mathbb Q$ and independent of $X$. We take bases over these
constants before extending scalars. The coefficient field for
linear independence may then be enlarged to $K((X))$, whereas
arbitrary changes of basis over $K$ need not preserve a
weight assertion with algebraic coefficients.

Use the coordinate lift $\phi$ taking each variable to its
$p$th power, with source punctures and coefficients conjugated
by $\sigma$. The induced comparison on top cohomology is
\begin{equation}\label{ga:pull}
 \mathfrak F_X[\beta^\sigma]=
 \left[p^{-s}\left(\frac{f^\sigma\circ\phi}{f^p}\right)^X
                          \phi^*\beta^\sigma\right]_{pX}.
\end{equation}
Here the source has parameter $X$, and the brackets denote
the class modulo exact twisted forms at the indicated parameter.
The ratio reduces to one and its power uses the logarithm
near one. If $\phi$ is expressed after a change of toric
coordinates its coordinate powers are unchanged. Under a
rescaling by a nonconstant unit one uses the actual lift, or
the horizontal Taylor comparison of the two lifts as explained
below.

\begin{theorem}[Logarithmic reduction and purity]\label{ga:pure}
The top cohomology for the rational algebra and for the
coefficientwise dagger algebra have the same presentation by
constant logarithmic forms and constant relations after
extension of scalars to $K((X))$. Any constant relation already
has an exact primitive rational in $X$ and the variables.
In constant bases the matrix of \eqref{ga:pull} has no negative
powers of $X$, has invertible constant term and has homogeneous
level $N$ coefficients of weight $m$ at order $m$. The inverse
has the same property. In particular constant linear independent
classes remain independent after extension to the dagger algebra.
\end{theorem}

\subsection{Relative reduction}

For the proof we need a one-dimensional calculation with matrix
coefficients. During successive projections a horizontal
column $Y$ will have differential $dY=X\Omega Y$, with
\[
 \Omega=\Omega_{\rm base}+\sum_i R_i\omega_i,\qquad
 \omega_i=d\log(z-a_i).
\]
All residues $R_i$ are constant matrices. Use rows as forms
acting on $Y$. In the $z$ direction the cohomology is the
space of lists of rows $(b_i)$, representing $\sum b_i\omega_i$,
modulo the constant image
\begin{equation}\label{ga:quot}
                 (hR_i)_i,\qquad h\text{ a single row}.
\end{equation}
For rational coefficients at formal $X$ one can see this by
removing poles in decreasing order. At a finite pole of order
$k+1>1$ the leading primitive is obtained by inverting
$-kI+XR_i$ on rows. At infinity use the residue
$-\sum_i R_i$ in the coordinate $1/z$. This removes the
polynomial part also. A primitive of a logarithmic form must
therefore be constant in $z$, giving exactly \eqref{ga:quot}
since $X$ is invertible. All operations on rational inputs
are rational in $X$.

Here are the details that allow the same argument for dagger
coefficients, and also for an input that is a series in $X$.
Partial fractions of a monomial in the puncture factors use
differences of distinct sections as denominators. These are
integral units on the good domain. Repeatedly separate a
pair of distinct poles using
\[
 \frac1{(z-a_i)(z-a_j)}
   =\frac1{a_i-a_j}
       \left(\frac1{z-a_i}-\frac1{z-a_j}\right).
\]
The total number of steps on any resulting term is at most
the original degree. Polynomial factors can be expanded in
$z-a_i$ by the binomial theorem. The degrees in the base
generators thus grow at most linearly, with no valuation loss.
For the untwisted derivative remove all higher poles and
the polynomial part by integration, choosing zero constant
polynomial term. At monomial degree $D$ this costs at most
$\lfloor\log_p(D+1)\rfloor$ digits. For the twisted derivative
subtract the corresponding exact form, leaving the simple
poles and the correction from $X\Omega$, which increases
the $X$-degree by one. Iterating only finitely many times
at any given order, starting at the fixed lower order,
preserves positive linear growth. This gives the asserted
surjection. For injectivity compare the lowest order of
a proposed primitive. An untwisted derivative has zero
residue at every puncture, by the Laurent expansions.
Its kernel is the constant rows in the fiber variable.
Subtract the constant row and its contribution
$X(hR_i)_i$, and iterate at the next order.
This proves the assertion for the dagger quotient, including
the absence of any extra relations. At fixed Taylor order the
same argument permits termwise reduction of a series with
exponentially decaying coefficients and at most linear growth
of generator degree. Indeed only a bounded number of passes
is required, each costing at most logarithmically many digits
and multiplying the degree by a bounded factor.

Fix constant complements to \eqref{ga:quot}. The induced
differential on the base has the same logarithmic form,
with an overall factor $X$ and constant matrices. Indeed
the forms $\omega_i$ are closed and
\[
 \omega_j\wedge\omega_i=
 d\log(a_i-a_j)\wedge(\omega_i-\omega_j)\quad(i\ne j).
\]
The assertion follows by evaluating the exterior derivative
of a representative against $dY=X\Omega Y$ and using the
constant quotient map. The induced connection is flat because
the original one is flat, and an exact relative form gives
an exact correction. At top degree this is precisely the
quotient we need. First divide by derivatives in the last
variable, multiplying by the top wedge on the base. The
remaining derivatives from base variables act by the induced
differential just computed. Every relative logarithmic
representative can be lifted by the full $\omega_i$, so these
give all remaining relations. Repeat through the first line.
In particular the rank is independent of $X$ over the
Laurent field. We make no assertion that setting $X=0$
before taking the quotient preserves rank.

\subsection{Frobenius on a single line with matrix coefficients}

Use the horizontal comparison $D$ on the coefficient systems,
in the convention
\[
 dD=X\phi^*\Omega^\sigma D-pX D\Omega.
\]
At the start of the induction $D=(f^\sigma\circ\phi/f^p)^X$
is scalar. The image of the constant row list $b^\sigma$
in the relative quotient is represented by the unique list
$B$ in the fixed complement satisfying
\begin{equation}\label{ga:reduce}
 p^{-1}\phi^*(b^\sigma)D=B+d_z H+pXH\Omega_z .
\end{equation}
Here $b^\sigma,B$ also denote the corresponding one-forms.
All differentials in this display are relative. The resulting
comparison on cohomology is horizontal over the base by the
chain rule, with the same displayed convention for $D$ and
the induced matrices. More explicitly, apply the total
differential to the two sides of \eqref{ga:reduce}, keeping
the base component of the forms and reducing the resulting
mixed two-forms modulo relative exact forms. The term from
the primitive drops out by flatness. The factor $p^{-1}$
is constant. Thus after every projection the matrix on
coefficients is again horizontal. At order zero the scalar
input is one, and the pullback of each finite vertical
puncture differential, divided by $p$, equals its corresponding
differential modulo an ordinary exact form. The primitive
of the difference is
$p^{-1}\log(\phi^*(z-a_i^\sigma)/(z-a_i)^p)$.
This is a dagger function since the quotient is congruent
to one. The same observation works inductively with
constant matrices at order zero. For the compatible bases take the same ordered marks,
rational complements and rational splittings at each step.
These choices are possible because the initial residues are
integers and a differential of the logarithm of a base
unit is an integral sum of the preceding puncture forms.
The comparison in these bases has identity constant term.
Any other algebraic constant bases change its entries by
algebraic linear combinations and preserve invertibility
of the constant term. In particular the
relative comparison is integral in $X$ and invertible
formally. The primitive $H$ can have a pole of order at most
one in $X$, from eliminating \eqref{ga:quot}.

We describe the computation of $B$ in terms of tangential
transport. At a fixed fiber use the two systems with matrices
\[
 \mathcal A=\begin{pmatrix}0&b^\sigma\\0&\Omega^\sigma\end{pmatrix},
 \qquad
 \mathcal A'=\begin{pmatrix}0&B\\0&\Omega\end{pmatrix}.
\]
The entries in these arrays denote one-forms in the fiber
variable. The comparison on these extensions is
\[
       \mathcal D=\begin{pmatrix}1&pXH\\0&D\end{pmatrix},
 \qquad d_z\mathcal D=X\phi^*\mathcal A\,\mathcal D
                         -pX\mathcal D\mathcal A'.
\]
The sign and factor follow directly from \eqref{ga:reduce}.
Let $\mathcal Y_i,\mathcal Y'_i$ be the local fundamental
matrices with identity tangential constant at $a_i^\sigma,a_i$
for these systems with parameters $X,pX$, respectively.
On the endpoint annulus there are constant-in-$z$ matrices
\[
 \mathcal D\,\mathcal Y'_i=(\mathcal Y_i\circ\phi)\,\mathcal C_i,
 \quad
 \mathcal C_i=\begin{pmatrix}1&k_i\\0&M_i\end{pmatrix}.
\]
The lower right block is the tangential comparison for $D$.
The existence of these constants follows by differentiating
the quotient. For clarity, local fundamental matrices have
form $H(q)q^{pX R}$ or $H(q')q'^{X R^\sigma}$
with analytic factor equal to the identity at zero,
$q=z-a_i$, $q'=\phi^*(z-a_i^\sigma)$. On an outer annulus
$q'=q^p u$ with $u\equiv1$ modulo positive valuation.
The analytic factors converge there at every fixed order,
by the logarithmic recursion. In the ring obtained by adjoining
the polynomial variable $\log q$ the constants of the derivative
are the coefficient constants, by comparing Laurent coefficients
at each logarithmic degree. Since $\mathcal D$ is log-free and
$\log q'=p\log q+\log u$, comparison of the coefficients
in $\log q$ gives
\begin{equation}\label{ga:res}
 R_i^\sigma M_i=M_iR_i,\qquad b_i^\sigma M_i=B_i+k_iR_i .
\end{equation}

Choose a reference index $o$ and let $\mathcal G_i$ and
$\mathcal G'_i$ be the transports from its tangent to $i$
for the two extension systems, using $\mathcal G_o=
\mathcal G'_o=1$. Continuation gives
\begin{equation}\label{ga:transport}
 \mathcal C_i\mathcal G'_i=\mathcal G_i\mathcal C_o .
\end{equation}
We justify the passage from the annular comparison to the
path identity. In general $z\mapsto z^p$ does not send the
marked points to the source marks. An equality of horizontal
solutions near one end alone would leave the normalization
at the other ends to be checked.

Fix a good integral fiber, extending the unramified field if
necessary. Work modulo $X^{d+1}$ for an arbitrary $d$. The
two systems are unipotent over $K$ by the filtration by
powers of $X$, including when the row $B$ has coefficients
depending on $X$. The comparison $\mathcal D$ is defined at
this truncation because $XH$ has no negative powers. Write
$a_i^*$ for the source mark, including substitution of the
base lift. In particular $a_i^*\equiv a_i^p\bmod p$.

First construct an auxiliary lift $h$ satisfying
\[
 h\equiv z^p\bmod p,\qquad
 h\equiv a_i^*+(z-a_i)^p\bmod (z-a_i)^{p+1}
 \quad\text{for every finite mark }i.
\]
Indeed, in the integral polynomial ring the numerator
$a_i^*+(z-a_i)^p-z^p$ is divisible by $p$. Interpolate the
quotients modulo $(z-a_i)^{p+1}$ by the Chinese remainder
theorem, using the unit differences, and add $p$ times this
interpolant to $z^p$. At an additional ordinary point $b$
separated from the marks we may prescribe $h(b)=b^p$ by
making the interpolant vanish there. Now
\[
 h-a_i^*=(z-a_i)^p U_i,\qquad U_i(a_i)=1,\qquad
 U_i\equiv1\bmod p .
\]
The last congruence follows by reduction and cancellation
in the polynomial ring. Inverting the $U_i$ retains the
entire affine special fiber. This gives a morphism of
logarithmic pairs whose map on each punctured normal line
is $t\mapsto t^p$. In particular it preserves the chosen
unit vectors. Here we only compare finite ends. To compare
an ordinary point with infinity one uses the same argument
in the reciprocal coordinate, with a finite mark at zero.

Next let $P(h,\phi)$ be source Taylor transport from $\phi(z)$
to $h(z)$ and put $\widehat{\mathcal D}=P(h,\phi)\mathcal D$.
This is a horizontal map to the pullback by $h$. Indeed
differentiating transport gives the endpoint connection
on the left and minus the initial connection on the right,
so the intermediate terms cancel. For convergence interpolate
by $\phi+\tau(h-\phi)$. On a sufficiently small strict
neighborhood of the good domain each ratio
$(h-\phi)/(\phi-a_i^*)$ has norm strictly less than one.
Expand the denominators geometrically. The resulting
series in $\tau$ converge on a disc of radius greater than
one. Integrating a coefficient of index $n$ divides it by
$n+1$, with at most polynomial growth in norm. At fixed
$d$ at most $d$ successive integrations occur. Shrinking
the radius slightly at each step proves that evaluation
at $\tau=1$ is dagger. On an outer annulus at $i$ the same
argument applies. There the logarithm changes by
$\log((h-a_i^*)/(\phi-a_i^*))$, the series near one.
Uniqueness in $\tau$ consequently gives
\[
 \widehat{\mathcal D}\,\mathcal Y'_i
       =(\mathcal Y_i\circ h)\mathcal C_i
\]
with precisely the original annular constant.

Finally write $\mathcal R_i,\mathcal R'_i$ for the residues
of $\mathcal A,\mathcal A'$ at the respective marks and
$J_i,J'_i$ for the corresponding analytic factors of the
local solutions. Equation~\eqref{ga:res} says
$\mathcal R_i\mathcal C_i=\mathcal C_i\mathcal R'_i$.
Thus the powers of $\log q$ cancel, giving
\[
 \widehat{\mathcal D}=
 J_i(h-a_i^*)\exp(X\mathcal R_i\log U_i)\,
             \mathcal C_i\,J'_i(q)^{-1}.
\]
This expression extends throughout $|q|<1$ and takes the
value $\mathcal C_i$ at its center. It also proves that
the map belongs to the dagger algebra across the marks.
In the partial fraction expansion of each dagger entry
the negative powers at one mark come only from the
principal part there, since the other differences are
units. Annular uniqueness kills all those parts. The
remaining series in $z$ retains exponential decay.

We can now apply the naturality of the Frobenius invariant
path in the category of unipotent logarithmic dagger
connections used in the proof of \cite[Theorem 4.1]{BF}.
For $\widehat{\mathcal D}$ the two endpoint maps are
$\mathcal C_o,\mathcal C_i$. For the algebraic pullback by
$h$ the path is the source path, by functoriality and the
unit normal vectors just checked. The resulting commutative
square is \eqref{ga:transport}. If the initial point is the
ordinary point $b$, its comparison is the original value
there because the Taylor transport at $b$ is the identity.
This proof works at every truncation. In particular it
introduces no periods depending on the auxiliary interpolant.

These formulas give a finite recursion. To display its
triangular structure, denote the upper right and lower
right blocks of $\mathcal G_i$ by $g_i,G_i$, and use
primes for the other transport. The top row of
\eqref{ga:transport} gives
\[
 k_i-k_o=g_i M_o-g'_i-k_i(G'_i-I).
\]
Here $G'_i-I$ is divisible by $X$. At degree $m$ the
upper right row of \eqref{ga:transport} determines
$[X^m](k_i-k_o)$ in terms of the given $M_o$, all coefficients
of $B$ through $m-1$, and the lower coefficients of the
$k_i$. For $m=0$ the difference is zero.
Indeed each occurrence of $B$ inside the connection has a
factor $pX$. Project \eqref{ga:res} onto the constant
complement to determine $B_m$. Explicitly, set
\[
 v_{i,m}=[X^m]\big(b_i^\sigma M_i-(k_i-k_o)R_i\big).
\]
The list $(v_{i,m})_i$ is the sum of $B_m$ and the image
of $[X^m]k_o$ under \eqref{ga:quot}. Solve for the remaining common
row $[X^m]k_o$ by any fixed linear splitting of
$h\mapsto(hR_i)_i$. The ambiguity in the common kernel
changes none of the answers. Such a row annihilates every
positive-length product starting with a residue, and changing
the primitive by it gives the stated freedom. Existence of
the comparison above proves consistency of the linear system.
Consequently if the $M_i$ and the transport coefficients
have weight equal to their order, $B$ has that property as
well. In fact an occurrence of $B_l$ on a word of length
$j$ contributes order $l+j$ and weight $l+j$. The argument
also holds after taking a logarithmic tangential specialization
in a base variable, provided the transport and the $M_i$
have regular logarithmic expansions there. Multiplication
and this specialization commute since the powers in the
base variable are nonnegative.

\subsection{Moving tangents and the innermost line}

For a single line no specialization in a base variable is
required. Write $f=c\prod_i(y-a_i)^{n_i}$ and
$c_i=c\prod_{j\ne i}(a_i-a_j)^{n_j}$. At the tangent $y-a_i$
the normalized scalar solution is $(f/c_i)^{pX}$ at the target.
The target and source powers here use the local solution with
the leading logarithm $n_i\log(y-a_i)$ and unit analytic
factor. Applying the comparison to it gives the pulled-back
source solution times
$\exp(X(\log c_i^\sigma-p\log c_i))$. These are precisely
the $M_i$ in \eqref{ga:res}. Their logarithms use the
allowed constants. Paths between the finite tangents split
at zero, and scaling each segment by a root of unity gives the
stated alphabet. The recursion now proves the one-line case.

We justify the specialization required in the recursion.
First consider the transport in $z$ from one marked tangent
to another, with parameters $z-a_i$. Its word coefficients
are Coleman functions of $y$ on the good locus. At $y=0$
they have expansions with nonnegative powers and logarithms.
Their constants, including the constant in $\log y$, have
weight equal to word length, at level $N$.

Here are details of this statement. Truncate at word length
$M$ and let $T_i$ be the letters in the free associative
algebra truncated at this length. Write $L_i$ for left
multiplication by $T_i$. For $i<j$ let $\delta_{ij}$ be the
derivation sending $T_i$ to $[T_i,T_j]$, $T_j$ to
$[T_j,T_i]$, and all other letters to zero. On the surface
with variables $y,z$ use the unipotent connection with matrix
\[
 \sum_i L_i\,d\log(z-a_i)
       +\sum_{i<j}\delta_{ij}\,d\log(a_i-a_j).
\]
It is flat. In its square the products of two base forms
vanish. For each pair, the commutator of the two left
multiplications cancels the two terms with $\delta_{ij}$,
by the wedge identity used above and
$[\delta_{ij},L_i]=[L_i,L_j]$.
Each operator raises word length by one. Restriction to
the fiber and application to the empty word compute exactly
the path series. The tangential path between the two sections
can equivalently be computed from a common horizontal frame
of this connection by taking its values at their two
tangents and dividing the matrices. This follows by
functoriality of Coleman paths on the good fibers.

We use the logarithmic normal-bundle specialization of
Besser and Furusho \cite[Proposition 3.6, Theorem 4.1 and
Propositions 4.4--4.5]{BF}.
We spell out the model near the fiber to which this is
applied. Work over the open base retaining $0$ and removing
the other bad fibers. At each colliding pair blow up the
intersection of the two sections on the fiber $y=0$.
The local coordinates are $q=z-a_i(y)$ and $y/q$ in one
chart, and $y$ and $u=q/y$ in the other. The two sections
now meet the exceptional line at $0$ and a nonzero unit
$c$, with its node at infinity. Simple contact and the
unit condition give relative normal crossings, also after
reduction. All forms displayed above are logarithmic there.
The normal-bundle rule takes the degree-zero term and
retains the logarithm as the logarithm of the normal
coordinate. At a crossing it does this in both coordinates.
In particular the expansions have no negative powers.
For the constant at the unit $y$-tangent, transport can
therefore be composed along the central line and the
exceptional lines, through the unit tangents of the nodes.
Indeed on each component choose the normal section for
which the leading value of $y$ is one. At a node the two
parameters are $q,y/q$, so the two choices agree at
their joint unit tangent. The composition rule for the
invariant paths gives the assertion. The change from the
tangent in $q$ to that in $u$ only adds a multiple of
$\log y$, with zero constant at this tangent.

There is a subtlety in the assertion about joint tangents.
The normal sections used here can have a pole at the node.
Write $v=y/q$, so the central component is $v=0$ and the
exceptional component is $q=0$. At the chosen word truncation
a common horizontal frame near the node has the form
\[
 H(q,v)\exp(R_q\log q+R_v\log v)\,C,\qquad H(0,0)=1 .
\]
The constant residues at the crossing commute by flatness.
To see the analytic factor directly, remove the exponential
on the right and solve first at $q=0$ in the $v$ direction,
then in positive powers of $q$ with coefficients in the $v$
series. The pivots at positive degree $n$ are
$n-\operatorname{ad}R_v$ and $n-\operatorname{ad}R_q$.
They are invertible by nilpotence. The initial $q$ equation
on $q=0$ is preserved by the $v$ equation there by flatness,
and the defect in the remaining $v$ equation is transported
by the $q$ equation, hence is zero. In the word filtration
each positive-degree term of the connection raises length,
as do the two residue operations. Thus at fixed truncation
only boundedly many divisions by positive indices occur in
each term. This preserves the open radius of convergence of
the local unit expansions.

By the normal-bundle rule, on the central component the
specialization replaces $H(q,v)$ by $H(q,0)$ and $\log v$
by $\log\bar v$ for the normal coordinate $\bar v$.
The dependence on that normal coordinate is polynomial in
its logarithm, so this description holds along the nonzero
normal line by continuation. The section $q\bar v=1$ on
the punctured component replaces $\log\bar v$ by $-\log q$.
Its tangential constant at $q=0$ is therefore $C$. On the
exceptional component the substitution $v\bar q=1$ gives
the same $C$. This verifies the gluing by the joint tangent
without evaluating either meromorphic section at its pole.
At a colliding marked point one has $q=y u$, or the same
identity with $u$ translated by the other section. Changing
the normal parameter adds $\log y$ to the fiber logarithm.
Taking the unit $y$-tangent removes this term. These uses
of specialization concern the algebraic unipotent word
connection on the smooth blown-up surface, prior to any
evaluation on the dagger Frobenius matrix.

On the central line the fiber forms are the logarithmic
forms at the limiting points. On an exceptional line they
are the forms at $0,c$ for the colliding pair and zero for
the other points, since the base logarithmic differentials
vanish along the chosen normal section. Scaling by $c$
gives the line with marks $0,1,\infty$ and possible tangent
logarithms of $c$. All transport coefficients have the
claimed weight by composition, inversion and shuffle. On
the central line any common rescaling changes the normal
coordinates by the same unit, contributing only the allowed
length-one logarithm of that unit in the residue exponential.
A path between two nonzero marked points can be composed through zero and each remaining path
scaled by a root of unity. This proves the statement
for algebraic constant matrix residues by evaluating the
free words. It applies also to the conjugate sections at
$y^p$, since replacing $y$ by $y^p$ multiplies its logarithm
by $p$ and preserves its tangential constant.

Next we make the input $M_i$ in \eqref{ga:res} explicit.
In two variables write
$f=F(y)\prod_i(z-a_i)^{n_i}$ with integral $n_i$.
In the parameter $q=z-a_i$ let $c_i(y)$ be the leading
coefficient of $f$, after removing $q^{n_i}$.
Then
\[
 M_i(y)=\exp\big(X(\log c_i^\sigma(y^p)-p\log c_i(y))\big).
\]
This follows by applying $D$ to the local solutions
$(f/c_i)^{pX}$ and their conjugates at the source. The
leading functions are units in $y$ by hypothesis. Hence
these matrices have the required homogeneous constants.

In three variables factor
\[
 f=F(y,z)\,x^{n_0}(x-1)^{n_1}(x-r)^{n_r}.
\]
First do the calculation in the universal inner fiber
without $F$, with independent parameter $r$ and lift
$r\mapsto r^p$. Its relative connection is
$dY=X\Omega_rY$, logarithmic at $0,1,\infty$ with constant
residues by the relative reduction. At $r=-1$ both fibers
have punctures $0,1,-1,\infty$. Their scalar comparisons
at the finite tangents are powers of constants with
logarithms in the span of $\log 2$. The one-line recursion
\eqref{ga:res}--\eqref{ga:transport} thus determines the
inner comparison there in homogeneous weights. Denote
its tangential comparisons at $r=0,1,\infty$ by $C_c$,
using $r,1-r,1/r$ respectively as parameters. They are
determined from the comparison at $-1$ by transport of
$\Omega_r$ on the two sides, exactly as in
\eqref{ga:transport}. These transports use level two
words, including at infinity by inversion. In particular
the $C_c$ have homogeneous coefficients and intertwine
the corresponding residues, denoted by $R_c$.

For the actual fibration the comparison without $F$ is
obtained by replacing the source parameter $r^p$ by
$r^\sigma\circ\phi$. To check this, join the two parameters
by their affine interpolation with a variable $\tau$.
They differ by a function divisible by $p$ on the good
domain. All required inverses along this interpolation
exist by geometric expansion, also on a sufficiently
small strict neighborhood. Apply the inner reduction with
$\tau$ as an additional base variable. Its horizontality
in $\tau$ is exactly the differential equation of source
transport with target held fixed. Its solution from
$\tau=0$ to $\tau=1$ is the convergent Taylor transport
within a residue disc. This also shows independence under
a change of vertical Frobenius lift reducing to the same
map, since vertical motion alone induces zero base
derivative. Equivalently, at the level of differential
forms one integrates the $\tau$-component of the pulled
back closed twisted form. Exponential decay in $\tau$,
preserved under division by positive integers, makes
the difference of the two evaluations exact.
Consequently in local fundamental matrices near $c$ the
comparison is obtained by using the same $C_c$ with the
actual source argument on the outer annulus.

At $z=a_i$ write $F=f_i(y)q^{e_i}(1+O(q))$ and write
the chosen parameter near $r=c$ as
$l_i(y)q^{m_i}(1+O(q))$, $m_i>0$. The effective residue
in $z$ is $e_i I+m_i R_c$. The local fundamental matrix
is $F^{pX}$ times the fundamental matrix at $c$ evaluated
at $r$, with the leading factor
$\exp(pX((\log f_i)I+(\log l_i)R_c))$ removed on the
right. The source has the identical description with
the conjugate parameters. Substituting them gives
\begin{equation}\label{ga:input}
 M_i(y)=
 \exp\!\left(X\big(\log f_i^\sigma(y^p)I+
                  \log l_i^\sigma(y^p)R_c^\sigma\big)\right)
 C_c
 \exp\!\left(-pX\big(\log f_i(y)I+\log l_i(y)R_c\big)\right).
\end{equation}
In particular the higher terms of the moving parameters
do not contribute an unexplained factor. All functions
in the exponent are logarithms of units of the base.
Their constants at zero are allowed logarithms, so
\eqref{ga:input} satisfies the required homogeneity.

\begin{proof}[Completion of the proof of Theorem~\ref{ga:pure}]
Use \eqref{ga:res}--\eqref{ga:transport} on the $z$-line.
The preceding specialization computes its comparison $B$
at the unit $y$-tangent in homogeneous weights, starting
from the scalar $M_i$ or \eqref{ga:input}. 

There are two issues in passing from good fibers to the
tangent. We need an equality of expansions, and we need a
ring on which taking a constant term respects products.

Fix a truncation. Reconstruct a matrix $B_{\rm rec}$ by the
finite recursion with the constant linear splittings chosen
above. All the transport entries used in the recursion are
evaluations of finite word series. In particular one first
takes the free transport on the moving line and then
substitutes the already computed coefficients of $B_{\rm rec}$
in its letters. No flatness in $y$ of a system with
arbitrarily varying substituted residues is being assumed.
By the preceding normal-bundle computation these free
coefficients are Coleman functions of $y$ with expansions
in $K[[y]][\log y]$ converging on the punctured unit disc.
For the source one can remove the inverse images under
$y\mapsto y^p$ of the other deleted points. This does not
shrink the good special fiber and the map at zero is
logarithmic. The input logarithms have the same expansion
property by factoring off the order of the corresponding
unit at zero. Constant splittings, sums and products preserve
this property, so it holds for $B_{\rm rec}$ as well.

On every good integral fiber the comparison just proved
identifies $B_{\rm rec}$ with the dagger matrix $B$ obtained
by relative reduction. This gives equality on an ordinary
residue disc, after a finite unramified extension if needed.
Indeed the integral points in such a disc have a limit point
there, and the entries are locally analytic. View a dagger
function as an evaluation of the unit connection. The uniqueness
principle on the connected good base
\cite[Corollary 4.13]{BesserT} then identifies the two
Coleman functions. This equality also holds for their
expansions on the outer annulus at zero. To see the last
step, use the one-variable annular fiber functor of
\cite[Section 2, Definition 2.6 and Proposition 4.5]{BF}.
Continuation of the horizontal section in a Coleman
representative to this functor, followed by its evaluation
row, respects every morphism of representatives by
naturality. For the unit connection the resulting expression
is the usual Laurent expansion. For a logarithmic word
connection it is the logarithmic solution with the
tangential constant computed above.

We have thus proved regularity for the particular entries
under consideration. On the ring of these expansions
setting $y=\log y=0$ is multiplicative. No constant-term
rule for products of arbitrary Laurent series is needed.
Moreover $B$ is horizontal and log-free. Factoring out the
two normalized local solutions, as in \eqref{ga:res}, gives
a constant intertwining the residues since the source
parameter is $y^p$. After the logarithms cancel, the
analytic factors on both sides have value one. Hence the
value supplied by the recursion is the actual comparison
at the unit tangent. All its other tangential
comparisons follow by transports of the base connection
between $0$ and the other finite punctures. They have
homogeneous weights. Apply the one-line recursion once
more to obtain the full normalized pullback on top
cohomology. Its inverse has the same property by formal
matrix inversion with constant invertible term. The
relative reductions already proved the presentation
and the rationality of primitives for constant relations.
\end{proof}

\section{Two ordinary period formulas from the Hesse cubic}
\label{ga:torus}

We connect the logarithmic quotient to the original recurrence
in two steps. Digit projection is performed in the generating
variables before identifying their Euler operators. The projected
operator then has exactly the multipliers already calculated
in Section~\ref{rg:sec}. This order avoids an assumption that
an equality for scalar sums extends automatically to all
twisted classes.

\subsection{The normalized Cartier trace}

Write $\mathbf t=(t_1,\ldots,t_s)$ for torus coordinates and
$\nu=\bigwedge_j d\log t_j$. Use $[G]$ to denote the twisted
class of $G\nu$, with the power of $f$ included as a symbol
in $G$. Thus $[Hf^X]$ has representative $H\nu$ in the
complex with differential $\nabla_X$. A total Euler derivative
of $Hf^X$ represents zero, by differentiating the corresponding
wedge with one factor omitted.

\begin{lemma}\label{ga:trace}
Suppose $f$ in Theorem~\ref{ga:pure} is a Laurent polynomial
with integral coefficients and use the coordinate lift.
For a fine form $[H f^{pX}]$, with $H$ coefficientwise
dagger in the torus variables and $1/f$, decompose
\[
 H(\mathbf t)\left(\frac{f(\mathbf t)^p}
       {f^\sigma(\mathbf t^p)}\right)^X
       =\sum_{0\le d_i<p}\mathbf t^{\mathbf d}
                               H_{\mathbf d}(\mathbf t^p).
\]
Then $\mathfrak F_X^{-1}$ takes this form to
$[H_{\mathbf 0}(f^\sigma)^X]$. In this formula $H_{\mathbf 0}$
is the coefficient function in the coarse variables.
\end{lemma}
\begin{proof}
The decomposition exists with dagger coefficients.
Replace $1/f$ by $f^{p-1}/f^p$, and expand $1/f^p$ against
$1/f^\sigma(\mathbf t^p)$ using the difference divisible
by $p$. The same expansion applies to the formal power in
the display. The loss from the binomial polynomials at index
$j$ is at most $v_p(j!)$, while the rational degree grows
only linearly in $j$. Original powers of $1/f$ cost only
a bounded degree multiple and integral binomial coefficients.
Group the resulting Laurent monomials by exponent classes.
Equivalently the zero class is obtained by averaging over
independent rotations of all torus variables by $p$th roots
of unity. These finite averages may be taken over a ramified
extension and the result descends.

For a nonzero class choose $i$ with $d_i\ne0$. In coarse
coordinates $\mathbf s$ put
\[
 \nabla_i=s_i\partial_{s_i}+X\,s_i\partial_{s_i} f^\sigma/f^\sigma.
\]
The primitive coefficient
\[
 \mathbf t^{\mathbf d}\left(
  d_i^{-1}\sum_{j\ge0}(-p/d_i)^j\nabla_i^j H_{\mathbf d}
                    \right)(\mathbf t^p)
\]
with the symbolic factor $(f^\sigma(\mathbf t^p))^X$
has total $i$th Euler derivative equal to the given term.
Indeed the operator to be inverted is $d_i+p\nabla_i$.
At each order in $X$, differentiation in the rational
generators increases degree by at most a constant per step
and costs no digits. The factor $p^j$ gives convergence on
a smaller strict neighborhood. Rewriting the symbolic power
relative to $f^{pX}$ uses the same dagger ratio as above.
Only the zero class survives. The pullback of the logarithmic
volume multiplies it by $p^s$, canceled by the normalization
in \eqref{ga:pull}. This proves the formula.
\end{proof}

We will first compare series in independent variables whose
constant terms in the relevant denominators are units.
Two such dagger functions agreeing in the expansion at the
origin are equal. Indeed multiply by powers of the finitely
many polynomial denominators after reducing to any fixed
precision. The tails disappear to that precision, leaving
a polynomial identity, since all denominators are units in
the Taylor ring. This argument applies after a fixed power of
$p$ clears any lower valuation bound. The equality then pulls
back to any monomial substitution for which the indicated
denominators are invertible in the dagger algebra. In particular
the monomial substitution is made on an identity of functions,
without summing a generally divergent expansion of a Laurent
polynomial at a torus point.

\subsection{Two arrangements and two classes}

Put
\[
 u=y^2z,\qquad v=z/y,\qquad w=1/(yz^2),\qquad
 H=3-u-v-w .
\]
With $\omega$ a primitive cube root of unity, let
$\gamma_i=\omega^i y+\omega^{-i}$ for $0\le i<3$. Then
\[
 H=-\frac{\prod_{i=0}^2(1+\gamma_i z)}{yz^2}.
\]
This is the factorization of
$1+(yz)^3+z^3-3yz^2$. For B use $f=H$ and for $(\delta)$ use
\[
 f=(1+x)\big(3-u-v-w(1+1/x)\big)
      =H(1+x)(x+r)/x,\qquad r=-w/H .
\]
Take the volume in the order $y,z$ and, when present, $x$.
Here and throughout this construction $N=6$. The $z$ sections
for B are zero and $a_i=-1/\gamma_i$. They have distinct
limits in $\{0\}\cup\mu_6$ at zero. Differences use
$\gamma_i-\gamma_j=(\omega^i-\omega^j)(y-\omega^{-i-j})$.
For $(\delta)$ adjoin
\[
                 a_*=\frac{3y}{1+y^3}.
\]
Indeed $r=1/\prod(1+\gamma_i z)$ and
$1-r=(3-u-v)/H$. At the finite sections $0,a_i,a_*$
the respective values of $r$ are $1,\infty,1$.
The single collision at $y=0$ is $a_*$ with zero, of slope
three. All difference and unit requirements of
Section~\ref{ga:general} follow from the above expressions and
\[
 1+y^3+3y\gamma_i=(1+\omega^{-i}y)^3 .
\]
The constant logarithms use only roots of unity, their
differences and $\log 3$. The latter is the sum of the two
logarithms of $1-\omega$ and $1-\omega^2$. All differences
remain units on the good domains at $p\ge5$.

The two required classes are
\[
                [F]=[f^X],\qquad [B_*]=[f^{X-1}].
\]
They have constant logarithmic representatives. This is immediate
for the first. For the second in B, the coefficient of
$dz/(z-a_i)$ in $(d\log z)/H$ is
\[
              \frac{y}{\prod_{j\ne i}(\gamma_i-\gamma_j)}.
\]
After wedging with $d\log y$, the base coefficient has two
distinct simple poles in $\mu_3$ and is logarithmic by partial
fractions. For $(\delta)$ first write
\[
 \frac{d_x\log x}{f}
   =\frac{d_x\log(x+r)-d_x\log(x+1)}{3-u-v},
 \qquad
 \frac{d_z\log z}{3-u-v}
   =\frac13\big(d_z\log z-d_z\log(z-a_*)\big).
\]
Using full differentials changes neither top wedge.

\subsection{Independent variables and the moment projection}

Use three independent variables $U,V,W$ in B and four
$U,V,W,L$ in $(\delta)$. Before substitution the two polynomials
are respectively
\[
      3-U-V-W,\qquad
      (1+L)(3-U-V-W(1+L)).
\]
In B substitute $(u,v,w)$ and in $(\delta)$ substitute
$(u,v,w/x,x)$. Use $a,b,c,l$ for the Euler operators in these
variables and also for their eigenvalues on monomials. The
coefficient of the latter in the power $X$ is
\begin{equation}\label{ga:coeff}
 A_X(a,b,c,l)=
 \frac{(-1)^j3^{X-j} X^{\underline j}}{a!b!c!}
 \begin{cases}
   1&\mathrm B,\\
   \binom{X+c}{l}&(\delta),
 \end{cases}
 \qquad j=a+b+c .
\end{equation}
Here $X^{\underline j}=\prod_{i=0}^{j-1}(X-i)$,
and in B the fourth variable and index are always omitted.
The factor $3^X$ is a common symbol. The torus exponents
after restriction are $2a-b-c,a+b-2c$ and the extra
$l-c$ when applicable. Their common kernel is precisely
the diagonal. Thus at integer $n$ the constant term is the
sum of \eqref{ga:coeff} at equal indices, the summand
of Section~\ref{rg:sec}. This verifies both claimed constant
terms, using $X=n$ and $X=n-1$.

The two logarithmic classes are independent. Otherwise the
constant quotient of Theorem~\ref{ga:pure} gives a nonzero
constant relation with a rational primitive over the function
field in $X$. Specialize it at large positive integers $n$.
Multiplication by $f^n$ gives an ordinary exact form. Its
iterated Laurent residue is zero since a derivative contributes
zero residue, even with additional rational poles. We obtain
a fixed relation on $u_n,u_{n-1}$. For both rows the columns
at $n=p^j,3p^j$ are independent by reduction modulo $p$,
with seed determinants $6$ and $24$, respectively. This
contradicts the relation.

In the quotient a polynomial in $a,b,c,l$ on $F$ may be
replaced by its value at $a=b=c=l=k$, where $k$ may be
represented by $a$. Indeed the ideal of this diagonal
is generated by the torus exponents. Each such factor
applies a total Euler derivative after restriction. The
same rule holds on $B_*$. In particular, putting $r_0=3,4$
for the two rows and
\[
 N_X(k)=\frac{(3k-X)(3k-X+1)(3k-X+2)}{27}
                 (k+X+1)^{r_0-3},
\]
we have
\begin{equation}\label{ga:mom}
 [k^{r_0}P(k)F]=[N_X(k)P(k+1)F]
\end{equation}
for every polynomial $P$. To verify this, compare consecutive
coefficients in \eqref{ga:coeff}, increasing all indices by
one. On the left the multiplier before restriction is $abc$
or $abcl$. On the right it is
$(j-X)(j-X+1)(j-X+2)(c+X+1)^{r_0-3}/27$,
times the monomial $UVW$ or $UVWL$ and the shifted test.
The monomial becomes one. The left side vanishes on all
missing boundary terms. This is an identity of rational
differential expressions after dividing by $F$, by the same
Taylor comparison as above. The corresponding relation
for $B_*$ uses $X-1$.

For B, coefficient division in \eqref{ga:coeff} gives
$X[B_*]=[(X-3k)F/3]$. For $(\delta)$ the contiguous
identity for any test polynomial is
\begin{equation}\label{ga:contig}
 [(X+k)P(k)B_*]=[(X-3k)P(k)F/3].
\end{equation}
Indeed before restriction the new binomial quotient is
$(X+c-l)/(X+c)$. Multiply by $X+c$ first and replace $l,c$
by $k$ only in the quotient. No inverse differential operator
is used. Put $Q(k)=(k^4-X^4)/(X+k)$ and
\[
 S(k)=\left(\frac{N_{X-1}(k)}{X+k}-Q(k)\right)\frac{X-3k}{3}.
\]
Both fractions are polynomials in $k$. Equations
\eqref{ga:mom} and \eqref{ga:contig} give $X^4[B_*]=[S(k)F]$.
Direct multiplication gives
\[
 \frac{S(k)}{X}
   = R+h_*(k^2-\rho k)-\frac{N_X(k)-k^4}{X}
\]
with the $\delta$ constants $R,h_*,\rho$ of
Section~\ref{rg:sec}. The final term has zero class by
\eqref{ga:mom}. Thus in both rows the pair $[F],[B_*]$
is exactly the projection $C_X^*$ of the original moments,
now as an identity of classes.

\subsection{Why the comparison gives the original transfer}

The comparison has so far been expressed in cohomology. Evaluating it on the two adjacent powers identifies its matrix in the coordinates of the recurrence.

\begin{theorem}\label{ga:result}
For B and $(\delta)$ all entries of the transfer at order $m$
and arbitrary height have homogeneous weight $m$ expressions
at level six and depth at most $m$.
\end{theorem}
\begin{proof}
We prove the identity
\[
 \mathfrak F_X^{-1}
  \binom{[f^{pX}]}{[f^{pX-1}]}
       =T(X)\binom{[(f^\sigma)^X]}{[(f^\sigma)^{X-1}]}.
\]
Here $f^\sigma=f$ in the original torus coordinates.
Use Lemma~\ref{ga:trace} first on a polynomial test of
the fine moment $a$. Alignment modulo $p$ requires
$a,b,c$ and $l$ when present to be equal modulo $p$,
because the determinant in the first two angular differences
is three up to sign, a unit. Write the common digit as $i$.
The digit monomial is one after substitution.
At the coarse indices $a,b,c,l$ of \eqref{ga:coeff}, the
ratio taking that coefficient to the fine one at
$pa+i,pb+i,pc+i,pl+i$ is
\begin{align*}
 W_i={}&(-1)^i3^{-3i}
 \exp\!\left((X-j)\log(3^{p-1})
       +g(X)-g(X-j)-g(a)-g(b)-g(c)\right)\\
 &\quad\cdot
 \frac{\prod_{v=0}^{3i-1}(p(X-j)-v)}
 {\prod_{v=1}^i(pa+v)(pb+v)(pc+v)}\ \mathcal B_i,\\
 \mathcal B_i={}&
 \begin{cases}
  1&\mathrm B,\\
  \displaystyle
  \exp(g(X+c)-g(l)-g(X+c-l))
      \prod_{v=1}^i \frac{p(X+c)+v}{pl+v}
                                           &(\delta).
 \end{cases}
\end{align*}
The formula follows by complete factorial blocks followed
by the $3i$ numerator factors and the three strings of
$i$ denominator factors. Even when $3i\ge p$, the factors
divisible by $p$ occur in the numerator and are retained.
In the fourth index the two offsets agree. For the coefficient
identity at fixed nonnegative indices, one can first take
all sufficiently large integral $X$, then continue after
clearing the common powers of three. The remaining factor
$3^{(p-1)X}$ is restricted analytic. Thus the identities
also hold at zeros of a falling factorial.

Replace the indices by the commuting Euler operators before
specialization. Each multiplier has valuation at least
$3D/4-O(1)$ in total degree $D$, by the balanced estimates
and geometric expansion of the unit denominators. Applied
to the coarse generating power and divided back by it,
each derivative increases rational degree by a bounded
amount with no valuation loss. Hence the resulting series
defines a dagger function. To justify the digit comparison
at the independent origin, remove the coarse generating
power in the $p$th powers of the variables on both sides.
On the fine side the aligned projection is an average over
the torus rotations acting by the indicated monomial weights
on $U,V,W,L$. The coarse power is invariant. The rotated
fine factors to the $p$th power have the same reduction as
the coarse factor in the $p$th powers, since the rotations
reduce to one. Their ratios therefore define dagger
expansions, including the common factor $3^{(p-1)X}$.
The Taylor comparison following Lemma~\ref{ga:trace} applies.
After restriction the only denominators are among the
deleted factors, so the comparison gives the normalized
Cartier trace on the required torus.

The class of the result on the coarse side is therefore the
sum of the operators $W_i P(pa+i)$ on $F$. Replace all four
indices, or the three present, by $k$ using angular
derivatives. This remains valid for the complete series.
The polynomial difference from diagonal substitution can
be divided by the linear differences one at a time by
telescoping powers, using integral coefficients except for
powers of three from the angular equations. The resulting
series retains positive linear gain in degree, hence defines
exact primitives in the dagger algebra. On the diagonal
$W_i$ is exactly $W_i^+$ of Section~\ref{rg:sec}, by
the consecutive quotient there or by the product just given.

Finally \eqref{ga:mom} reduces these operators to the same
first $r_0-1$ moments as in the proof of
Theorem~\ref{rg:result}. In B the loss at any fixed Taylor
degree $b$ in $X$ for an operator of degree $D$ is at most
$v_p((D+1)!)+O_b(\log(D+2))$ from the linear pivots.
For $(\delta)$ the constant pivots cost at most
$v_p((D+3)!)$. Both losses are absorbed by the linear
gain. On the cohomology side coefficient extraction
commutes with the convergent series by the partial-fraction
estimates of Theorem~\ref{ga:pure}. One may thus reduce
each polynomial truncation and pass to the limit. The
identification with the two rows $T(X)C_X^*$ in
Theorem~\ref{rg:result} proves the claimed identity, by
the contiguous calculation above. This step uses the
sampling pair $1,3$ in B.

Each of the two input and output pairs consists of independent
constant logarithmic classes. A constant left inverse to their
coordinate inclusion extracts the matrix entries from
$\mathfrak F_X^{-1}$. Theorem~\ref{ga:pure} gives weight $m$
in degree $m$. Products at $X,pX,\ldots,p^{h-1}X$ preserve
this grading by shuffle, proving the height and depth assertions.
\end{proof}

\section{A three-variable presentation of the epsilon row}\label{eps:sec}

The choice of an auxiliary differential equation is decisive in
this example. Taking all the central binomial coefficients at once
produces the nontrivial Gauss quotient of Section~\ref{rg:sec}.
Keeping the two central coefficients in separate variables
makes the discriminant of the middle projection a square.
The price of this simplification is a comparison of four independent
summation indices before one restricts them to a single index.

\begin{theorem}\label{eps:pure}
For $(\varepsilon)$, every $p\ge5$, every $m\ge0$ and $h\ge1$,
the entries of $[X^m]T^{(h)}(X)$ are expressible in homogeneous
weight $m$ at level four, with depth at most $m$.
\end{theorem}

\subsection{The logarithmic classes}
Let $i^2=-1$ and use the variables $x,y,z$ in that order.
Set
\[
 u=y+y^{-1},\quad v=z+z^{-1},\quad s=uv,\quad f=(1+x)(4+s(1+1/x)).
\]
For the volume use
\[
 \nu=d\log x\wedge d\log y\wedge d\log z.
\]
Expanding $f^n$ in powers of $s$ leaves only powers $a=2k$
in the constant term. The $x$-coefficient is
$4^{n-a}\binom na\binom{n+a}a$ and the other two extractions
each give $\binom{2k}k$. This is the summand of
Section~\ref{rg:sec}. Put $r=s/(4+s)$. The finite $x$ punctures
are $0,-1,-r$. The finite $z$ punctures are
\[
 0,\quad i,\quad -i,\quad i(y+i)/(y-i),\quad -i(y-i)/(y+i).
\]
Indeed the last two are the roots of $z^2+4z/u+1$.
Their product is one and their sum is $-4/u$. Their difference
is $2i(y^2-1)/(y^2+1)$. Their differences with $\pm i$ are
constants times $1/(y\mp i)$ or $y/(y\mp i)$ with the matching
signs. Thus the base $y$ has only $0,\infty,\mu_4$ as punctures.
At zero the two moving points approach $-i,i$ respectively,
with first derivatives $-2,-2$. The two collisions are separate.
All constant factors in the differences are products of roots
of unity and powers of $2$ or $1\pm i$. Their logarithms are of
level four. The reductions stay separated off the listed divisors
at every prime considered. Both $r$ and $1-r$ are units there.
For the inner projection, $r$ tends to one at $z=0$, zero
at the two constant nonzero sections, and infinity at the
two moving sections. Indeed $1-r=4/(4+s)$ has leading
coefficient $4/u$ at zero. At a simple zero of $s$ the
leading coefficient of $r$ is $s'/4$, and at a zero of
$4+s$ that of $1/r$ is $-s'/4$, with $s'=\partial_z s$.
In both cases $s'=u(1-z^{-2})$ is a unit on the section
by the listed differences. This checks the leading-unit
hypotheses of Theorem~\ref{ga:pure}.

We use the top twisted quotient and the normalized Cartier
comparison of the preceding logarithmic construction. In
particular a bracket $[G]$ means the class of the form
$G\nu$ with a symbolic factor $f^X$ included in $G$. A total
Euler derivative in any one of the three variables then
represents zero. Write $F=f^X$, $B=f^{X-1}$, and
$a=s\,d/ds$ acting only on the displayed $s$ dependence prior
to $s=uv$. In formulas on monomials $a$ also denotes its
eigenvalue. Both desired classes come from constant logarithmic
forms, since
\[
 \frac{d\log x}{f}
   =\frac14\big(d_x\log(x+r)-d_x\log(x+1)\big).
\]
After wedging with $d\log y\wedge d\log z$, the partial
differentials on the right can be replaced by full differentials.

These two classes are independent in the generic twisted quotient.
Indeed a dependence in the finite logarithmic model can be taken
over the rational function field in $X$ by linear algebra.
A rational primitive identity would specialize for all sufficiently
large integers $n$ to a relation between $u_n$ and $u_{n-1}$ with
rational-function coefficients. One may take an iterated Laurent
residue of a rational primitive, since a derivative has zero
residue even when extra divisors are present. Here is a direct
exclusion of the relation. Clear denominators, remove the
common lowest power at zero and specialize at $n=p^j,2p^j$.
The two columns have bounded inverses by the determinant $-24$
and the digit reduction of \cite{I}. The constant vector of the
relation would annihilate these two columns in the limit, a
contradiction. This also proves independence after scalar
extension. It is essential that the reduction of the logarithmic
complex uses a constant quotient, so that the final choice of
a left inverse introduces no weight corrections.

\subsection{Recovering the moment relation inside the quotient}
In this subsection we prove identities of classes, with no use
of numerical constant terms. First work modulo the $x$ derivative
alone, writing $\equiv_x$ for this equality. From
$x\partial_x F=x(X+a)F/(1+x)-aF$ one obtains
\[
 x\partial_x((1+x)F/x)=XF-x^{-1}(a+1)F,\qquad
 x\partial_x((1+x)B)=XxB-aB .
\]
The first equality and $aF=(s/4)(1+1/x)(X-a)F$ give
\[
 a^2 F\equiv_x (s/4)(X-a)(X+1+a)F.
\]
Indeed applying $a$ introduces $a+1$ behind $s$, and the
$x^{-1}(a+1)$ term can be replaced by $X$.
The second derivative identity and $(X-a)F=4X(1+x)B$ give
\begin{equation}\label{eps:shift}
 (X+a)B\equiv_x (X-a)F/4 .
\end{equation}
All these identities can be differentiated in the independent
variable $s$ before restriction. Applying the quadratic equation
twice gives
\[
 s^{-2}(a-1)^2a^2F\equiv_x
 \frac{(X-a-1)(X+a+2)(X-a)(X+a+1)}{16}F.
\]

For any such function $G$ of $s$ and $x$, total differentiation
of $(y-y^{-1})G/u$ gives
$4u^{-2}G+(1-4u^{-2})aG$. Consequently
$[u^{-2}(a-1)G]=[aG]/4$. The same calculation in $z$ uses $v$.
Use the first identity with the factor $v^{-2}$ held fixed and
then the second. This replaces $[s^{-2}(a-1)^2a^2F]$ by
$[a^4F]/16$. Including any test polynomial before this operation
and commuting it across $s^2$ gives, with $k=a/2$,
\[
 [k^4P(k)F]=[N_X(k)P(k+1)F],
\]
where
\[
 N_X(k)=\frac{(X-2k)(X-2k-1)(X+2k+1)(X+2k+2)}{16}.
\]
More explicitly, apply $P(a/2)$ to the undivided equation.
Move it across $s^2$ on the right, obtaining $P((a+2)/2)$.
Now divide by $s^2$ and apply the two derivative identities
on the left.

For clarity, the contiguous coordinate can also be checked
without a rational function of the differential operator.
Put $Q(k)=(k^4-X^4/16)/(X+2k)$, which is a polynomial, and
$P_*(k)=(N_{X-1}(k)/(X+2k)-Q(k))(X-2k)/4$.
The moment rule for $B$ and \eqref{eps:shift} give
$X^4[B]/16=[P_* F]$. Expansion gives
\[
 \frac{16P_*}{X}=
 \frac{3X^3}{4}-\frac X2+4k^2-(2X^2+2X-1)k
                      -\frac4X(N_X(k)-k^4).
\]
The final term vanishes in the quotient. This proves that
$[F],[B]$ give exactly the two rows $C_X^*$ of
Section~\ref{rg:sec}, with moments $[k^j F]$, $0\le j\le2$.
The argument is in the Laurent field in $X$, so the displayed
division by $X$ is legitimate.

\subsection{Alignment before taking the torus quotient}
Use four independent variables $U,V,Y,Z$ and expand
\[
 (1+V)^X(4+U(1+V)(1+Y)(1+Z))^X
\]
at the origin, with its factor $4^X$ treated symbolically.
The coefficient of $U^aV^bY^c Z^d$ is
\[
 H_X(a,b,c,d)=4^{X-a}\binom Xa\binom{X+a}b\binom ac\binom ad .
\]
The specialization $(U,V,Y,Z)=((xyz)^{-1},x,y^2,z^2)$
gives exactly $F$. The exponents in the three torus coordinates
are $b-a,2c-a,2d-a$. Hence the aligned digit tuples are
$(r,r,i,i)$ where $0\le i<p$ and $r$ is the least nonnegative
residue of $2i$ modulo $p$.

We record all the carries. Put
$g_-(m,n)=g(m)-g(n)-g(m-n)$ and
\[
 E(m,n;l,j)=
 e^{g_-(m,n)}
 \frac{\prod_{a'=1}^{l}(pm+a')}
      {\prod_{a'=1}^{j}(pn+a')}\,D(m-n,l-j),
\]
where $D(t,k)=1/\prod_{a'=1}^k(pt+a')$ for $k\ge0$ and
$D(t,-k)=\prod_{a'=0}^{k-1}(pt-a')$ for $k>0$.
The empty product is one. Splitting factorials gives
$\binom{pm+l}{pn+j}=\binom mn E(m,n;l,j)$ for $0\le l,j<p$
on the support. If the two indices coincide before the shift
and $j>l$, the extra factor $p(m-n)$ makes the right side zero.
Off the support the identity follows by vanishing or by
polynomial continuation in the upper parameter, as applicable.

The multiplier taking a coarse coefficient into the aligned
fine coefficient is therefore
\begin{align*}
 W_i={}&4^{-r}\exp((X-a)\log(4^{p-1}))
       E(X,a;0,r)E(X+a,b;r,r)\\
    &\hspace{15mm}\cdot E(a,c;r,i)E(a,d;r,i).
\end{align*}
All the denominators have unit constant term. Each homogeneous
piece of total degree $D$ has valuation at least
$3D/4-O(1)$ by the balanced factorial estimate, including
when $r<i$. For $2i<p$ the digit monomial specializes to one.
For $2i\ge p$ it specializes to $(yz)^p$.
This latter monomial cannot simply be deleted.

Use the normalized Cartier trace on the fine top form. A
polynomial test in the fine variable $a/2$ becomes
$P((pa+r)/2)$ on this tuple. The equality of the aligned
series gives a sum of coarse forms with this multiplier $W_i$
and with the extra monomial $yz$ when $r<i$. To justify
specialization, first divide the series identity by the
coarse factor in the $p$th powers of the variables. The left
side is a unit-ratio expansion on the complement of the
divisors in the displayed independent factors. Its digit
projection is obtained by averaging the three torus rotations
of order $p$, allowing all powers of these rotations.
The ratios with the rotated arguments have the same reduction.
On the right each Euler differentiation of the coarse factor,
after division by that factor, costs a bounded increase of
rational degree and no loss in valuation. The coefficient
bound on $W_i$ therefore gives a dagger identity. Agreement
at the origin determines it on the good domain, by injectivity
of expansion of the rational localization with the indicated
unit denominators. The identity may now be pulled back to the
torus. The normalization of the trace removes the $p$th powers
of the remaining monomials and preserves the logarithmic volume.

In the coarse term without an extra monomial, integration by
parts replaces $b,c,d$ by $a,a/2,a/2$. With the extra monomial
$yz$ the three Euler equations instead give
$b=a$, $c=d=(a-1)/2$. The change by one in the two equations
is the derivative of $yz$. Thus in the latter case write
$a=2k+1$ provisionally, with $k=(a-1)/2$. Both cases have fine
index $pk+i$ when the respective substitutions are made.
These changes also apply to the infinite multipliers.
For instance subtracting the value at $c=(a-1)/2$ from
a polynomial in $c$ yields a multiple of $2c-a+1$ by
telescoping each power. The coefficients of the quotient
are integral for odd $p$. At degree $D$ its degree is at
most $D-1$, and the same argument applies successively to
$b,d$. Acting with the corresponding operators on the
coarse power therefore yields primitives of degree
$O(D+1)$ in the localized generators, with the same lower
valuation bound $3D/4-O(1)$ as the original summand.
Their sum converges on a smaller strict neighborhood.

\subsection{Removing the last carry}
We can now account for the extra monomial without selecting
a solution of an auxiliary equation. Act on the whole equality
of classes by the average of the inversions in $y$ and $z$.
For each inversion include a minus sign acting on top forms
so that the logarithmic volume is preserved. These maps preserve
the deleted divisors, fix $f$ and commute with the coordinate
lift, hence also with its inverse comparison. The fine moment
on the left and all coarse functions of $x,s$ on the right are
fixed. Thus the sole change is to replace $yz$ by $s/4$.
This use of the average is a statement about the entire equation.
An individual monomial need not be equal to its average in
the full quotient.

When $r<i$, both factors with lower digit $i$ contain a
factor $p(a-c)$ or $p(a-d)$, respectively. Consequently
\[
 J_i(X,a)=\frac{W_i(X,a,a,(a-1)/2,(a-1)/2)}{(a+1)^2}
\]
is an overconvergent multiplier with the same linear estimate.
This division is performed by cancelling the two explicit
linear factors before any series expansion. For every polynomial
$H$ one has
\begin{align*}
 [(s/4)(a+1)^2 H(a)F]
 &= [a^2(sH(a)F/4)]\\
 &= 4[s^{-1}a^2 H(a)F]\\
 &= [(X-a)(X+1+a) H(a+1)F].
\end{align*}
In the second line use the two derivative identities in reverse
order on $sH(a)F/4$. In the last use the quadratic equation
modulo the $x$ derivative, commuting $H(a)$ past $s$.
All primitives for these three operations have degree at most
linear in the degree of $H$ in the localized generators.
Euler differentiation and multiplication by the displayed
rational functions preserve integral coefficients. Thus the
same equality holds for $H(a)=J_i(X,a)P((pa+r)/2)$ by summation.
It produces precisely $P(pk+i)$ at $k=a/2$, with multiplier
\[
 (X-2k)(X+1+2k)J_i(X,2k+1).
\]

This last multiplier is $W_i^+(X,k)$ of
Section~\ref{rg:sec}. Indeed, for integers $k\ge0$ and
$X\ge 2k+2$ one has
\[
 \frac{H_X(2k+1,2k+1,k,k)}{H_X(2k,2k,k,k)}
       =\frac{(X-2k)(X+1+2k)}{(2k+2)^2}.
\]
The fine indices on the numerator are exactly
$2(pk+i),2(pk+i),pk+i,pk+i$. Multiplication by $W_i$
takes its coefficient to the corresponding fine coefficient.
The denominator is the coarse summand. This proves equality
on a dense set of pairs in $\Z_p^2$, hence for the analytic
multipliers. In the case $2i<p$ the coarse denominator already
has the correct indices, and the same argument identifies
$W_i(X,2k,2k,k,k)$ directly with $W_i^+(X,k)$.

\begin{proof}[Completion of the proof of Theorem~\ref{eps:pure}]
We have computed the inverse normalized comparison of
Theorem~\ref{ga:pure} on each required fine moment, in the trace
convention of Lemma~\ref{ga:trace}. Its coarse moment expression
is the sum over the digits of $W_i^+(X,k)P(pk+i)$.
The reduction of a moment of index $j\ge3$ uses pivots
$2,3,\ldots,j-1$ by the displayed rule for $N_X$. It loses
at most $v_p((j-1)!)$ digits. Together with the multiplier
bound this justifies the passage to reduced infinite sums.
Equivalently one can first reduce finite truncations. The
unreduced tails tend to zero in a strict neighborhood at
every fixed order, and relative reduction is continuous
there after shrinking the neighborhood, by the estimates
in Theorem~\ref{ga:pure}.

Now apply $C^*_{pX}$ to the fine moments. The elimination of
the auxiliary column in \cite[Section~4]{I}, used in
Theorem~\ref{rg:result}, identifies the result with $T(X)C_X^*$
on the coarse moments. Both pairs consist of constant
logarithmic classes, as proved above. Since the coarse pair
is independent, a constant linear left inverse extracts the
two coefficients of each image in that pair. The apparent
Laurent divisions in the moment computation disappear in
this description. Theorem~\ref{ga:pure} gives weight $m$
at order $m$. Ordered multiplication at successive arguments
$p^jX$ proves the height assertion by shuffle.
\end{proof}
\section{A cyclotomic presentation of F on a conic}\label{fr:sec}

The Franel equation in Section~\ref{rf:sec} comes from taking
the inner sum first. We now change the order of elimination.
The key is to keep one of the two constant-term variables free.
At precisely the parameter eight in the binomial transform,
two quadratic radicals share a branch point. Their common
cover is a conic. We use the full symmetry of the original
torus only for the arithmetic comparison.

\subsection{A two-dimensional period problem on a rational curve}

Write $\operatorname{CT}$ for the coefficient of the constant
Laurent monomial in the indicated variables. Set
\[
 f=6-x-x^{-1}-y-y^{-1}-xy-(xy)^{-1},\qquad
 s=2+y+y^{-1},\quad A=8-s,\quad B=(1+y)x .
\]
Thus $f=A-B-s/B=8-(1+x)(1+y)(1+(xy)^{-1})$.
Expanding the latter product shows that
$\operatorname{CT}_{x,y}(8-f)^k=\sum_j\binom kj^3$.
Consequently $u_n=\operatorname{CT}_{x,y} f^n$ for row F.
Put
\[
 a=\frac{1-y}{1+y},\qquad b^2=1-\frac{16}s,\qquad
 D=A^2-4s=(s-4)(s-16),\qquad d=sab,\qquad z=A/d .
\]
In particular $d^2=D$ and $4a^2-b^2=3$.
Use the parameter $t=2a+b$, so
\[
 a=(t+3/t)/4,\qquad b=(t-3/t)/2,\qquad
 y=(1-a)/(1+a),\qquad s=4/(1-a^2).
\]
All calculations take place on the line with punctures
$0,\infty,\pm1,\pm3,\pm\sqrt3,\pm\sqrt{-3}$ in $t$.
These punctures are separated at every $p\ge5$ in an
unramified extension containing $\mu_{12}$.
Use the matrices of forms
\begin{equation}\label{fr:forms}
 \mathcal N=\tfrac12 d\log D\,1_2+
       \frac{dz}{z^2-1}
        \begin{pmatrix}z&-1\\1&-z\end{pmatrix},
 \qquad \Omega=\diag(1,1/d)\,d\log y.
\end{equation}
Here the italic scalar $d=sab$ is a chosen radical, and $dz$
and $d\log$ denote differentials. Both matrices are logarithmic.
Indeed $z^2-1=4s/D$, the only poles of $z$ lie over $s=4,16$,
and $d\log y=-2\,da/(1-a^2)$. At $b=0$ the differential
$da$ has a zero, and at $s=0$ the radical $d$ is a unit.

Fix the three points
\[
 o=(a,b)=(1,1),\qquad
 e=(0,\sqrt{-3}),\qquad g_*=(\sqrt3/2,0),
\]
with respective parameters $y,a,b$. Write $\varphi$ for
unramified Frobenius on the constants and put $i'=\varphi(i)$
for $i=e,g_*$, retaining these parameter conventions.
Denote residues of the two matrices by $N_i,\Omega_i$.
For $i=e,g_*,e',g_*'$ we have $N_i=\diag(0,2)$ by the
simple pole of $z$. At $o$ one has $z=-1+O(y)$ and
$z^2-1$ has a simple zero, so
\[
 N_o=\tfrac12\begin{pmatrix}-1&1\\-1&-3\end{pmatrix},
 \quad \Omega_o=\diag(1,0),\qquad
 \Omega_e=\diag(0,-1/(2\sqrt{-3})),\qquad \Omega_{g_*}=0.
\]

Let $\Phi_{X,i}$ be the fundamental matrix for
$dY=X\mathcal N Y$ with tangential constant $1_2$ at $i$.
Write $U_{j,i}(X)$ for its tangential value at $j$.
Set $e_2=(0,1)^{\mathsf t}$, $Z_{X,i}=\Phi_{X,i}e_2$ and
define the columns
\begin{align}
 K_i(X)={}&\Omega_o N_o^{-1}U_{o,i}(X)e_2
             -\tfrac12\Omega_i e_2
          +X\int_o^i\Omega Z_{X,i}.\label{fr:period}
\end{align}
The integral uses ordinary tangential constants.
Let $K=(K_e\ K_{g_*})$ and $K'=(K_{e'}\ K_{g_*'})$,
where the prime labels endpoints, and put
\[
 r(X)=\frac{U_{e,g_*}(pX)_{22}}{U_{e',g_*'}(X)_{22}},\qquad
 L(X)=K(pX)\diag(r(X),1)K'(X)^{-1}.
\]
Both transports in the ratio start with identity. Also
\[
 K(0)=\begin{pmatrix}-1/2&-1/2\\1/(4\sqrt{-3})&0\end{pmatrix},
 \qquad K'(0)=\varphi(K(0)).
\]

\begin{theorem}\label{fr:pure}
For F and every $p\ge5$, the transfer in the original two
coordinates is
\begin{equation}\label{fr:ans}
 T(X)=
 \left(\frac{\chi\exp(X\log(72^{p-1}))}{\det L(X)}\right)^{1/2}
 L(X)
\end{equation}
with square root of constant term one.
Its coefficient of degree $m$ is a finite expression in
level-twelve Coleman words of weight $m$ and depth at most $m$.
The same holds for each finite tower height.
\end{theorem}

We give the proof in stages. The letter assertion already follows
formally from the displayed answer. Indeed
$w=(t-\sqrt{-3})/(t+\sqrt{-3})$ sends the two nonreal punctures
to zero and infinity. The others map to $1,-1$, primitive
fourth roots and roots of order three or six, as seen by
substitution. Tangent multipliers have logarithms in the span
of $\log 2,\log 3$. For instance one can compute them by
differentiating $a,b,y,w$ at the three specified points,
using $1/w$ in place of $w$ at its pole. More explicitly,
the derivatives $dw/dy$ at $o$, $dw/da$ at $e$ and
$dw/db$ at $g_*$ are
$-24\sqrt{-3}/(3+\sqrt{-3})^2$, $1/\sqrt{-3}$ and
$1/\sqrt3$ respectively. At the conjugate of $e$ use $1/w$
and at the other point above $b=0$ use the opposite sign.
These factors have the stated logarithms.
Both logarithms are level-twelve words of length one.
Transports between nonzero roots can be split at zero and
rescaled. For an endpoint at infinity first invert the
coordinate, splitting at one if both zero and infinity occur.
All these operations preserve homogeneous length, with an
exponential in the residue times the logarithm for a change
of tangent. Successive integration of \eqref{fr:forms} thus
gives homogeneous length $m$ at degree $m$ in \eqref{fr:period}.
Inversion and square roots with fixed nonzero constant terms
preserve the same rule by formal multiplication and shuffle.
The height product also preserves it.

\subsection{An integral that annihilates derivatives}

We use the endpoint operation of \cite[Section~3]{VIII}, and
state the details relevant to this curve. For rational or
overconvergent rows of forms against $Z_{X,i}$ define
$\mathcal I_i$ by integrating from $o$ to $i$, choosing at
each end the local primitive with the same exponent as the
integrand. More precisely, in the parameter $q$ at either end,
write a local differential as a sum of terms
\[
 q^{cX}q^n P_n(\log q)\,d\log q,\qquad n\in\mathbb Z.
\]
Here $c=-1$ at $o$, since $(N_o+1_2)^2=0$, and $c=2$
at $i$, since the starting column is $e_2$. The polynomial
has degree at most one, allowing Laurent series in $X$ bounded
below. Replace $P_n$ by
$(n+cX+\partial_{\log q})^{-1}P_n$ and remove $d\log q$.
This inverse exists even for $n=0$ over the Laurent field and
loses at most two powers of $X$. For $n\ne0$ the loss at fixed
degree is bounded by a power of the ordinary size of $n$ in
norm, so all series converge on smaller annuli.
Choose the global primitive agreeing with the prescribed one
at $o$ and take its difference from the prescribed primitive
at $i$. This difference is constant. The operation kills the
differential of every overconvergent row times the column, by
uniqueness of the local primitive. For logarithmic forms the
constant terms of the local primitives are obtained by applying
$(XN_o)^{-1}$ and $(2X)^{-1}$ to the corresponding constant
columns, then multiplying by the residues. Consequently
\begin{equation}\label{fr:ip}
 X\mathcal I_i(\Omega Z_{X,i})=K_i(X).
\end{equation}
This prescription also works after a Frobenius pullback with
$q'\mapsto q^p$ times a unit congruent to one on an outer
annulus. Both exponents then acquire a factor $p$. Pullback
of a primitive has the required local type at both ends,
so change of variables holds exactly.

For later continuity, a rational row of forms of degree $D_1$
in the integral generators $t,(t-\alpha)^{-1}$ of this
punctured line can first be reduced to simple poles and an
exact ordinary differential. Partial fractions cost no digits
because the punctures are separated. Taking a rational primitive
of the higher poles and polynomial part loses at most
$\lfloor\log_p(D_1+1)\rfloor$ digits. Moving its derivative
onto the column introduces a factor $X$ and increases the
rational degree by at most a constant. Iterate this process
up to two degrees beyond the degree sought, using the Laurent
lower bound on the row. The remaining simple poles are
evaluated as in \eqref{fr:ip}. This proves that $\mathcal I_i$
commutes with series of such rows of linearly growing degree
and positive linear valuation gain at each fixed order.

\subsection{Eliminating the first variable}

We first treat $x$ as the only integration variable.
Use a bracket $[P]_X$ which is a row acting on a solution
$(h_X,d h_{X-1})^{\mathsf t}$ of \eqref{fr:forms}. In this
notation $d h_{X-1}$ means the product of the radical and
a scalar, never a derivative. Define $[f^j]_X=h_{X+j}$ for
every integer $j$ using
\begin{equation}\label{fr:shift}
 (v+1)h_{v+1}=(2v+1)A h_v-vD h_{v-1},\qquad v=X+j .
\end{equation}
In expressions with subscripts, $v$ is just a running
index. Set $Q=B-s/B$. Since
$Q^2=(A-f)^2-4s$, every Laurent polynomial in $x$ with
powers of $f^{-1}$ allowed is a sum of a Laurent polynomial
in $f$ and $Q$ times one, over the rational functions in $y$.
The bracket kills the second part. These rules implement
integration of $P f^X\,d\log x$ with the factor $f^X$
understood formally. Indeed $x\partial_x f=-Q$ and
$x\partial_x Q=A-f$, so differentiation of $f^{v}$ and
$Q f^{v}$ after removal of $f^X$ gives exactly the odd
vanishing and \eqref{fr:shift}. In particular the bracket
annihilates all such twisted derivatives.

Write $\delta$ for exterior differentiation in $y$.
The bracket commutes with differentiation in the weighted
sense
\[
 \delta[P]_X=[\delta P+XP\,\delta f/f]_X.
\]
Here the right side uses fixed $x$. One may equally hold $B$
fixed, as the difference is a twisted $x$ derivative.
Indeed, with $\nu=\delta s/s$ and $\beta=\delta A-A\nu/2$,
one has $\delta f=\beta+f\nu/2+Q\nu/2$ at fixed $B$.
Thus the assertion for powers is
\[
 \delta h_v=v(\nu h_v/2+\beta h_{v-1}).
\]
At $v=X,X-1$ this is \eqref{fr:forms} by
$z=A/d$, $D=A^2-4s$ and \eqref{fr:shift} at $v=X-1$.
For general $v$, differentiating \eqref{fr:shift} and using
$\delta D=2A\beta+D\nu$ gives the same formula successively
in either direction. For the odd part, $Q f^v$ is itself
an $x$ derivative of $-f^{v+1}/(v+1)$, and the derivatives
commute at fixed $x$. This proves the assertion.

In particular the double bracket
\[
 \langle P\rangle_{X,i}=\mathcal I_i([P]_X\,d\log y)
\]
acting on $Z_{X,i}$ annihilates twisted total derivatives
in either variable. Its two values at $1,f^{-1}$ form
the column $K_i(X)/X$. Coefficients here may be rational
in $y$ with poles above the specified punctures. The use
of $d\log y$ for the bracket accounts for the ordinary
torus volume form.

\subsection{Symmetric reduction on the torus}\label{fr:reduce}

Let $x_1=x,x_2=y,x_3=(xy)^{-1}$, and put
\[
 S=x_1+x_2+x_3,\quad R=x_1^{-1}+x_2^{-1}+x_3^{-1},
 \quad V=S-R,\quad r_*=V^2,\quad f=6-S-R.
\]
We will only reduce polynomials invariant under permutations of
the $x_j$ and simultaneous inversion. Their ring over
$\Zp$ is $\Zp[f,r_*]$ since the variables have product one
and inversion interchanges $S,R$. More explicitly, the orbit
sum of a monomial with exponents of spread $l$ (maximum minus
minimum) can be reduced in $S,R$ in degree at most $l$.
Subtract the minimum exponent and sort the remaining exponents
as $(l,k,0)$. In $S^{l-k}R^k$, using $R=\sum_{i<j}x_ix_j$,
the top orbit is exactly this orbit with coefficient one per
monomial. Every other orbit has smaller spread, since attaining
both $l$ and zero forces those choices of the indices.
Induction followed by the linear substitution to $f,V$ gives
weighted degree at most $l$, giving $r_*$ weight two.

Write $[\,\cdot\,]$ in this subsection for either the double
bracket or actual constant terms with the common weight $f^X$.
The latter interpretation is restricted to integral exponents
where all the powers used are nonnegative. Put
\[
 H_v=[f^{v-X}],\qquad J_v=[r_* f^{v-X}],\qquad
 \Delta=r_*^2+(-2f^2+72f-432)r_*+f^3(f-8).
\]
Here $\Delta$ is sixteen times the discriminant of
$z_0^3-Sz_0^2+Rz_0-1$. Direct differentiation of $S,R$
shows that the torus form $d\log x\wedge d\log y$ is proportional
to $df\wedge dV/\sqrt{\Delta}$ on the complement of the
discriminant. The choice of the nonzero constant is immaterial.

For a vector field $P\partial_f+VQ_0\partial_V$ satisfying
$P\Delta_f+VQ_0\Delta_V=R_0\Delta$, the divergence against
this volume is $P_f+Q_0+V(Q_0)_V-R_0/2$. The ordinary formula
for the divergence of a weighted vector field therefore gives
\begin{equation}\label{fr:div}
 [f^{v-X}\{(v+1)P+f(P_f+Q_0+V(Q_0)_V-R_0/2)\}]=0 .
\end{equation}
Here $P,Q_0,R_0$ are polynomials in $f,V$. We explain
why no new poles are being introduced. Away from repeated
roots the change of coordinates is nonsingular. Near a generic
double root use the difference of the two roots and their sum
as local coordinates on the torus. The quotient coordinates
are the sum and the square of the difference, up to a locally
invertible change, since the third root is distinct and the
product is one. Tangency says that the derivative of this square
is divisible by the square, so its lift is regular also in the
difference coordinate. The lifted rational vector field thus
has no divisorial pole. A reduced denominator in the Laurent
polynomial ring would define such a pole, proving that both
components are Laurent polynomials. This justifies using the
two twisted derivative identities, including with an additional
power of $f$.

For $q\ge2$, the field $\Delta V^{2q-3}\partial_V$ is tangent.
Its divergence is
\[
 (2q-3)V^{2q-4}\Delta+\tfrac12 V^{2q-3}\Delta_V .
\]
The pivot on $r_*^q$ is $2q-1$, and all other terms have
weighted degree at most $2q$. Repetition reduces to $H_v,J_v$
and their upward shifts. Two further tangent fields are given
by the following triples, as one checks by differentiation.
\[
 \begin{array}{c|cc}
 P&Q_0&R_0\\\hline
 3f^2-24f+r_*&4(f-9)&12(f-6)\\
 4r_*(f-9)& f^2+3r_*&12r_*
 \end{array}
\]
In \eqref{fr:div} they give
\begin{align*}
 (v+1)J_v+(3v+7)H_{v+2}-24(v+2)H_{v+1}&=0,\\
 H_{v+3}+(4v+11)J_{v+1}-36(v+1)J_v&=0 .
\end{align*}
Eliminate $J_{v+1},J_v$ and multiply by $-(v+2)/12$.
The result is exactly
\begin{equation}\label{fr:Frec}
 (v+3)^2 H_{v+3}
 =(17(v+2)(v+3)+6)H_{v+2}-72(v+2)^2 H_{v+1}.
\end{equation}
Hence a symmetric insertion of the form $P f^{-l}$,
with $P$ of weighted degree at most $l$, reduces to the
two coordinates $H_X,H_{X-1}$. In fact the formula for $J_v$
is needed only for $v\le X-2$ in the sense of integer shifts,
and the recurrence need only run down from $H_X,H_{X-1}$.
The two field identities on integer constant terms used for
a backward step to $H_j$ with $j\ge1$ have $v=j-1$ and
$v=j$. Thus no negative power is used when the upper integer
argument is larger than $l+1$.

We record a precision estimate for this reduction. For
integral input coefficients the reduction of the powers of
$r_*$ loses at most $v_p(l!)$ digits, since each odd pivot
is encountered at most once on a descending path. Eliminating
the last $J_v$ uses at most one divisor $X-i$ with
$1\le i\le l$. The backward recurrence uses a subproduct
of $(X-i)^2$ with $1\le i\le l$, times units. The numerators
before expanding these factors are integral polynomials.
Thus the loss at fixed Taylor order $k$ at zero is bounded by
\begin{equation}\label{fr:loss}
 3v_p(l!)+(k+1)\log_p(l+1).
\end{equation}
Indeed each additional degree in the expansion of any inverse
factor costs at most $\log_p(l+1)$ digits in total per degree.
This is the estimate that permits comparison even at five.

\subsection{The arithmetic Cartier matrix}

Let $\mathscr C_x$ denote extraction of powers divisible by
$p$ in $x$, dividing these exponents by $p$. Use
$\mathscr C_{x,y}$ for the analogous simultaneous operation.
Write
\[
 f^\varphi=f(x^p,y^p),\quad E=f^p-f^\varphi,\quad
 P_{l,j}=\mathscr C_{x,y}(f^{(p-1)l}E^j),\qquad l=0,1 .
\]
The polynomial $E$ is in $p\Zp[x^{\pm1},y^{\pm1}]$.
The extraction is equivariant under the permutation and
inversion group, since the action is by integral invertible
maps of the exponent lattice. Each $P_{l,j}$ has coefficients
divisible by $p^j$ and weighted degree at most $j+l$. Indeed
the spread is subadditive and falls by a factor of $p$
under extraction. In particular all terms of the two sums
\begin{equation}\label{fr:cart}
 \sum_{j\ge0}\binom{X-l}j
       \langle P_{l,j} f^{-j-l}\rangle_{X,i},
              \qquad l=0,1 ,
\end{equation}
admit the preceding reduction. Denote the matrix of the
two reduced rows by $B_*(X)$.

\begin{lemma}\label{fr:Cart}
The matrix $B_*(X)$ is well defined coefficientwise in $X$
and equals $T(X)$.
\end{lemma}
\begin{proof}
The Taylor coefficients through degree $k$ of
$\binom{X-l}j$ lose at most $k\log_p(j+1)$ digits.
For $l=1$ expand $(-1)^j\prod_{i=1}^j(1-X/i)$.
For $l=0$ and $j>0$ use $X/j$ times the corresponding
product through $j-1$, up to sign. By \eqref{fr:loss} the
total valuation is thus at least
$j-3v_p((j+1)!)-O_k(\log(j+2))$. This tends to infinity
linearly since $p\ge5$.

For integral $X=n>0$ expand
\[
 f^{pn-l}=f^{(p-1)l}
       \sum_{j=0}^{n-l}\binom{n-l}j E^j(f^\varphi)^{n-l-j}.
\]
Taking constant terms gives \eqref{fr:cart} with the ordinary
constant-term functional and no infinite summation. In
particular the output column is $(u_{pn},u_{pn-1})^{\mathsf t}$.
We justify the limiting comparison as the sampling indices
grow. Put $n=c p^k$, $c=1,2$, and retain
$j\le\lfloor p^{k/2}\rfloor$. For all large $k$, the retained
reductions are identities of actual moments. The discarded
integer terms have valuation at least $\lfloor p^{k/2}\rfloor$
by the divisibility of $E$. Discarded formal coefficients of
each fixed degree have a positive linear bound in the cutoff.
In the retained terms expand every inverse at zero. For
truncation through degree $m$ the remainder at $X=n$ has
valuation at least
\[
 (m+1)k+j-3v_p((j+1)!)-O_m(\log_p(j+2)).
\]
Indeed each additional inverse degree costs at most
$\log_p(j+2)$ before evaluation and gains $k$ on evaluation.
The same estimate applies to the binomial products above,
using the sum of the degrees in the two expansions. Thus
the total error has valuation at least $(m+1)k-O_m(1)$.

Subtract the Taylor truncation of $T$ through degree $m$,
which has the same asymptotic property by analyticity.
If $m$ is the first differing degree, division by $n^m$
shows that its coefficient in the difference sends the
two sampled columns to vectors tending to zero. Their
determinants at seeds $1,2$ start at $-6$ and remain units
by \cite[Section~6]{I}. The inverses are bounded, giving
a contradiction. This proves the lemma.
\end{proof}

\subsection{Frobenius in the partially integrated variable}

The preceding arithmetic calculation used both variables.
We now use the same expansion in $x$ alone. Put $Y=y^p$.
The lift $\phi$ on the conic uses $Y$ in place of $y$ and
\[
 b'=b^p\left(\frac{1-16/s(Y)}{b^{2p}}\right)^{1/2},
\]
choosing the square root near one. Here $s(Y)=2+Y+1/Y$.
The quotient reduces to one away from the punctures, so
this formula is overconvergent on a strict neighborhood.
The lift sends the residue discs of $o,e,g_*$ into the
respective target discs on their outer annuli. There the
chosen local parameter pulls back to its $p$th power times
a unit congruent to one. This follows at $o$ from $Y=y^p$,
at $e$ from the formula for $a$, and at $g_*$ from the
displayed square root.

Given a solution column at the source variable $Y$ with
parameter $X$, define the image functional on a Laurent
polynomial $P$ in $x$ by
\begin{equation}\label{fr:inner}
 [P f^{-l}]^\#=
 \sum_{j\ge0}\binom{X-l}j
 \left[\mathscr C_x(P f^{(p-1)l} E^j)
                 f(x,Y)^{-j-l}\right]_{X,Y},\qquad l\ge0.
\end{equation}
The new subscript $Y$ indicates that the bracket is taken in
the coarse $x$ variable, at the pulled-back source state. All
occurrences of $y$ in the polynomial inside $\mathscr C_x$
remain unchanged. Coefficients of $P$ may also depend on the
cover variable. Define $M(X)$ to be the matrix sending the
source state to $([1]^\#,d[f^{-1}]^\#)^{\mathsf t}$, with
$d=sab$ at the target variable $y$.

\begin{lemma}\label{fr:mlift}
The matrix $M$ is overconvergent coefficientwise and horizontal
from $\phi^*(X\mathcal N)$ to $pX\mathcal N$.
\end{lemma}
\begin{proof}
First check convergence. After $\mathscr C_x$ the powers of
$x$ have absolute value at most $j+O(1)$. Expressing $x$
and $x^{-1}$ using $(A-f\pm Q)/2$ and the factors $1+Y$,
$1+1/Y$ gives, after removing the odd part, polynomials in
$f$ of degree at most $j+O(1)$. Their rational coefficients
are integral in the good-domain norm and have degree $O(j+1)$
in the rational generators, besides the factor $p^j$ coming
from $E^j$. Consequently \eqref{fr:shift} runs down to at
worst $h_{X-j-l}$ and up only a fixed number of steps.
On the downward path to $h_{X-k}$, $k\ge2$, the successive
divisors are $D(X-i)$ for $1\le i\le k-1$, where the notation
means the product of $D$ and $X-i$. They cost at most
$v_p((j+l)!)+O_m(\log(j+2))$ digits at fixed degree $m$.
The binomial coefficients in \eqref{fr:inner} have at worst
the additional loss $v_p(j!)$. All rational degrees grow at
most linearly. Thus a positive linear valuation gain remains.

For precision about the good-domain norm, cut out the open
residue discs of the listed punctures and bound each integral
rational generator and its required inverse by $p^\epsilon$
on a slightly larger domain. The inverse generators pulled back
by $\phi$ satisfy the same bounds with $C\epsilon$ in place
of $\epsilon$, with fixed $C$, since the leading denominators
are powers modulo $p$ and the corrections are geometric
series. The square root obeys the same estimate.
Choosing $\epsilon>0$ sufficiently small absorbs the linear
degree increase. This proves the stated overconvergence.
The same proof works with fixed additional factors in $P$,
or a fixed number of derivatives.

We verify the differential identities underlying the bracket.
Before extraction the weighted expression in \eqref{fr:inner}
is precisely
\[
 P f^{(p-1)l}(f^\varphi)^{X-l}
             (1+E/f^\varphi)^{X-l}.
\]
The power $(f^\varphi)^X$ here is a formal symbol for the
source weight. Multiplication by $f^p=f^\varphi+E$ shows
that the prescription is unchanged on replacing $(P,l)$
by $(Pf,l+1)$. Termwise differentiation of the binomial
series is valid by the estimates above. Its logarithmic
derivative in the weight factor, including $f^{(p-1)l}$,
is $(pX-l)\,df/f$, since $d(f^\varphi+E)=d(f^p)$.
Extraction intertwines $x\partial_x$ with $p$ times the
coarse logarithmic derivative, by checking monomials.
The source weight has the same property because it depends
on $x^p$. Thus the functional kills all twisted $x$ derivatives
at parameter $pX$. Differentiation in $y$ commutes with the
extraction, including the source argument $Y=y^p$ by the chain
rule. The weighted differentiation identity of the source
bracket now shows that the image satisfies the analogous
identity at parameter $pX$. Applying the derivation of
\eqref{fr:shift} and \eqref{fr:forms} to the two image
coordinates gives precisely the required horizontality.
\end{proof}

\subsection{Comparing the two projections}

Near $i=e,g_*$ write $\Phi_{X,i}=H_{X,i}q^{XN_i}$ with
$H_{X,i}(0)=1_2$. On the corresponding annulus at the target
write $\phi^*q'=q^p u$ with $u$ as above. The matrix
\[
 H_{pX,i}^{-1} M(X)\,\phi^*H_{X,i'}\,
               \exp(XN_i\log u)
\]
has logarithm-free Laurent coefficients in $q$ and satisfies
$q\partial_q A_*=pX[N_i,A_*]$ by horizontality.
Its coefficients at nonzero powers vanish, by invertibility of
$n-pX\operatorname{ad}N_i$ for $n\ne0$. Its constant term
commutes with $\diag(0,2)$ and is therefore diagonal.
Call this matrix $D_i(X)$, and write $\alpha_i$ for its
second diagonal entry. It follows first locally and then by
Coleman continuation that
\begin{equation}\label{fr:m}
 M(X)\,\phi^*\Phi_{X,i'}=\Phi_{pX,i} D_i(X).
\end{equation}
No division by any period has occurred in this step.

Apply $\mathcal I_i$ to the two projected rows of
\eqref{fr:m} on the column $e_2$, with the radical removed
from the second row by $\Omega$. The right side is
$\alpha_i K_i(pX)/(pX)$. For the left side expand
\eqref{fr:inner} at $P=1$, $l=0,1$, and collect powers of
$y$ in the extracted polynomial by their residues modulo $p$.
Each term is a form
\[
 y^r\,C(Y)\,Z_{X,i'}(\phi(t))\,d\log y,\qquad
 0\le r<p ,
\]
where $C$ is a row on the source conic, including its radical
if needed. The terms for $r\ne0$ are exact. Indeed put
$\mathcal N=N(Y)\,d\log Y$ on the source and define
$\nabla C=Y\partial_Y C+X C N(Y)$. A primitive is
$y^r H(Y) Z_{X,i'}(\phi(t))$ with
\[
 H=\frac1r\sum_{k\ge0}(-p/r)^k\nabla^k C .
\]
Differentiation gives $(r+p\nabla)H=C$. In the conic
coordinate, $Y\partial_Y$ is a rational derivation with
poles only at punctures. This follows by differentiating
$b^2=1-16/s$ and $a=(1-Y)/(1+Y)$. Its coefficients and
those of $N(Y)$ are integral in the good-domain norm.
At each step rational degree increases by a bounded constant,
so the factor $p^k$ gives convergence on a sufficiently
small strict neighborhood. The primitive has the prescribed
local exponent at both ends. The integration operation
therefore kills this term. All manipulations with the
overconvergent sums are valid coefficientwise by the
continuity estimate following \eqref{fr:ip}.

The $r=0$ part extracts precisely $\mathscr C_{x,y}$.
Since $d\log y=p^{-1}d\log Y$, change of variables gives
$1/p$ times the two expressions in \eqref{fr:cart} for $i'$.
By Lemma~\ref{fr:Cart} the integrated equality reads
\[
 \alpha_i(X)K_i(pX)=T(X)K_{i'}(X).
\]
The first components at $X=0$ give $\alpha_i(0)=1$.
The second components also recover the sign
$\chi=(\frac{-3}{p})$. Finally compare \eqref{fr:m}
at the two starting points. The normalized transports obey
\[
 D_e(X) U_{e',g_*'}(X)=U_{e,g_*}(pX)D_{g_*}(X).
\]
The $(2,2)$ entry gives
$\alpha_e/\alpha_{g_*}=r(X)$. Thus $T(X)=\alpha_{g_*}L(X)$.
The determinant formula in Section~\ref{pre:sec} and the
constant term one determine $\alpha_{g_*}$ uniquely by
\eqref{fr:ans}. This completes the proof of
Theorem~\ref{fr:pure}. The obstruction for the earlier
rank-three presentation concerns that full presentation and
does not apply to the two-variable computation on this conic.

\section{All heights, arbitrary digits and recovery from scalar data}
\label{height:sec}
We can now reverse the direction of the calculation. Up to this
point a period formula has supplied the entries of a matrix. A
single observed state gives only the action of that matrix on
one vector. Choosing two suitable seeds recovers the missing
direction, but the two evaluations also occur at different
indices. We first determine how each homogeneous degree varies
with the height. We then use the valuations of the two sets of
indices to separate degrees at a fixed height difference.

\subsection{Dependence on the height}

Let $D_0=T_0=\diag(1,\chi)$, write $d_1=1,d_2=\chi$, and let
$E_{ii}$ denote the elementary diagonal matrix with a single
one at $i$. We use the following formal version of the analytic
reduction in \cite{I}. The point here is to track period expressions
and their lengths.

\begin{theorem}\label{height:main}
For every admissible pair there is a unique
$P(X)=1_2+\sum_{n\ge1}P_n X^n$ such that
\[
 T(X)P(X)=P(pX)D_0.
\]
Set $Q(X)=P(X)^{-1}$ and write $Q_i=[X^i]Q(X)$ within this
section. For every $m,h\ge0$,
\begin{equation}\label{height:finite}
 [X^m]T^{(h)}(X)=
 \sum_{j=0}^m p^{hj}
  \big(P_jE_{11}Q_{m-j}+\chi^h P_jE_{22}Q_{m-j}\big).
\end{equation}
The coefficients on the right are computable from the preceding
period formulas through order $m$ alone. For a given row the
ordinary weight or filtration bound in degree $m$ is unchanged.
For the four alternative relative descriptions and any fixed height $h\ge1$, the
bounds on the number of successive relative integrations are
$m+2$ for B and F and $m+5$ for $(\delta),(\varepsilon)$, using
the pullback by $t\mapsto t^{p^h}$. If one uses only the original
pullback by $t\mapsto t^p$, products of total relative length
at most $3m$ and $6m$, respectively, suffice in positive degree.
\end{theorem}
\begin{proof}
Put $P_0=Q_0=1_2$. Comparison gives
\[
 (P_n)_{ik}=
 \frac{\big(\sum_{a=1}^nT_aP_{n-a}\big)_{ik}}{p^nd_k-d_i},
 \qquad Q_n=-\sum_{a=1}^n P_a Q_{n-a}.
\]
All denominators are units, also for $\chi=-1$. These equations
give existence and uniqueness and require no new scalar series.
Multiplication at successive arguments yields
$T^{(h)}(X)=P(p^hX)D_0^h Q(X)$, proving \eqref{height:finite}.
Every positive-degree product has factors of positive degrees
adding to $m$, with at most $m$ such factors. Shuffle preserves
their total weight and the upper bound on depth. A bound $a+c$
on length at positive degree $a$ gives $(1+c)m$ after taking
products. The earlier bounds with $c=2,5$ give the last assertion
when each relative operator is kept fixed.

For the sharper bound use the composition argument at the end of
the proof of Theorem~\ref{rg:result}. In F the maps
$B_X$ and $C_X^*$ identify the \emph{whole} space of analytic
germs at one with two coordinates. Thus the intermediate analytic
output is exactly the germ selected at the next step.
The product
\[
 \mathscr D(p^{h-1}X,t)\mathscr D(p^{h-2}X,t^p)
            \cdots\mathscr D(X,t^{p^{h-1}})
\]
is dagger coefficientwise for each finite $h$. Differentiate it.
The two terms at each internal boundary cancel by the chain rule.
This gives \eqref{rel:matrix} with $p$ replaced by $p^h$ and
origin $C(p^{h-1}X)\cdots C(X)$. The local proof for the
normalized primitive still applies because the two nilpotent
operators still commute. The only loss in F is the one division
by $p^h X$ in $C_{p^hX}^*$, proving the remaining bound.
\end{proof}

There is also an elementary relation in the height variable.
If $\shift$ advances $h$ by one, then
\[
 \prod_{\lambda\in\{p^j,\chi p^j:\,0\le j\le m\}}
     (\shift-\lambda)\,[X^m]T^{(h)}=0
\]
with duplicate factors omitted. This follows by applying one
factor to each geometric sequence in \eqref{height:finite}.
It gives an upper bound on recurrence order. Minimality is a separate question.

\subsection{Original states and finite precision}
This is where the period formulas return to the initial digit
question. We must undo any balancing of the second coordinate
and allow the appended digits to be nonzero. The shift identity
also keeps track of both endpoints of the interval. The constant
and linear coefficients of the shifted first column are the ones relevant to
the holomorphic solution and its logarithmic correction.

In a Cooper row the transfer on the unbalanced adjacent pair is
$G(p^hX)^{-1}T^{(h)}(X)G(X)$. For $Y=p^h$ and
$T^{(h)}=(t_{ij})$ it is explicitly
\[
 \begin{pmatrix}
 t_{11}& (1-\kappa X)t_{12}/X\\[2pt]
 YX t_{21}/(1-\kappa YX)&Y(1-\kappa X)t_{22}/(1-\kappa YX)
 \end{pmatrix}.
\]
The zero of $t_{12}$ removes the apparent pole at zero. Thus
order $m$ in the raw coordinates requires at most order $m+1$
in the balanced calculation. In particular a pure weight assertion
for a balanced row must be read in those coordinates. The
lower right constant in the raw pair is $Y\chi^h$.

Write $K^{[s]}(x)=K(x+s-1)\cdots K(x)$ with identity at $s=0$.
Iterate \eqref{pre:shift} over $n$ consecutive indices, then
over $h$ levels, to obtain
\[
 K^{[p^hn]}(p^h x)T^{(h)}(x)
       =T^{(h)}(x+n)K^{[n]}(x).
\]
In fact the $p$ consecutive factors at the next scale for each
index concatenate in decreasing order. At a further scale the
same calculation starts at $px$ with $pn$ indices.
For $0\le d<p^h$ and $n\ge1$ the appended digits give
\[
 X(p^hn+d)=K^{[d]}(p^hn)T^{(h)}(n)X(n).
\]
If a translated argument is used, infinitely many original
weights may contribute to a single coefficient. The following
bound controls that distinction.

\begin{proposition}\label{height:bound}
For every admissible pair and $m,h\ge0$,
\[
 v_p([X^m]T^{(h)})\ge m/40-20100.
\]
For $\mathrm A,\mathrm C,\mathrm E,(\gamma),(\alpha),(\delta),
(\varepsilon),(\zeta)$ one can use $3m/4$. The latter bound
also holds for B, F and D, including D at five.
\end{proposition}
\begin{proof}
\cite{I}, Sections 4--8, gives the one-level estimate
$v_p(T_j)\ge j/40-200$. In the listed stronger cases the bound
is at least $3j/4$, using reflection to recover the lower row
from the upper row where necessary. Indeed the exponential
has degree-$a$ valuation at least $a-v_p(a!)$, and $c$ is a
unit. For D at five, Theorems on the projective poles and cubic
moments in \cite[Section 10]{VII} give integrality in $z$
below order five and valuation at least $-1$ thereafter.
Replacing $z$ by $5X$ gives at least $j-1\ge3j/4$ for
$j\ge5$, and at least $j$ below. This sharpening uses only
the local recurrence argument of \cite{VII}.
For the fifths row at $p\ge7$ one has $j/3-50$.
At scale $p^i$ a positive index $j$ contributes at least
$j/40-200+ij\ge j/40-\max(200-i,0)$.
Index zero costs nothing. The total deficit is at most
$\sum_{i=0}^{199}(200-i)=20100$, independent of height.
In the stronger cases use additivity of the degree without
any deficit.
\end{proof}

In particular for a final precision $p^b$ and a subsequent
rational multiplication with loss at most $e'$ digits, one
can discard orders $m\ge40(b+e'+20100)$ under the general
bound, or $m\ge4(b+e')/3$ under the stronger bound.
These conservative estimates concern assembled coefficients.
One may take $e'=e\sum_{i=1}^d v_p(p^hn+i)$ for the rational
step product, by the explicit entries of $K$. Integral translations
preserve the tail estimates by the binomial theorem. The large
constant in the general estimate is a sufficient bound only.

\subsection{A formula using two subsequences of adjacent coefficients}

We now reverse the comparison without introducing a basis of
periods. Fix $h\ge1$, and write $J_m^{(h)}=[X^m]T^{(h)}(X)$.
Take $a_1=1$ and $a_2=2$ except for B and $(\delta)$, where $a_2=3$.
For $i=1,2$ put $n_i=p^k a_i$, $v_i=X(n_i)$, $w_i=X(p^h n_i)$,
and $B_k=(v_1\ v_2)$. All these columns are given by the
original scalar sequence and the stated rational multipliers.
\begin{theorem}\label{height:read}
For each of the fourteen rows and all its admissible primes,
\[
 {\displaystyle
 J_m^{(h)}=\lim_{k\to\infty}
 \left(
 n_i^{-m}\Big(w_i-\sum_{j=0}^{m-1}n_i^j J_j^{(h)} v_i\Big)
 \right)_{i=1,2} B_k^{-1}.}
\]
The parentheses denote two columns. With exact lower coefficients
and $k\ge1$, the error has valuation at least
$k+(m+1)/40-20100-\tau$, where $\tau=1$ for
$(\mathrm D,5),(s_7,7),(s_{10},5)$ and zero otherwise.
The sharper estimate of Proposition~\ref{height:bound} can be
used whenever it applies.
\end{theorem}
\begin{proof}
All columns $v_i$ are integral by the digit reductions of \cite{I}.
At $k=0$ the determinants, by the recurrence, are
\[
\begin{array}{c|rrrrrrr}
 &\mathrm A&\mathrm B&\mathrm C&\mathrm D&\mathrm E&\mathrm F&(\gamma)\\ \hline
 \det B_0&-6&6&-6&-10&-4&-6&-48\\[2pt]
 &(\alpha)&(\delta)&(\varepsilon)&(\eta)&s_7&s_{10}&s_{18}\\\hline
 \det B_0&-12&24&-24&-10&56&40&36
\end{array}
\]
They change modulo $p$ by the factor $\chi^k$.
At the three exceptional tests the determinants at height one
are respectively $15\bmod25$, $7\bmod49$ and
$-360\bmod25$, by direct recurrence or the tables in
\cite[Sections 6 and 8]{I}. The successive column congruences
modulo $p^{k+1}$ there preserve valuation one for all $k\ge1$.
Thus $v_p(B_k^{-1})\ge-\tau$. Substitution of the convergent
Taylor series into each column leaves the leading term
$J_m^{(h)}v_i$ and terms $n_i^{j-m}J_j^{(h)}v_i$ for $j>m$.
Their valuations are bounded below by the asserted bound
before the loss $\tau$, by Proposition~\ref{height:bound}.
Multiplication by $B_k^{-1}$ proves convergence and the estimate.
\end{proof}

For example, in each row of Theorem~\ref{rs:ninth} this formula
followed by the finite series for the matrix logarithm recovers
$Z_{35}$ from original adjacent coefficients. Through order nine
one only needs the first three powers of $T^{(h)}-1_2$, since
its order is three. The computation does not divide by any
single $L$-value. For the Domb case the first entry alone of
the resulting matrix gives $\ell_3,\ell_5$ by
Theorem~\ref{rd:coeff}. These extractions recover specified
special values. For a different extraction from infinitely
many orders we next use the determinant, which avoids the frame
calculation for certain branches.

\subsection{Finite recovery at one fixed height}\label{finite:sec}

The preceding limit presupposes exact lower coefficients.
We can eliminate this requirement. After scaling, a system of
observations at several radii is close to a block diagonal
matrix. Moreover, taking a height product has a degree by
degree inverse with unit linear multipliers, even when the two
signs become equal at the observed height.

\begin{theorem}\label{finite:result}
In any of the fourteen rows above, or in the triangular row
of \cite{VIII}, fix an admissible prime, the known constant
matrix $D_0$, a height $h\ge1$, a degree $m\ge0$ and a
precision $b\ge1$. Use the two seeds of
Theorem~\ref{height:read}, taking $1,2$ for the triangular
row. Choose a nonnegative integer $C$ such that
\[
 v_p(T_j)\ge -Cj\quad(j\ge1).
\]
One may always use $C=200$ by the one-step estimates.
One may use $C=0$ in all rows with the stronger bound of
Proposition~\ref{height:bound}. Let $\tau$ be the sampling
loss of Theorem~\ref{height:read}, zero in the triangular row.
Set
\[
 B=b+Cm,\; L=\tau+1,\; K=B+\tau,\;
 k=C+K,\; c_j=(K+2Lm)j-Lj^2,\; S=c_m+B+\tau .
\]
For $0\le t\le m$ and $i=1,2$ take the pairs
\[
 n_{ti}=a_i p^{k+2L(m-t)},\qquad
 X(n_{ti}),\quad X(p^h n_{ti})\pmod {p^S}.
\]
These $2(m+1)$ input-output samples determine every
$T_j$ and $J_j^{(h)}$ for $0\le j\le m$ modulo $p^b$.
In a Cooper row, raw adjacent coefficients at the two ends
known modulo $p^{S+k+2Lm+h}$ suffice before balancing.
\end{theorem}

\begin{proof}
For the triangular seeds the initial determinant is
$3^2-27=-18$, a unit. Its determinant remains a unit by the
digit reduction in \cite{I}. Write $\widetilde T(x)=T(p^C x)$,
so the series and all its height products have integral
coefficients. Put $\widetilde J_j=p^{Cj}J_j^{(h)}$.
Fix one row at a time and take as unknowns that row of
$p^{c_j}\widetilde J_j$ for $0\le j\le m$. Multiply the
observations in block $t$ by $p^{Lt^2}$. The exponent identity
\[
 Lt^2+(K+2L(m-t))j=c_j+L(j-t)^2
\]
shows that the block in column $j$ is
\[
 p^{L(j-t)^2}\diag(a_1^j,a_2^j)
        \big(X(n_{t1})\ X(n_{t2})\big)^{\mathsf t}.
\]
The diagonal blocks have inverse valuation at least $-\tau$,
since the seeds are units. Every off-diagonal block is divisible
by $p^L$. Multiplication by the diagonal inverse thus gives the
identity plus a matrix divisible by $p$. Inverting by a geometric
series loses at most $\tau$ digits in all. This applies also
to any integral lifts of the measured matrix, since $S>\tau$.

An omitted term of degree $j>m$ on the scaled right side has
valuation at least $Lt^2+(K+2L(m-t))j$. This is increasing in
$j$ and, for $j>m$, decreasing in $t\le m$. Its minimum is
$c_m+K=S$. Errors in either the coefficient matrix or the
right side contribute an element of $p^S\Zp$ to the residual
of the true integral unknowns. After inversion and division by
$p^{c_j}$ we therefore have at least $B$ digits, since
$c_j\le c_m$ for $j\le m$. In the Cooper rows the factor
$(1-\kappa n)/n$ costs at most the valuation of the index,
which proves the stated bound before balancing.

To undo the height product, proceed in order $j=1,\ldots,m$.
Subtract the terms using only known coefficients of smaller
order in the product of the $h$ copies of $\widetilde T$.
What remains in position $(u,v)$ is the corresponding entry
of $[x^j]\widetilde T$ times
\[
 \sum_{r=0}^{h-1}p^{rj}d_u^{\,h-1-r}d_v^r
              \equiv d_u^{\,h-1}\pmod p .
\]
The multiplier is a unit. Thus all these operations preserve
absolute precision $B$. Dividing both lists in order $j$ by
$p^{Cj}$ leaves at least $b$ digits.
\end{proof}

The sampling count measures pairs. The largest index can be
large, and the theorem gives no polynomial running time for
generating the values by direct recurrence. On integral series
the height operation is an isometry on positive-degree jets
with fixed constant matrix in the coefficient supremum norm.
Both the forward operation and the triangular inverse above
preserve every congruence modulo $p^b$. For general $C$ the
same assertion holds in the norm of the rescaled variable.

\section{Determinants, character twists and finite jets}
\label{det:sec}

There is a second route from the original coefficients to periods
in the three Cooper rows. It bypasses both the hypergeometric
system and the eigenvectors of the leading recurrence matrix.
It works even for $s_7$ at seven and $s_{10}$ at five. In the
other eleven rows treated here the determinant of the homogeneous
step gives only a linear logarithm.

\subsection{A factorial determinant calculation}

Let $(e_a)_{a\ge1}$ be a finitely supported family of integers
with $\sum_a a e_a=0$ and define
\[
 F(n)=\prod_{a\ge1}((an)!)^{e_a},\qquad
 A_j=\sum_a e_a a^j,\qquad
 G_F(X)=\sum_a e_a g(aX).
\]
The letter $F$ here denotes a factorial quotient. Suppose an
analytic transfer with nonzero determinant $\chi$ at zero
satisfies \eqref{pre:shift} and for all positive integers $n$
its step has the nonzero determinant
\begin{equation}\label{det:fact}
 \det K(n)=\lambda\left(\frac{n}{n+1}\right)^v
                           \frac{F(n+1)}{F(n)}
\end{equation}
for an integer $v$ and $\lambda\in\Zp^\times$. In particular
$\lambda^{p-1}\in1+p\Zp$, as needed for the analytic
interpolation of the constant multiplier.

\begin{theorem}\label{det:general}
Let $Y=p^h$ with $h\ge1$. Under these assumptions,
\begin{align}
 \det T(X)&=\chi\exp\big(X\log(\lambda^{p-1})+G_F(X)\big),
                                                   \label{det:one}\\
 \log\left(\frac{\det T^{(h)}(X)}{\chi^h}\right)
   &=(Y-1)X\log\lambda
   -\sum_{\substack{j\ge3\\ j\ \mathrm{odd}}}
      \frac{A_j}{j}(Y^j-1)\zeta_j X^j,\qquad
     \zeta_j=\operatorname{Li}_j(1).\label{det:many}
\end{align}
In particular every nonlinear coefficient of the logarithm is
a single value or zero, irrespective of the periods in the
entries of the transfer.
\end{theorem}
\begin{proof}
Set $D(X)=\det T(X)$. Taking determinants in \eqref{pre:shift}
at positive integers and telescoping gives
\[
 \frac{D(n+1)}{D(n)}
 =\frac{\lambda^p(pn/(pn+p))^v F(pn+p)/F(pn)}
        {\lambda(n/(n+1))^v F(n+1)/F(n)}
 =\lambda^{p-1}\frac{F(p(n+1))/F(n+1)}{F(pn)/F(n)} .
\]
One can cross multiply this equality if invertibility is
known only near zero. The complete-block formula and balance
give $F(pn)/F(n)=\exp G_F(n)$, since the two powers with bases
$p$ and $(p-1)!$ have exponent $n\sum_a a e_a=0$.
The right side of \eqref{det:one} therefore has the required
successive quotients and has no zero on the disc by the
factorial estimate. The ratio of the two candidates is constant
on the positive integers, hence on the disc by continuity and
the identity theorem. Its value at zero is one. Taking logarithms
uses no choice at $\chi$ since this constant has been removed.
The linear term of $g$ cancels and its $j$th coefficient at
odd $j\ge3$ is $-(p^j-1)\zeta_j/j$. Sum the resulting logarithms
at $X,pX,\ldots,p^{h-1}X$. The two geometric sums give
\eqref{det:many}.
\end{proof}

In the balanced Cooper step put $a_*=1/\kappa$. Directly,
\[
 \det K(n)=c\left(\frac{n}{n+1}\right)^2
               \frac{(n+a_*)(n+1-a_*)}{(n+1)^2}.
\]
For $\kappa=3$ the quotient of successive values of
$F_3(n)=(3n)!/(n!)^3$ is $27(n+1/3)(n+2/3)/(n+1)^2$.
For $\kappa=4$ that of $F_4(n)=(4n)!/((2n)!(n!)^2)$ is
$64(n+1/4)(n+3/4)/(n+1)^2$, by canceling the two even
factors in the numerator. Thus $v=2$ and all data are explicit.
\[
\begin{array}{c|r|c|r|l}
 \text{row}&c&F&\lambda&A_j\\\hline
 s_7&-27& F_3&-1&3^j-3\\
 s_{10}&-64& F_4&-1&4^j-2^j-2\\
 s_{18}&192& F_4&3&4^j-2^j-2
\end{array}
\]
These numbers $A_j$ are nonzero for every $j\ge2$. For the
second polynomial use $4^j-2^j-2=(2^j-2)(2^j+1)$.
The homogeneous steps instead have $F=1$, $v=e$ and $\lambda=c$.
For $s_{10}$ the traces of $M_3,M_5,M_7,M_9$ are respectively
$-18,-198,-2322,-29070$, agreeing with $-A_j/j$ at
all four degrees. In an unbalanced Cooper transfer the determinant
must first be divided by
$Y(1-\kappa X)/(1-\kappa YX)$ by Section~\ref{height:sec}.

\begin{corollary}\label{det:single}
Each of the three Cooper rows separately determines, at a single
height $h\ge1$, all the values
\begin{equation}\label{det:retrieve}
 {\displaystyle
 \ell_j=-\frac{j(1-p^{-j})}{A_j(p^{hj}-1)}
     [X^j]\log\left(\det T^{(h)}(X)/\chi^h\right),
       \qquad j=3,5,7,\ldots .}
\end{equation}
For $h=1$ this is $-j/A_j$ times the degree-$j$ coefficient of
$\log(\det T(z/p)/\chi)$ in the variable $z$.
\end{corollary}
\begin{proof}
The formula follows from \eqref{det:many}. The normalized
determinant has constant one, so its logarithm through degree
$j$ uses only the first $j$ terms of the ordinary formal logarithm.
By Theorem~\ref{height:read} all inputs are determined by the
adjacent scalar data for the two indicated seeds. At finite
precision division must retain the loss $v_p(A_j)$ and the
change of scale by $p^{-j}$. In the $X$ convention the exact
valuation of the multiplier is $v_p(j)-j-v_p(A_j)$, because
$p^{hj}-1$ and $p^j-1$ are units. This gives a direct recovery
statement in characteristic zero even in the exceptional
sampling cases.
\end{proof}

\subsection{Interpolation with the pole removed}

We spell out the sense in which an entire branch is determined.
It takes an infinite family of orders, even when only one row
and one height are used. For an odd representative
$b\in\{1,3,\ldots,p-2\}$ write
\[
 \mathcal L_b(s)=L_p(s,\omega_p^{1-b}),\qquad
 W_b(s)=(s-1)\mathcal L_b(s),\qquad s\in\Zp .
\]
At one the right side is interpreted by continuation. These are
the even Teichm\"uller characters without any additional tame
character. Put $\langle a\rangle=a/\omega_p(a)$ for $p$-adic
units $a$.

\begin{theorem}\label{det:branch}
Fix any of the three Cooper rows and any $p\ge5$.
The coefficients recovered in \eqref{det:retrieve} with
$j\equiv b\bmod(p-1)$, after deletion of any finite initial
segment, determine every Taylor jet of $W_b$ at every
$s_0\in\Zp$. They determine the Laurent series of the branch
at one, including the principal residue $1-1/p$ for $b=1$.
Equivalently one can recover the local series in the coordinate
$u=(1+p)^{-(s-s_0)/(p-1)}-1$, with the same pole convention.
\end{theorem}
\begin{proof}
In the convention $B_1=-1/2$ for Bernoulli numbers, a restricted
analytic representation of $W_b$ is
\begin{equation}\label{det:unit}
 \frac1p\sum_{a=1}^{p-1}\omega_p(a)^{1-b}\langle a\rangle^{1-s}
       \sum_{k\ge0}\binom{1-s}{k}(p/a)^k B_k .
\end{equation}
To verify it, use the unit-average formula of \cite{VII} at
$j>1$ in the class $b$. There the first two factors involving
$a$ combine to $a^{1-j}$ and the inner sum is precisely the
binomial expansion of $(a+px)^{1-j}/a^{1-j}$ averaged over
$x\in\Zp$ in the Volkenborn convention. The moment of $x^k$
is $B_k$, by summing the polynomial at $0,\ldots,p^r-1$,
dividing by $p^r$ and passing to the limit. Equivalently this
is the coefficient identity from
$(e^{p^r t}-1)/(p^r(e^t-1))\to t/(e^t-1)$.
The average gives $(j-1)\ell_j$ after summing over the residue
classes and dividing by $p$. The given positive integers form
a dense subset of $\Zp$, since $p-1$ is a unit and arbitrarily
large positive representatives occur modulo every $p^r$.
Interpolation and continuity away from one identify the
expression. At $s=1$ the character sum divided by $p$ gives
the stated value in the principal case and zero otherwise.

For the convergence and a uniform bound, the binomial polynomial
has Gauss norm at most $p^{v_p(k!)}$. The bound $v_p(B_k)\ge-1$
from the von Staudt--Clausen theorem gives valuation at least
$k-v_p(k!)-1$ on the inner term, nonnegative for $k\ge1$
and tending to infinity. The factor $\langle a\rangle^{1-s}$
is integral in the Tate algebra by the exponential expansion.
Thus $pW_b(s)$ has integral restricted coefficients, and the
same is true after translating $s$ by any element of $\Zp$.

Here is an explicit jet algorithm. Choose positive integers
$j_L$ in the allowed tail with $j_L\equiv s_0\bmod p^L$ and
$j_L\equiv b\bmod(p-1)$. Put $q_L=(p-1)p^L$. For $r\ge0$ use
\[
 \frac{1}{r!\,q_L^r}
 \sum_{i=0}^r(-1)^{r-i}\binom ri
      (j_L+iq_L-1)\ell_{j_L+iq_L}.
\]
The limit is $[x^r]W_b(s_0+x)$. Indeed the difference sum
kills all powers below $r$ and sends $(s-s_0)^r$ to
$r!\,q_L^r$, by successive differences of a polynomial.
Each higher power contributes an error of valuation at least
$L-1-v_p(r!)$ after division, by the integral bound just proved.
To achieve absolute precision $p^M$ one may therefore use
$L\ge M+1+v_p(r!)$ and compute each sampled value of $W_b$
to precision $p^{M+rL+v_p(r!)}$. The estimates include no
assumption that the sampled values are units.

Finally divide the resulting series by $s-1$, using Laurent
division at one. Substitution
$s=s_0-(p-1)\log(1+u)/\log(1+p)$ gives the claimed local
coordinate by a power series with nonzero linear term.
This proves recovery of each jet. The sample sizes in this
argument can be very large. The assertion concerns exact
recovery and a sufficient precision bound, without an efficiency
claim.
\end{proof}

\subsection{Character twists from the determinant alone}
\label{det:twistsec}

An odd coefficient of a Cooper determinant gives an untwisted
value. The whole family of odd coefficients contains the data
for arbitrary auxiliary conductors as well. This distinction
matters at the two Cooper coalescences, where diagonalizing a
matrix by dividing by a root difference can lose the integral
information needed for an inverse. Here the only auxiliary data
are the conductor and its character. The one-step multipliers
and the examples of conductors three and four already occur
in the determinant extraction theorem of \cite[Section 7]{V}.
Here we combine its determinant construction, at arbitrary
height, with the conductor shift of \cite[Section 6]{VII}.

Choose a Cooper row and a height $h\ge1$.
Set $D_j=[X^j]\log(\det T^{(h)}(X)/\chi^h)$.
For $m\ge1$ define
\[
 b_m=\begin{cases}
 -\dfrac{p m(m+1)(1-p^{-m-1})}{A_{m+1}(p^{h(m+1)}-1)}D_{m+1}
     &m\ \text{even},\\
 0&m\ \text{odd}.
 \end{cases}
\]
Let $\vartheta$ be a primitive nontrivial Dirichlet character of
conductor $f$ prime to $p$, with values in a finite extension of
$\Qp$. For each $1\le a<f$ coprime to $f$ choose the unique
$s_a\in\{0,\ldots,p-1\}$ such that
$t_a=(a/f+s_a)/p\in\Zp$.
For $m\ge1$ put
\[
 J_m(a)=\frac1p\sum_{\ell\ge0}
        \binom{-m}{\ell}(pt_a)^\ell b_{m+\ell}
          +m\sum_{r=1}^{s_a}(pt_a-r)^{-m-1}.
\]

\begin{corollary}\label{det:twist}
For $\vartheta(-1)=(-1)^m$ one has
\[
 L_p(m+1,\vartheta\omega_p^{-m})
    =\frac{1}{m f^{m+1}}
      \sum_{\substack{1\le a<f\\(a,f)=1}}\vartheta(a)J_m(a).
\]
Every value at precision $p^M$ needs only $\ell<H$ and the
corresponding $b_{m+\ell}$ at precision $p^H$, where
$H=M+1+v_p(m)$. Thus each Cooper determinant determines all
compatible twisted branches, including at $(s_7,7)$ and
$(s_{10},5)$.
\end{corollary}
\begin{proof}
For even $m$ Corollary~\ref{det:single} gives
$b_m=pm\ell_{m+1}$. For every $m\ge1$ we claim
\[
 b_m=p\lim_{L\to\infty}p^{-L}
       \sum_{\substack{0<x<p^L\\p\nmid x}}x^{-m}\in\Zp .
\]
Indeed, splitting $x=k+pu$ for $1\le k<p$ and expanding in $pu$
gives the limit with the Bernoulli coefficients of
\eqref{det:unit} multiplied by $p$, with $s=m+1$ and
$b\equiv m+1\bmod(p-1)$ in even $m$. To justify the limiting step
for either parity, express $u^i$ as an integral combination of
the falling factorials $u^{\underline j}$ with $j\le i$. Their
averages for $0\le u<q$ equal
$(q-1)^{\underline j}/(j+1)$. The loss is bounded by
$\lfloor\log_p(i+1)\rfloor$, uniformly in $q=p^{L-1}$, and
is absorbed by the factor $p^i$. This also proves integrality of
the limit. For odd $m$, replacing $x$ by $p^L-x$ negates the
limiting average. Indeed all positive powers of $p^L$ in this
binomial expansion multiply averages of inverse powers with the
same uniform bound, so they tend to zero. This proves the claim
in both parities.

For $q=p^L$ consider the average of $(x+a/f)^{-m}$ on $0\le x<q$,
omitting nonunits of $x+a/f$ and dividing by $q$. Substitution
$u=x-s_a$ moves the range to $-s_a\le u<q-s_a$ with offset
$pt_a$. On the complete range $0\le u<q$ the binomial expansion
against the preceding averages gives the first sum in $J_m(a)$.
For $1\le r\le s_a$ the endpoint change contributes
\[
 \frac{(pt_a-r)^{-m}-(pt_a-r+q)^{-m}}q
 \longrightarrow m(pt_a-r)^{-m-1}.
\]
Thus $J_m(a)$ is exactly the shifted average.

Replace $-m$ by $n=(p-1)p^k-m$ tending to $-m$ $p$-adically,
with $k$ large enough that $n\ge2$. The uniform falling-factorial
estimate allows this limit on each of the unit residue classes,
since the binomial coefficients are integral and a fixed unit
raised to $n$ tends to its $(-m)$th power. At positive $n$ the
analogous average is $B_n(a/f)-p^{n-1}B_n(t_a)$ by summing powers
and subtracting the omitted residue class. The map $a\mapsto ft_a$
permutes the reduced residue classes modulo $f$ and
$\vartheta(a)=\vartheta(p)\vartheta(ft_a)$. Hence the character
sum at that exponent is
\[
 f^{1-n}(1-\vartheta(p)p^{n-1})B_{n,\vartheta}
   =-n f^{1-n} L_p(1-n,\vartheta\omega_p^{-m}).
\]
Here $B_{n,\vartheta}=f^{n-1}\sum_a\vartheta(a)B_n(a/f)$.
The equality is the classical interpolation formula in the
normalization of \cite{VII}. Passing to the limit gives the
asserted identity. Integrality of the $b_j$ and the factor
$p^\ell$ bound the tail, with losses of one digit from the first
sum and $v_p(m)$ digits from division by $m$. This proves the
precision claim. To request an input $b_j$ with
even $j$, it suffices to take $D_{j+1}$ to precision
$p^{H+j+v_p(A_{j+1})}$, directly from the displayed multiplier.

Finally the permitted $m+1$ in one class modulo $p-1$ are dense
in $\Zp$ even after omitting any initial segment. They determine
the corresponding analytic function. The integral interpolation
and the explicit finite-jet precision algorithm of
\cite[Section 6]{VII} apply to these same sampled values.
The spectral inversion of that paper is unnecessary here.
\end{proof}

For comparison with the two examples of \cite[Sections 6--7]{V},
write $\chi_{-3},\chi_{-4}$ for the primitive quadratic
characters of conductors three and four. In the first example use
$s_7$ with $f=3$, in the second use either $s_{10}$ or $s_{18}$
with $f=4$. The off-diagonal constants in the normalizations
of \cite{V} are
\begin{align*}
 \delta_p^{(\zeta)}
   &=\frac{\chi_{-3}(p)}{18}\big(J_3(1)-J_3(2)\big),\\
 \alpha_{\mathrm E}
   &=\chi_{-4}(p)\big(J_1(1)-J_1(3)\big).
\end{align*}
Indeed, for the first difference the preceding corollary gives
$3\cdot3^4$ times the twisted value at four, whereas the
triangular normalization is $27\chi_{-3}(p)/2$ times that
value. In the second difference the corresponding factors are
$4^2$ and $16\chi_{-4}(p)$. Here $J_m(a)$ uses the conductor
of its own example, with $a$ the integer numerator of the
shift $a/f$. The determinant of any Cooper row would in fact
suffice for either computation.
\subsection{Simultaneous Taylor coefficients from consecutive weights}
\label{det:shortjets}

The difference quotients in Theorem~\ref{det:branch} use weights
very close to the point of expansion. This can force a high order
of differentiation in the determinant. We give an alternative in
which the largest weight needed grows linearly with the precision
and the order of the jet when $p$ and the cutoff are fixed.

Choose $b\in\{1,\ldots,p-1\}$ and let $U(s)$ be one of the two
functions in the table. In the second row $\vartheta$ is as in
Corollary~\ref{det:twist}. The number $e$ counts the possible
loss in the weight variable, and $\beta=(p-2)/(p-1)$.
\[
\begin{array}{c|c|c}
 U(s)&\text{condition}&e\\ \hline
 W_b(s)& b\ \text{odd}&1\\
 L_p(s,\vartheta\omega_p^{1-b})&
 \vartheta(-1)=(-1)^{1-b}&0
\end{array}
\]

\begin{proposition}\label{det:short}
Let $r\ge0$ and $M\ge1$ be integers. Put
\[
 N=\max\{r+1,\lceil(M+e)/\beta\rceil\},\qquad
 P=M+v_p((N-1)!).
\]
Take $N$ consecutive weights $j_i=j_0+(p-1)i$,
$0\le i<N$, with $j_0>1$ and $j_0\equiv b\bmod(p-1)$.
The interpolation polynomial on the values $U(j_i)$ known
modulo $p^P$ gives all the coefficients
\[
 [x^d]U(s_0+x)\pmod{p^M}
 \qquad(0\le d\le r,\quad s_0\in\Zp).
\]
The same data work for all centers simultaneously.
\end{proposition}
\begin{proof}
We first prove
$v_p([s^d]U(s))\ge\beta d-e$. For $W_b$ use
\eqref{det:unit}. In each residue class the exponential
$\langle a\rangle^{1-s}$ has degree-$d$ coefficient of valuation
at least $d-v_p(d!)\ge\beta d$. Every coefficient of
$\binom{1-s}{k}(p/a)^k B_k$ has valuation at least
$k-v_p(k!)+v_p(B_k)$. This is at least $\beta k$ for $k=0$
and whenever $B_k$ is integral. Otherwise $k>0$ is divisible
by $p-1$ and $v_p(B_k)=-1$ by von Staudt--Clausen. Then
$v_p(k!)<k/(p-1)$ and $k/(p-1)$ is an integer, giving the same
bound. Since that polynomial has degree at most $k$, summation
and multiplication preserve the bound in each degree. The
prefactor $1/p$ accounts for $e=1$.

For a direct estimate in the twisted case put $z=s-1$,
$Q=fp$, and use all integers $1\le a\le Q$ with $p\nmid a$,
extending $\vartheta$ by zero off the units modulo $f$.
The interpolation formula gives
\[
 zU(1+z)=\frac1Q\sum_a\vartheta(a)\omega_p(a)^{1-b}
 \exp(-z\log\langle a\rangle)
 \sum_{k\ge0}\binom{-z}{k}(Q/a)^k B_k .
\]
Indeed at $z=-n$ for positive $n\equiv1-b\bmod(p-1)$,
the two factors involving the unit $a$ combine to $a^n$,
and the finite Bernoulli sum, after multiplication by $a^n$,
is $Q^nB_n(a/Q)$. Summing first without the restriction
$p\nmid a$ and then subtracting the terms at $a=pa'$ gives
$(1-\vartheta(p)p^{n-1})B_{n,\vartheta}$, by the
multiplication formula for Bernoulli polynomials. This is
$-nU(1-n)$. These arguments are dense, and convergence of
the displayed series follows from the same factorial bounds
as for \eqref{det:unit}.

For each fixed nonzero residue modulo $p$, the sum of
$\vartheta(a)$ is zero by the Chinese remainder theorem and
nontriviality of the character. Thus at $k=0$ we can subtract
one from the exponential before dividing by $z$. The coefficient
of degree $d$ in this part then has valuation at least
$d-v_p((d+1)!)\ge\beta d$.
For $k\ge1$, $\binom{-z}{k}/z$ is a polynomial of degree
$k-1$ with denominator dividing $k!$. Including $Q^{k-1}B_k$
gives valuation at least $k-1-v_p(k!)+v_p(B_k)$.
For integral $B_k$ this is at least $\beta(k-1)$.
Otherwise $k$ is a positive multiple of $p-1$, so the
loss from this last bound is at most $1/(p-1)$.
A positive exponential degree $l$ pays for it, because
$l-v_p(l!)\ge\beta l+1/(p-1)$. At exponential degree zero,
group by the residue of $a$ modulo $p$ again. In each group
$\omega_p(a)^{1-b}$ is fixed and the $a^{-k}$ differ by
multiples of $p$. The vanishing character sum gains a full
digit, even in a ramified coefficient field. This proves the
bound $\beta d$ at every degree in $z$. Translation by $-1$
preserves it since the bound increases with the degree.

The terms of $U$ of degree at least $N$ are now zero modulo
$p^M$ in the Gauss norm. For every monomial, interpolation at
the specified nodes is the remainder modulo the monic polynomial
$\prod_i(s-j_i)$. This operation preserves integrality and thus
the entire tail contributes zero modulo $p^M$ to the interpolant.
The lower terms are unchanged. For errors in the values, the
$i$th Lagrange denominator has valuation
$v_p(i!)+v_p((N-1-i)!)\le v_p((N-1)!)$ since the spacing $p-1$
is a unit. This proves the assertion in the original variable.
Translation through $s_0$ preserves the Gauss bound by the
binomial theorem.
\end{proof}

For the twisted samples the conductor shift at $m=j_i-1$
uses $H_i=P+1+v_p(j_i-1)$. The largest degree of the determinant
logarithm requested for that weight is at most $j_i+H_i-1$.
The smallest is at least $j_i$. For $W_b$ only degree $j_i$
is needed at that weight. In particular any fixed initial segment
of determinant logarithm coefficients may be discarded. This
statement concerns the logarithm. Computing a high logarithmic
coefficient from ordinary determinant coefficients generally
also uses lower orders.

For the local coordinate $u=(1+p)^{-(s-s_0)/(p-1)}-1$, first
apply the proposition with $M+r$ in place of $M$. The coefficient
of degree $i>0$ in
$-(p-1)\log(1+u)/\log(1+p)$ has valuation $-1-v_p(i)\ge-i$.
Products contributing through degree $r$ therefore lose at most
$r$ digits. This recovers the corresponding jet of $U$ in $u$.
In the untwisted case the recovered function is the regularized
$W_b$. In the weight variable at $s_0=1$, the Laurent jet through
degree $r$ of $\mathcal L_b$ uses the jet through degree $r+1$
of $W_b$ by division by $s-1$. No assertion of optimality for
these sufficient precision bounds is intended.

\begin{corollary}[A single input class]\label{det:class}
Assume in addition the raw recovery theorem of \cite{VII}.
Fix one Cooper row. For every integer $M\ge0$ and every
class $a\bmod(p-1)$ the restricted function
\[
 \sum_{\substack{m\ge M\\ m\equiv a\bmod(p-1)}} [X^m]T_{12}(X)\,y^m
\]
determines the jets of Theorem~\ref{det:branch} for every odd class $b$ and the twisted jets of Proposition~\ref{det:short}, including at $(s_7,7)$ and $(s_{10},5)$.
\end{corollary}
\begin{proof}
The input function is exactly the one of the first main theorem
in \cite{VII}, since its normalization $B_m=p^{-m}[X^m]T_{12}$
is multiplied there by $(py)^m$. The theorem of that paper uses
translations of the function on the full closed disc and
rational combinations to recover the matrix. Its raw recovery
part applies to analytic pairs, independently of the distinct-root
hypothesis in its frame inversion. Apply \eqref{det:retrieve}
at height one followed by Theorem~\ref{det:branch} and Corollary~\ref{det:twist}.
Translations generally mix the degrees. This corollary uses the entire restricted function. A fixed finite truncation
would give less information.
\end{proof}

\subsection{A common symmetry in the remaining matrix terms}

The determinant computation also controls which matrices can
carry the other periods. Use $P$ from Theorem~\ref{height:main},
put $b(X)=\det P(X)$, $V(X)=\diag(1,b(X))$ and set
$U(X)=V(X)^{-1}P(X)$. Let
\[
 J=\begin{pmatrix}0&q\\1&0\end{pmatrix},\qquad
 q=\begin{cases}c&\text{in a homogeneous row},\\
                 -d&\text{in a Cooper row}.\end{cases}
\]
In the first case $J$ is a scalar multiple of $J_c$.

\begin{proposition}\label{det:sym}
In every admissible row, $\det U=1$, $U(0)=1_2$ and
$U(X)=JU(-X)J^{-1}$. More precisely, with the data of
Theorem~\ref{det:general},
\[
 \log b(X)= X\log\lambda-
 \sum_{\substack{j\ge3\\j\ {\rm odd}}}
          \frac{A_j}{j}\zeta_j X^j .
\]
Every positive even coefficient of $\log U$ is a multiple of
$J$. Each odd coefficient belongs to the span of
$\diag(1,-1)$ and
$\left(\begin{smallmatrix}0&q\\-1&0\end{smallmatrix}\right)$.
\end{proposition}
\begin{proof}
The determinant of $T(X)P(X)=P(pX)D_0$ gives
$b(pX)/b(X)=\det T(X)/\chi$. Dividing each coefficient
of \eqref{det:many} at height one by $p^j-1$ proves the
formula. In particular $b(-X)=1/b(X)$. Set
$\widetilde T(X)=V(pX)^{-1}T(X)V(X)$.
For diagonal matrices conjugation by $J$ interchanges the
diagonal entries. Using $b(-X)=1/b(X)$ and reflection gives
\[
 \widetilde T(X)=\chi J\widetilde T(-X)J^{-1}.
\]
Since $JD_0J^{-1}=\chi D_0$, both $U(X)$ and
$JU(-X)J^{-1}$ satisfy the normalized equation of
Theorem~\ref{height:main} for $\widetilde T$. Uniqueness
proves equality. Now $\operatorname{tr}\log U=\log\det U=0$,
for instance by differentiating both formal series and matching
constants. The two eigenspaces of conjugation by $J$ on
trace-zero matrices are exactly the displayed line and plane,
by direct multiplication. Compare degrees in the logarithm.
\end{proof}

This describes a single possible matrix direction at every even
order after determinant normalization. A coefficient along it
can still contain several different periods.

\section{Code and reproducibility}\label{repro}
The computational supplement \cite{aperyCode} is identified by
DOI \nolinkurl{10.5281/zenodo.25640293}. All paths below are relative
to the extracted archive. We used Python 3.12 with assertions enabled.
The top-level manifest records the SHA-256 digest of each distributed
file. The archived output is in \nolinkurl{logs/} and in the individual
calculation directories. The commands below use a working copy.

\paragraph{The geometric inputs.}
At the archive root, \texttt{python}~\nolinkurl{revision/geometry_ix.py}
tests the jets of the auxiliary lift on twelve split fibers
with $56$ marked points modulo $p^3$. It compares the block
quotients with integer coefficients in $2\,480$ cases per row
for B, $(\delta)$ and $(\varepsilon)$, including $1\,168$
carries in the last row. These are local tests. They cannot
establish the comparison of paths on the outer annulus.

\paragraph{All fourteen recurrences.}
In \nolinkurl{revision/gpu/} run
\texttt{python families.py --offline}. It verifies
\nolinkurl{families.txt} from \nolinkurl{families.cu} using
a recurrence initialized at $(A(-1),A(0))=(0,1)$, with the first
entry serving only as a placeholder. For the $203$ primes from
five through $1\,259$, let $h$ be the largest integer between
three and ten with $p^h\le2\cdot10^9$. The six entries per row
are the adjacent pairs at $p,2p,3p$, predecessor first, modulo
$p^h$. The CPU starts with $3e$ extra digits and spends $e$
at each multiple of $p$, checking exact divisibility first.
All $17\,052$ residues agreed. The same program tests the first
block congruences in all $2\,842$ row and prime pairs. In
\nolinkurl{software/IX/}, \texttt{python verify.py} launches the
twelve earlier tests including determinant, endpoint and frame
checks. The scope of the word reductions is described below.

The reduction of words and the comparison with the recurrence lead to different checks. We describe the exact calculations first and then specify which claims depend on the analytic inputs.

\subsection{Exact calculations}
The rational word reductions are finite proof steps.
The programs \texttt{simple\_low.py}, \texttt{simple\_ext.py} and
\texttt{domb\_low.py} implement the relation spaces, projections
and rational eliminations described in Sections~\ref{rs:low},
\ref{rs:ext} and \ref{rd:sec}. The scripts use integer or
rational arithmetic. The rank calculations verify identities
modulo a specified set of relations. They give no lower bound
on the dimension of the space of numerical $p$-adic periods.

The programs \texttt{simple\_endpoint.py} and
\texttt{gauss\_checks.py} test the moment maps and the changes
of variables. For the fractional cases \texttt{coop\_checks.py}
tests the digit shifts and \texttt{coop\_pure.py} verifies the
rational cancellations. The program \texttt{franel\_checks.py}
checks the three coefficients of the Franel change of variable,
sixteen pivots and 368 full or partial scalar blocks in the
algebra with $z^3=0$. The fractional calculation includes all
three constant endpoint rows and rational checks of the
normalizations at positive intercepts. The extra arithmetic
test \texttt{domb\_recur.py} uses the recurrence at the eight
primes from 17 through 43, modulo $p^7$.
These tests do not establish the analytic continuation steps.

\subsection{A determinant check in two heights}
For $n\ge1$ put $d_n=[x^2]\det K^{[n]}(x)$ in the Cooper
rows. Only the first step vanishes at zero. Taking the first
nonzero determinant coefficients in the translation identity
of Section~\ref{height:sec} gives
\[
 \det T^{(h)}(n)/\chi^h=p^{2h}d_{p^hn}/d_n.
\]
The program \texttt{determinants.py} compares this rational number
to $\lambda^{(p^h-1)n}F(p^hn)/F(n)$ exactly. It also compares
its logarithm to \eqref{det:many} modulo $p^{14}$ for $n=1,2,3$,
$h=1,2$ and the eight primes from 5 through 29 in each Cooper
row. All 144 comparisons agree. For clarity, truncating the
logarithm of $1+w$ with $w\in p\Zp$ after 28 terms is sufficient
by $v_p(w^j/j)\ge j-v_p(j)$. For the right side use
$\zeta_j=p^j\ell_j/(p^j-1)$ and the unit bound in
\eqref{det:unit}, giving valuation at least
$j-1-v_p(j)-v_p(j-1)$ for an odd term of degree $j$.
This exceeds 14 for $j\ge29$. The computation of
$p(j-1)\ell_j$ uses the inner sum of \eqref{det:unit} through
$k=31$ at precision $p^{19}$, enough since the omitted terms
have valuation at least $k-1$ at integer $j$.

\paragraph{Twisted values from integer determinant samples.}
The program \texttt{audit\_twists.py} compares the composite
recovery in Corollary~\ref{det:twist} against the independent
residue-class measure of \cite[Section 6]{VII}. At a target
precision $p^M$ for a value with index $m+1$ it uses
$H=M+1+v_p(m)$ as in that corollary, or a common upper bound.
For the requested even $j$ it takes the maximum $B$ of
$H+j+v_p(A_{j+1})$. The determinant logarithm has degree-$n$
valuation at least $3n/4$ by \eqref{det:one} and balance,
also after summing its scaled copies. Therefore interpolation
at $0,\ldots,N$, $N=\lceil4B/3\rceil$, recovers all needed
coefficients modulo $p^B$. The discarded monomials have integral
remainders modulo the monic node polynomial. Node denominators
divide $N!$, so computing samples modulo $p^{B+v_p(N!)}$
suffices. The samples use the step determinants with their
powers of $p$ removed separately. The independent integral
evaluation uses the measure at level $p^M$, since the inverse
power of a unit modulo $p^M$ factors through that level.

All 621 comparisons agree. They cover the three Cooper rows,
$1\le m\le6$ of the required parity, the nine primes from
5 through 31, height one and also height two up to 13.
We took $M=4$ through 17 and $M=3$ thereafter. The characters
include quadratic examples of conductors $3,4,5,7,8$ and, when
their values lie in $\Qp$, a quartic character modulo five and
a cubic character modulo seven. In each case the conductor is
prime to $p$.

For a second test, \texttt{audit\_cross.py} uses exact integer
recurrences in the target rows and no measure evaluation.
For each prime above it takes each of the three height-one
determinants separately as input and uses the normalizing
constants of \cite[Section 6]{V}. It compares the outputs with
the seed-one formulas of \cite[Section~4]{IV}, for the four
quadratic constants of $\mathrm B,\mathrm C,\mathrm E,\mathrm F$,
the cubic constant of $(\eta)$ and the quartic constant of
$(\zeta)$. The quadratic and cubic tests use terms up to $p^2$,
the quartic test up to $p^3$. The precision is $p^2$ except
for the quartic test at five, where the formula guarantees
one digit. The cubic test omits the ramified prime five.
All $3(9\cdot6-1)=159$ comparisons agree.

The separate test \texttt{audit\_jet.py} checks
Proposition~\ref{det:short} in degrees zero through three at
precision $p^3$ for each determinant and $p=5,7,11,13,17$.
It takes $j_0=b+p-1$, $s_0=b-2(p-1)$, and the stated $N,P$.
At $b=1$ it compares $pW_1$ modulo $p^4$ with the Bernoulli
expansion in \eqref{det:unit}. At $b=2$ the character is
$\chi_{-3}$. For the twisted Taylor coefficient of degree $d$
the reference integral is
\[
 \frac{(-3)^{-s_0}}{d!}
 I\big(x^{-s_0}(-\log_p(3x))^d\big)
\]
with the functional $I$ of \cite[Section 6]{VII}. The factor
$3x$ in the logarithm accounts for the full normalization
$(-3)^{-s}$. The reference values are obtained directly on
units at level $p^3$ since $d!$ is a unit in this test.
All 120 coefficient comparisons agree. At five the twisted
coefficients are $37,115,25,0$ modulo $125$.

\subsection{A separate computation on ManuPC}
An NVIDIA GeForce RTX 3050 6GB Laptop GPU on ManuPC ran the
kernel in \texttt{families.cu}. The list of primes from
5 through 997 was produced on the GPU by PrimeLabCUDA and
independently regenerated by trial division on the host.
The saved run records CUDA execution with no fallback.
For each of the 166 primes let $b$ be the largest integer
from 3 to 10 satisfying $p^b\le 2\cdot10^9$. For every row
in Theorem~\ref{intro:answer}, compute the scalar terms
\[
 u_{p-1},u_p,\quad u_{2p-1},u_{2p},\quad u_{3p-1},u_{3p}
       \pmod {p^b}
\]
by binomial summation. The Franel table is computed first.
The host supplies stripped factorials, their inverse unit
parts and valuations. Each binomial is obtained by subtraction
of valuations and multiplication of unit parts, with zero
returned outside the support or above the precision. Products
are reduced after each pair of residues, so their absolute
values are at most $4\cdot10^{18}$. The sum of even 3000 signed
residues is safely within signed 64-bit range.

For an independent comparison, \texttt{families.py} starts
from the recurrence with precision $p^{b+3e}$.
The only nonunit divisions up to $3p$ occur at $p,2p,3p$.
At each of these steps the numerator is checked for divisibility
by $p^e$, the precision is reduced by $e$, and the remaining
unit denominator is inverted. This proves the sufficiency
of the initial precision. All $14\cdot166\cdot6=13944$ output
residues agree. The additional edge checks distinguish the
2323 admissible pairs from the scalar comparison at $((\eta),5)$.
The last comparison does not construct a transfer there.
The script \texttt{frames.py} uses all six residues per
row to check the height-one determinants of the sampling columns
where the transfer exists. There are 2320 units and the three
valuation-one exceptions of Theorem~\ref{height:read}.
The run files and host verifier allow independent replay
without GPU access. The GPU test concerns the summands and
the original recurrences. It does not compute Coleman periods.

\subsection{Verification of the alternative presentations}
The program \texttt{gauss\_check.py} verifies the Hesse
factorization, leading divisor identities, contiguous projection
and independent-index multiplier, with 17490 exact comparisons
in B and 139920 in $(\delta)$. The chosen top models have ranks
18 and 48, whereas the pair of interest has rank two in each.

For $(\varepsilon)$, \texttt{epsilon\_check.py} checks the
logarithmic forms, derivative certificates, moment polynomial,
contiguous projection and summand ratios. It tests 3120 ordinary
digits, 2376 digits with a carry and 264 terminal zeros for primes
from 5 to 19. The conic check in \texttt{franel\_check.py} uses
the differential equation, residues, logarithmic alphabet and
torus identities, and compares 18 output coordinates at the
primes 5, 7 and 11.

As a separate algebraic stress test, \texttt{finite\_check.py}
constructs integral rescaled polynomial matrices with nonzero
coefficients above the requested order. It forms the height
products, perturbs the input columns within the permitted precision,
solves the block system and undoes the height product. All 216
cases pass, covering $p=5,7,11$, both signs, both sampling losses,
$h=1,2,4$, $m=1,3,5$, and $C=0,1$. The samples in this test are
synthetic. The recurrence comparison below uses actual sequences.

\subsection{A second GPU run at increasing heights}
The program \texttt{heights.cu} ran on the same device on ManuPC.
It includes all fifteen rows. At height $h=1,2,3,4$ use the
primes from five through $199,43,13,7$, respectively, and the
largest $3\le b\le13$ with $p^b\le 2\cdot10^9$. At each height
sample both adjacent indices for the three seeds $1,2,3$.
Each separate sum uses at most 7204 signed residues, within
the range of a signed 64-bit integer.

The independent program \texttt{heights.py} computes
the entire integer sequences by exact recurrence with a remainder
check at each division, then reduces to the precision of the
kernel. All $15\cdot6\cdot(44+12+4+2)=5580$ residues agree.
There are 914 unit sampling determinants, 12 of valuation one
and four scalar tests at $((\eta),5)$. The latter four are not
analytic transfers. The comparison of Coleman paths and the
passage to infinite series are analytic arguments outside
the scope of these tests.

\subsection{What is determined}
There are three levels of recovery. For a known recurrence the
finite experiment in Theorem~\ref{finite:result} determines the
matrix through a prescribed degree and precision. In the rows of
Theorem~\ref{intro:recovery}, explicit identities then isolate
particular numerical periods from those entries. In the Cooper
rows, varying the degree of the logarithmic determinant instead
gives a family of weights. The character shift uses a prescribed
character, and the branch with a pole is first regularized.
Prescribing a finite precision and degree in advance gives a
finite experiment. Recovering the entire function uses a family
of such data or the complete tail in Corollary~\ref{det:class}.

The limitation on the forward calculation comes from the choice of differential system.

The obstruction of Theorem~\ref{obs:thm} and the cyclotomic
expressions of Theorem~\ref{intro:answer} apply to different
objects. A full equation can retain nontrivial monodromy
at zero deformation even when a projected recurrence pair
has a presentation by logarithmic forms with constant residues.
In B, $(\delta)$ and $(\varepsilon)$ the geometric comparison
uses a good ordinary fiber, unit leading coefficients, and
at worst disjoint simple pairwise collisions at the boundary.
The comparison of tangents is independent of the auxiliary
interpolating lift. The trace on the two observed classes
retains all the carries, including the extra monomial in
$(\varepsilon)$. More general collisions or arbitrary
changes of basis depending on the deformation parameter
are outside this argument.
The expressions give an upper bound on depth at every order.
The minimum depth of a coefficient is an additional problem.

In particular the appearance of $Z_{35}$ in a recovery formula
does not prove it independent of products. None of the formulas
asserts that all higher terms reduce to single Kubota--Leopoldt
values. We make no claim of bibliographic priority.

\paragraph{Provenance.}
ChatGPT and Codex assisted with derivations, writing,
programming and checks. The arguments and certificates are
provided for review. The analytic comparison has not received
independent human review or formal verification.

\raggedright

\clearpage
\section*{Guide to the results}
The obstruction concerns the full auxiliary systems. The ordinary calculations use different presentations of the observed pair. The determinant and finite observation arguments address recovery.

The first table locates the principal arguments for the introductory statements. The second groups all numbered theorems, propositions, lemmas and corollaries in the development by the question they address. Each number links to the statement. The order within a group follows the text.

\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.60\linewidth}@{}}
\toprule
Introduction & Main arguments\\\midrule
Theorem A & \ref{rs:main}, \ref{rp:two}, \ref{rc:pure}, \ref{ga:result}, \ref{eps:pure}, \ref{fr:pure}, \ref{height:main}\\[3pt]
Theorem B & \ref{rs:coeff}, \ref{rs:ninth}, \ref{rd:coeff}, \ref{height:read}\\[3pt]
Theorem C & \ref{det:general}, \ref{det:branch}, \ref{det:twist}, \ref{det:short}\\[3pt]
Theorem D & \ref{height:read}, \ref{finite:result}\\[3pt]
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}p{.51\linewidth}p{.43\linewidth}@{}}
\toprule
Part of the argument & Results\\\midrule
Single sums and the common period & \ref{rs:digit}, \ref{rs:main}, \ref{rs:coeff}, \ref{rs:ninth}\\[3pt]
Other endpoint maps and filtered coordinates & \ref{rp:origin}, \ref{rp:two}, \ref{rd:coeff}, \ref{rc:main}, \ref{rc:filtered}, \ref{rc:pure}\\[3pt]
Relative periods and comparison & \ref{rel:prim}, \ref{rg:result}, \ref{rf:disc}, \ref{rf:lift}, \ref{rf:main}\\[3pt]
Obstruction for full auxiliary systems & \ref{obs:thm}\\[3pt]
Algebraic fibers and symmetry & \ref{ga:pure}, \ref{ga:trace}, \ref{ga:result}, \ref{eps:pure}\\[3pt]
Franel transform and the conic & \ref{fr:pure}, \ref{fr:Cart}, \ref{fr:mlift}\\[3pt]
All heights and finite observations & \ref{height:main}, \ref{height:bound}, \ref{height:read}, \ref{finite:result}\\[3pt]
Determinant and branch recovery & \ref{det:general}, \ref{det:single}, \ref{det:branch}\\[3pt]
Character twists and simultaneous jets & \ref{det:twist}, \ref{det:short}, \ref{det:class}, \ref{det:sym}\\[3pt]
\bottomrule
\end{tabular}
\end{center}

\end{document}